\documentclass[11pt,letterpaper,twoside]{article}
\author{Ruochen Xue}
\date{January 1, 2027}
\newcommand{\revisiontime}{9:38\,p.m.\ PST}

\usepackage[T1]{fontenc}
\DeclareFontFamily{T1}{paperlm}{}
\DeclareFontShape{T1}{paperlm}{m}{n}{<-> ec-lmr10}{}
\DeclareFontShape{T1}{paperlm}{m}{it}{<-> ec-lmri10}{}
\DeclareFontShape{T1}{paperlm}{m}{sl}{<-> ec-lmri10}{}
\DeclareFontShape{T1}{paperlm}{bx}{n}{<-> ec-lmbx10}{}
\DeclareFontShape{T1}{paperlm}{bx}{it}{<-> ec-lmbxi10}{}
\DeclareFontShape{T1}{paperlm}{b}{n}{<-> ssub * paperlm/bx/n}{}

\usepackage[left=1.13in,right=1.13in,top=1.04in,bottom=1.08in,headheight=15pt,headsep=17pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Quadratic volume growth, Busemann functions and fundamental groups},bookmarksnumbered=true}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\R}{\mathbb R}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dd}{\,d}
\newtheorem{principal}{Theorem}

\newtheorem{coverprincipal}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\numberwithin{equation}{section}
\newcommand{\pru}{C_{2^\infty}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\as}{\asymp}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\sg}{g_F}
\newcommand{\tg}{g_{S^m}}
\newcommand{\cV}{\mathcal V}

\newcommand{\AVR}{\operatorname{AVR}}

\newcommand{\go}{g_{S^u}}

\newcommand{\Ical}{\mathcal I}
\newcommand{\Jcal}{\mathcal J}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\RV}{\operatorname{RV}}
\newcommand{\topic}[2]{\clearpage\phantomsection
  \addcontentsline{toc}{part}{#1\texorpdfstring{\quad}{ }#2}
  \noindent{\large\bfseries Part #1}\par\vspace{4pt}
  \noindent{\Large\bfseries #2\par}\vspace{3pt}\hrule\vspace{10pt}}
\newcommand{\maprow}[2]{\par\noindent\begin{minipage}[t]{0.314\linewidth}\raggedright\small #1\end{minipage}\hfill
 \begin{minipage}[t]{0.65\linewidth}\raggedright\small #2\end{minipage}\par\vspace{7pt}}
\makeatletter
\newcommand{\paperbyline}{%
  \ifx\@author\@empty
    {\normalsize\textit{Author}\enspace\rule{5.4cm}{0.35pt}\par}%
  \else
    {\normalsize\begin{tabular}[t]{c}\@author\end{tabular}\par}%
  \fi
  \vspace{5pt}%
  {\small Research manuscript\enspace$\cdot$\enspace\@date\enspace$\cdot$\enspace\revisiontime\par}}
\makeatother
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Quadratic volume growth, Busemann functions\\[5pt]
and fundamental groups\par}
\vspace{8pt}
{\large On open manifolds with nonnegative Ricci curvature\par}
\vspace{8pt}
\paperbyline
\end{center}
\makeatletter\@thanks\makeatother

\begin{abstract}
Let $M$ be a complete open manifold with nonnegative Ricci
curvature and universal cover $X$. We study finite generation,
Busemann functions and the structure of $\pi_1(M)$ in terms of
volume growth. At most quadratic growth on $M$ implies finite
generation, virtual abelianness, approximation of large spheres
by rays and uniqueness of the metric asymptotic cone. Under
subquadratic growth, every real period on every finite cover has
a parallel representative. At most quadratic growth on $X$ forces
$\pi_1(M)$ to be finite or virtually infinite cyclic.

For $n\ge6$ and $2<\alpha<n$ we construct examples with positive
Ricci curvature and infinitely generated fundamental group prescribing
$R^\alpha$ growth on either space. The Euclidean endpoint on $X$
is conditional on a six-dimensional construction. Logarithmic order
two on both spaces still allows infinite generation. We construct
nonproper Busemann functions on $\R^n$ for $n\ge3$ at logarithmic
order two and above it. Conversely, in every dimension at least
four all rays from each point can give uniform exhaustion while the
group is infinitely generated. Heisenberg groups occur at each
superquadratic power in sufficiently high dimension.
\end{abstract}

\section*{Results by topic}
\noindent Write $V_M(R)=\vol B_R^M(p)$ and $X=\widetilde M$. All group
conclusions refer to $\pi_1(M)$.
\medskip

\maprow{$V_M(R)=O(R^2)$}{Finite generation and a finite-index
$\Z^k$ with $k\le n-1$, or $k\le n-2$ for $V_M(R)\as R^2$.
See Theorems~\ref{fg} and~\ref{groups}.}
\maprow{$V_X(R)=O(R^2)$}{$\pi_1(M)$ is finitely generated.
It is finite or virtually infinite cyclic. In the infinite case
$X$ splits off a line. See Theorem~\ref{quadraticcover}.}
\maprow{Geometry for $V_M(R)=O(R^2)$}{Unique metric cone at
infinity and exhaustion by both point-based functions.
See Theorems~\ref{pointed} and~\ref{unique}.}
\maprow{$V_M(R)=o(R^2)$}{An isometric $\R^k$ factor in $X$ and
finite $\pi_1(M)$ if $\Ric_M>0$ at a point. See Theorem~\ref{thm:periods}.}
\maprow{$V_X(R)=o(R^2)$}{$\pi_1(M)$ is finite. More generally,
every connected cover with this growth has finite degree.
See Corollary~\ref{fibers}.}
\maprow{Infinite generation, $n\ge6$}{$2<\alpha<n$ on either space.
The endpoint $\alpha=n$ on $X$ is conditional.
See Theorems~\ref{main} and~\ref{allcovers}.}
\maprow{Logarithmic order two}{Infinite generation and nonproperness
occur in separate examples. See Theorems~\ref{logfg} and~\ref{logx}.}
\maprow{Properness}{Neither implication between properness
and finite generation holds in general. See Theorem~\ref{b:independent}.}
\clearpage
\begingroup
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.75em}}
\makeatother
\setlength{\parskip}{1.2pt}
\tableofcontents
\endgroup
\clearpage
\section{Questions and main results}\label{intro}
Let $(M^n,p)$ be a connected complete noncompact Riemannian manifold
without boundary. Write
\[
       V_M(R)=\vol B_R^M(p),\qquad X=\widetilde M,\qquad
       V_X(R)=\vol B_R^X(o)
\]
where $o$ lies over $p$. Throughout, $U(R)\as W(R)$ means that
$cW(R)\le U(R)\le CW(R)$ for every sufficiently large $R$, with
positive constants independent of $R$. In particular, a prescribed
power is a two-sided estimate. Neither the constants nor the radius
at which the estimates start need be uniform in the exponent.

All growth hypotheses are independent of the fixed center by ball
inclusions. Write $\Gamma=\pi_1(M,p)$ and $S_R(p)=\partial B_R(p)$.
We call $\Gamma$ virtually abelian if it contains an abelian
subgroup of finite index. Such a subgroup need not be finitely
generated. This distinction matters here, since the group
$\pru=\Z[1/2]/\Z$ is abelian and infinitely generated.

Milnor \cite{Mil} proved that each finitely generated subgroup of
$\pi_1(M)$ has polynomial growth when $\Ric_M\ge0$. He asked whether
$\pi_1(M)$ itself must be finitely generated. The counterexamples of
Bru\`e, Naber and Semola \cite{BNS7,BNS} and of Wu and Yan \cite{WY}
make it natural to ask which volume bounds recover finite generation.
For linear growth the fundamental group is virtually abelian by
Navarro, Pan and Zhu \cite{NPZ}. At the other extreme, Euclidean
volume growth of $M$ implies finiteness by Li \cite{Li} and Anderson
\cite{And}. The behavior between these regimes is the subject
of this paper.

\subsection{Finite generation and volume growth on the base and the cover}
\begin{principal}[Volume growth on the base]\label{fg}
If $\Ric_M\ge0$ and $V_M(R)=O(R^2)$, then $\pi_1(M)$ is finitely
generated.
\end{principal}

The corresponding volume bound on the universal cover also
restricts the fundamental group up to finite index.

\begin{coverprincipal}[Volume growth on the universal cover]\label{quadraticcover}
Suppose $\Ric_M\ge0$ and $V_X(R)=O(R^2)$ for $X=\widetilde M$.
Then $\pi_1(M)$ is finitely generated. If $\pi_1(M)$ is infinite,
it contains a normal infinite cyclic subgroup of finite index,
$V_M(R)\as R$, and $X$ splits isometrically as $\R\times Y$,
where $Y$ is noncompact with linear volume growth. In this case
\[
                  0<\lim_{R\to\infty}\frac{V_X(R)}{R^2}<\infty .
\]
In particular, $V_X(R)=o(R^2)$ forces $\pi_1(M)$ to be finite.
\end{coverprincipal}

Theorem~\ref{fg} follows from Sormani's uniform cut lemma
\cite{Sor} and the spherical Busemann estimate of Chen and Ma
\cite{CM}. Section~\ref{sec:fg} shows that $V_M(R)/R^2$ diverges
along the midpoint radii of any divergent sequence of halfway
generators. Since $V_M(R)\le V_X(R)$, Theorem~\ref{fg} already
gives finite generation in Theorem~\ref{quadraticcover}.
Section~\ref{sec:coverproof} counts lifts to prove the stronger
conclusions in the infinite case.

\begin{principal}[Subquadratic growth]\label{small}
Suppose $\Ric_M\ge0$ and $V_M(R)=o(R^2)$. Then $\pi_1(M)$ is
finitely generated. More precisely, either $M$ splits isometrically
as $\R\times K$ for a compact manifold $K$, or
\begin{equation}\label{diameter}
                \lim_{R\to\infty}
                \frac{\diam_M\partial B_R^M(p)}{R}=0 .
\end{equation}
\end{principal}

Here distances on the sphere are measured in the ambient manifold.
For $n\ge3$ the geometric alternative is also Chen and Ma's
Corollary~6.2 \cite{CM}. We derive it from the quantitative
estimate in Proposition~\ref{local}, also used in Part~IV.
The hypothesis includes $\limsup_{R\to\infty}\log V_M(R)/\log R<2$.
It also allows growth of order $R^2/\log R$. The flat cylinder
$S^1\times\R$ shows that the conclusion cannot in general be strengthened
to finiteness.

\begin{principal}[Prescribed powers]\label{main}
For every integer $n\ge6$ and every real number $2<\alpha<n$ there
is a complete open Riemannian $n$-manifold $M$ such that
\begin{equation}\label{mainpowers}
   \Ric_M>0,\qquad
   \pi_1(M)\cong\pru=\Z[1/2]/\Z,\qquad
   V_M(R)\as R^\alpha .
\end{equation}
Given any nondecreasing $H\colon[1,\infty)\to[1,\infty)$ with
$H(R)\to\infty$, the example can be chosen so that
\[
     \frac{V_X(R)}{V_M(R)}\longrightarrow\infty,\qquad
     \frac{V_X(R)}{V_M(R)}\le H(R)
                \quad\text{for all sufficiently large }R .
\]
\end{principal}

\begin{principal}[Prescribed powers on the universal cover]\label{allcovers}
Fix an integer $n\ge6$.
\begin{enumerate}
\item For each $2<\alpha<n$ there is a complete open $n$-manifold
with $\Ric_M>0$, $\pi_1(M)\cong\pru$ and $V_X(R)\as R^\alpha$.
\item Assume the six-dimensional existence assertion of
\cite[Theorem 1.1]{Hex}. For every sufficiently small $\theta>0$
there is a complete open $n$-manifold with $\Ric_M\ge0$,
$\pi_1(M)\cong\Z[1/2]$ and $V_X(R)\sim\theta\omega_n R^n$,
where $\omega_n$ denotes the Euclidean unit ball volume.
\end{enumerate}
Both groups are infinitely generated.
\end{principal}

The endpoint is the Pan--Rong question \cite{PR,BNS}. Two drafts
\cite{Anon,Hex} propose counterexamples for $n\ge6$.
We cite the six-dimensional input and give the product calculation
in Section~\ref{sec:euclid}. The construction for $\alpha<n$
is independent of this input. On $M$ itself the upper endpoint
is excluded by the finiteness theorem of Li and Anderson
\cite{Li,And}.

Every finite subset of $\pru$ is contained in a finite cyclic
subgroup, and the orders of these subgroups are unbounded.
Consequently this group is infinitely generated. Taking
$H(R)=1+\log R$ gives examples in which $M$ and $X$ have the
same logarithmic growth exponent $\alpha$. We also obtain a separate
family for which $V_X(R)\as R^\alpha$. An infinite-sheeted universal
cover prevents both spaces from satisfying the same two-sided power
bound, as explained in Section~\ref{sec:count}.

The distinction between an estimate for every large radius and
one along a subsequence is essential on both sides. In dimensions
four and five Wu and Yan \cite[Theorem 8.1(iii)]{WY} obtain examples
for which the lower and upper logarithmic orders are $1$ and $n-1$,
respectively, on both spaces. In particular a vanishing lower limit
of $V_M(R)/R^2$ does not suffice in Theorem~\ref{small}. Nor does
the occurrence of an intermediate order along a sequence supply the
uniform estimates of Theorem~\ref{main}.

\begin{principal}[Logarithmic order two]\label{logfg}
For each $n\ge6$ there is a complete open $n$-manifold with
$\Ric_M>0$ and $\pi_1(M)\cong\pru$ such that, for both $Z=M,X$,
\[
   \lim_{R\to\infty}\frac{\log V_Z(R)}{\log R}=2,\qquad
   \lim_{R\to\infty}\frac{V_Z(R)}{R^2}=\infty .
\]
The ratio $V_X/V_M$ may again diverge as slowly as prescribed
in Theorem~\ref{main}.
\end{principal}

Thus even the simultaneous bounds $V_M(R),V_X(R)=R^{2+o(1)}$
allow infinite generation. Section~\ref{sec:logfg} gives a single
metric in each dimension and controls every radius during a
change of powers. Corollary~\ref{locfinite} explains why the
torsion in this example matters.

\subsection{Three Busemann functions}
For $p\in M$ let $\mathcal R(p)$ be the set of unit-speed
minimizing rays issuing from $p$. Our conventions are
\begin{align}
 b_\gamma(x)&=\lim_{t\to\infty}\big(t-d(x,\gamma(t))\big),&
 b_p(x)&=\sup_{\gamma\in\mathcal R(p)}b_\gamma(x),\label{b:def}\\
 \widehat b_p(x)&=\lim_{t\to\infty}\big(t-d(x,S_t(p))\big).
 \label{b:sphere}
\end{align}
We call these the ray, pointed and spherical Busemann functions,
respectively. The first expression increases with $t$. For $t>d(p,x)$
the expression in the last limit is nonincreasing, by crossing
intermediate spheres. Both expressions are bounded in absolute
value by $d(p,x)$. These functions are $1$-Lipschitz and
\begin{equation}\label{b:order}
 b_\gamma\le b_p\le\widehat b_p\le d(p,\cdot)
                 \qquad(\gamma\in\mathcal R(p)).
\end{equation}
Following the properness question in \cite{PW,PWSurvey}, we call a
continuous function an \emph{exhaustion} if its sublevel sets are
compact, equivalently if it tends to $+\infty$ along every sequence
escaping compact sets. This implies properness as a map to $\R$.
We specify the distinction for individual rays, since the two
conditions differ already on the real line. Every nonproper
example below fails even the compact-preimage condition.

\begin{principal}[Properness below the quadratic rate]\label{b:small}
Under the hypotheses of Theorem~\ref{small}, for every $p$,
\[
       \lim_{x\to\infty}\frac{b_p(x)}{d(p,x)}
       =\lim_{x\to\infty}\frac{\widehat b_p(x)}{d(p,x)}=1 .
\]
In the one-ended case the first limit remains true with $b_p$
replaced by $\inf_{\gamma\in\mathcal R(p)}b_\gamma$.
\end{principal}

\begin{principal}[Rays at quadratic growth]\label{pointed}
Suppose $\Ric_M\ge0$ and $V_M(R)=O(R^2)$.
Let $R_i=d(p,q_i)\to\infty$ and suppose unit-speed minimizing
segments from $p$ to $q_i$ converge locally uniformly to a ray
$\gamma$. Then
\begin{equation}\label{tracking}
                  d(q_i,\gamma(R_i))=o(R_i).
\end{equation}
Consequently $b_\gamma(q_i)/R_i\to1$, and for every $p$,
\begin{align*}
  \lim_{R\to\infty}\sup_{q\in S_R(p)}\inf_{\gamma\in\mathcal R(p)}
                 \frac{d(q,\gamma(R))}{R}&=0,\\
  \lim_{x\to\infty}\frac{b_p(x)}{d(p,x)}
    =\lim_{x\to\infty}\frac{\widehat b_p(x)}{d(p,x)}&=1.
\end{align*}
\end{principal}

The spherical conclusion under this upper bound is due to
Chen and Ma \cite[Theorem 1.10]{CM}. Proposition~\ref{onecone}
localizes their flat cone argument to a single two-dimensional
limit. This suffices for approximation by actual rays from $p$,
even when the volume ratio $V_M(R)/R^2$ oscillates.
The ray in \eqref{tracking} depends on the limiting segments.
A fixed ray can have a noncompact zero set even on the plane.
\newpage
\begin{principal}[Uniqueness at the quadratic upper bound]\label{unique}
Let $\Ric_M\ge0$ and $V_M(R)=O(R^2)$. Then $M$ has a unique
pointed metric asymptotic cone. It is a line, a ray based at its
endpoint, or a flat two-dimensional cone based at its vertex.
The line occurs precisely when $M=\R\times K$ is an isometric
product with $K$ compact, hence is excluded if $V_M(R)\as R^2$.
In the two-dimensional case the link is an interval of length at
most $\pi$ or a circle of length at most $2\pi$. Moreover,
$V_M(R)/R^2$ converges to a positive finite limit and the measures
$R^{-2}d\vol$ converge to a fixed multiple of area.
\end{principal}

Section~\ref{sec:flux} proves this by comparing the flux of the
sum of two Busemann functions on a thin strip in their difference.
The one-dimensional assertion concerns the metric only.

Theorem~\ref{thm:xue} realizes every asymptotic
$cR^\alpha$, $c>0$, $2<\alpha<n$, on $\R^n$ for $n\ge3$
with all three types of function constant along a common
noncompact axis. Theorem~\ref{logx} also gives nonproperness
when $V_M(R)=R^{2+o(1)}$ and $V_M(R)/R^2\to\infty$.
The opposite combination of properties is the subject of Part III.

\begin{principal}[Properness and finite generation]\label{b:independent}
For each $n\ge4$, among complete open $n$-manifolds with
$\Ric>0$, neither of the following conditions implies the other.
\begin{enumerate}
 \item The fundamental group is finitely generated.
 \item For every $p$, the function $b_p$ is an exhaustion.
\end{enumerate}
The same holds with the second condition replaced by exhaustion
of every $\widehat b_p$, or by uniform exhaustion over the rays
from each fixed point.
\end{principal}

For the implication from properness to finite generation, we adapt
the four-dimensional construction to dimension five using
two-sphere orbits. Taking a product with a compact simply connected
factor of positive Ricci curvature then covers every higher
dimension. The crucial bound is additive. An error proportional
to the entire length of the next piece could overwhelm all
previous gains in the Busemann function.

\subsection{Virtual abelianness}
\begin{principal}[Virtual abelianness at the quadratic bound]\label{groups}
Let $M^n$ be complete, connected and noncompact with $\Ric_M\ge0$.
If $V_M(R)=O(R^2)$, then $\pi_1(M)$ contains a normal subgroup
of finite index isomorphic to $\Z^k$, with $0\le k\le n-1$.
If $V_M(R)\as R^2$, then $k\le n-2$.
\end{principal}

The rank bounds are attained on $\R\times\mathbb T^{n-1}$ and
$\R^2\times\mathbb T^{n-2}$, respectively. The proof occupies
Sections~\ref{sec:escape} and~\ref{sec:thin}. If one limit
contains two independent regular directions, a heat estimate
gives zero escape rate in the sense of Pan \cite{PanE}. In the
remaining case the main input is the structure of actions with
ray quotient established by Navarro, Pan and Zhu \cite{NPZ12}.

Theorem~\ref{thm:periods} strengthens Theorem~\ref{small}. Every
real character of the fundamental group of every finite cover has
a parallel representative. Together with Theorem~\ref{groups},
this gives an isometric $\R^k$ factor on $X$, where $\Z^k$ has
finite index in $\Gamma$. If the Ricci tensor is positive definite at one
point, then $k=0$ and $\Gamma$ is finite. The volume hypothesis
throughout this argument is the absolute condition $V_M(R)=o(R^2)$.
In particular no polynomial gap below exponent two is needed.

Corollary~\ref{thinextra} gives a quantitative extension under
sublinear sphere diameter. In this case a lower logarithmic
volume order strictly less than $2+1/(n+1)$ suffices for virtual
abelianness.

The group in Theorems~\ref{main}, \ref{logfg} and~\ref{thm:caps} is itself
abelian. These examples disprove finite generation under their
respective geometric hypotheses, and are consistent with virtual
abelianness. Theorem~\ref{logva} gives virtual abelianness at
logarithmic order two under the additional assumption that the
escape rate is less than $1/2$. Theorem~\ref{heis} prescribes an
arbitrary power above two with non-virtually-abelian fundamental
group when the dimension may depend on the power.

\subsection{How the proofs fit together}
Theorem~\ref{fg} uses only the midpoint estimate in
Section~\ref{sec:fg}. Counting lifts then reduces the infinite case
of Theorem~\ref{quadraticcover} to linear volume growth on $M$.
For Theorem~\ref{groups} we need more information. A single
two-dimensional region in a blow-down gives the integrated
estimate \eqref{totalneg} for the negative part of the heat Hessian.
An escaping loop would cost a fixed amount on arbitrarily late
time intervals. When all limits are one-dimensional, we instead
estimate the lengths of vectors tangent to the group orbits.
The proof of parallelism uses the same heat inequality to control
sphere diameters and then sums logarithmic increments of a flux
ratio. The arguments for Busemann functions in Parts II and III
are independent of these group estimates.

\subsection{Earlier results and the scope of the estimates}
For linear growth, Sormani \cite{SorB,Sor} obtained properness
and finite generation. Navarro, Pan and Zhu \cite{NPZ} established
virtual abelianness, and Huang and Huang \cite{HH} proved the
corresponding splitting theorem for the cover.
Ye \cite[Theorem B and Corollary C]{Ye} proves one-dimensionality
and the corresponding topological conclusions under an additional
lower bound on volumes of unit balls at moving centers. For the
hypothesis $V_M(R)=o(R^2)$ this bound is uniform noncollapse.
Our argument allows collapse at these centers. Under sublinear
diameter growth Navarro, Pan and Zhu prove virtual abelianness
from a relative volume bound \cite[Theorem A]{NPZR} or in dimensions
less than twelve \cite[Theorem A]{NPZ12}. We use their relative
theorem in Corollary~\ref{relcor}.

In dimensions seven and six the constructions of Bru\`e, Naber
and Semola \cite{BNS7,BNS} realize, in particular, the group
$\mathbb Q/\Z$.
For small $\eta>0$, the construction of \cite[Proposition 4.4]{BNS}
attains the powers $6-\eta$ and $3+\eta$ on two sequences of
radii in the same six-manifold. We use their change of circle action
on products of spheres, together with an angular region adapted
from Wu and Yan \cite{WY}. We control volume along
necks, across the change of action and in quotients by groups of
unbounded order. For oscillation near exponent $n$, see Wan
\cite{Wan} and Proposition~\ref{wan}.

\clearpage
\subsection{Which questions are addressed?}
Question numbers refer to the versions listed in the bibliography.
\medskip

\maprow{Milnor \cite{Mil}}{The unrestricted conjecture fails
\cite{BNS7,BNS,WY}. Theorems~\ref{fg} and~\ref{quadraticcover}
give positive results under volume bounds on $M$ and $X$, respectively.}

\maprow{Pan--Rong \cite{PR}, Bru\`e--Naber--Semola
\cite[Question 1.4]{BNS}}{Euclidean growth on $X$ gives finite
generation through dimension five \cite{Soul,Pan,HH4,H5}.
See \cite{Anon,Hex} for proposed counterexamples in $n\ge6$
and Section~\ref{sec:euclid} for the endpoint calculation.}

\maprow{Navarro, Pan and Zhu \cite[Question 1.4]{NPZ}}{The linear-growth
splitting question was answered by Huang and Huang \cite[Theorem A]{HH}.
Theorem~\ref{thm:periods} extends splitting to absolute subquadratic
growth whenever the group is infinite.}

\maprow{Navarro, Pan and Zhu \cite[Question 1.5(1)--(3)]{NPZ}}{The
assumption there is $V_M(R)=o(R^{1+\delta})$ for some $0<\delta<1$.
Theorems~\ref{fg} and~\ref{groups} give (1) and (2) even for
$O(R^2)$. Theorem~\ref{thm:periods} gives (3) for $o(R^2)$.
The extension of (3) to $V_M(R)\as R^2$ fails by \cite[Remark 1.6]{NPZ}.}

\maprow{Navarro, Pan and Zhu \cite[Questions 1.1 and 1.3]{NPZR}}{Theorem~\ref{thm:periods}
excludes the requested example with $\Ric>0$ and $\Gamma=\Z$.
For relative little-oh quadratic growth, \cite[Corollary 6.2]{CM}
and Corollary~\ref{relcor} give sublinear diameter in the one-ended
case. The products $\R\times K$ with $K$ compact must be excluded.}

\maprow{Wei \cite[Questions 3.1 and 3.2]{WeiNotes}, Pan and Wei
\cite[Questions 7 and 11]{PWSurvey}}{The general properness question
and its three-dimensional case were answered negatively by Pan
and Wei \cite{PW} and Xue \cite{Xue3,Xue}. Theorems~\ref{b:small}
and~\ref{pointed} give properness below and at quadratic growth.
Theorems~\ref{thm:xue} and~\ref{logx} give examples above
the bound, including logarithmic order two.}

\maprow{Wei \cite[Question 3.3]{WeiNotes}, Pan and Wei
\cite[Question 12]{PWSurvey}}{Theorem~\ref{b:independent} shows
that neither properness nor finite generation implies the other
in dimensions at least four.}

\subsection{What the volume prescriptions mean}
Each row describes a separate family of metrics.
\medskip

\maprow{Infinite generation\\Theorems~\ref{main} and~\ref{allcovers}}{Fix
$n\ge6$. Each space admits $2<\alpha<n$ in a separate example.
The case $\alpha=n$ on $X$ assumes \cite[Theorem 1.1]{Hex} in
dimension six. Infinite degree precludes the same two-sided
power on both spaces by \eqref{divratio}.}

\maprow{Nonproperness\\Theorem~\ref{thm:xue}}{For $n\ge3$,
$2<\alpha<n$ and $c>0$ one can achieve $V_M(R)\sim c R^\alpha$
on $\R^n$. Another example has order $n$ and zero asymptotic
volume ratio.}

\maprow{Properness and infinite generation\\Theorem~\ref{thm:caps}}{For $n\ge4$ both spaces can have lower logarithmic order one.
On each, $V(R)/R^2$ has lower limit zero and upper limit infinity.}

\maprow{Failure of virtual abelianness\\Theorem~\ref{heis}}{Fix
$\alpha>2$. For every integer $n>4+\alpha^2/(\alpha-2)$ one
can obtain $V_M(R)\sim cR^\alpha$ and the integral Heisenberg
group, with uniform exhaustion by the rays from each point.}

\topic{I}{Finite generation on the base and growth on the cover}
\section{Finite generation from volume growth}\label{sec:fg}
\subsection{Halfway generators}
Assume $\Ric_M\ge0$ and write $V(R)=V_M(R)$, $r=d(p,\cdot)$
and $S_R=\partial B_R(p)$.

\begin{prop}\label{half}
Let $n\ge3$ and let $\ell_i$ be noncontractible based geodesic loops
minimizing length in their based homotopy classes. Suppose each
half of $\ell_i$ is minimizing in $M$, and let $2R_i$ be their
lengths with $R_i\to\infty$. Then $V(R_i)/R_i^2\to\infty$.
\end{prop}
\begin{proof}
Put $z_i=\ell_i(R_i)$, using arclength. In the uniform cut
lemma \cite[Lemma 7]{Sor}, take the loop length to be $2R_i$
and the normalized radius to be $T/(2R_i)$. Then
for $T\ge(1+2S_n)R_i$ and $y\in S_T$,
\[
 d(y,z_i)\ge T-R_i+4S_nR_i
\]
with $S_n>0$ dimensional. Hence
$\widehat b_p(z_i)\le(1-4S_n)R_i$. Since $r(z_i)=R_i$,
any subsequence with $V(R_i)/R_i^2$ bounded contradicts
\cite[Theorem 1.10]{CM}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fg} for $n\ge3$]
If $\pi_1(M)$ is infinitely generated, Sormani's Halfway Lemma
\cite[Lemma 5]{Sor} supplies loops as in Proposition~\ref{half} with
lengths tending to infinity. This contradicts $V(R)=O(R^2)$.
\end{proof}

\paragraph{Low dimensions.}
Dimension one has linear growth and trivial group. For a surface
with $\Ric\ge0$ the soul theorem gives a point or circle soul
\cite{Soul}. In the second case a cover of degree at most two
has two ends and splits as a flat cylinder \cite{CG}, so has
linear growth. Under $V(R)\as R^2$ the surface is simply connected.

\subsection{Counting points in a fiber}\label{sec:count}
We use the linear lower bound $V(R)\ge cR$ for every complete
open manifold with $\Ric\ge0$. Indeed, the annulus with radii
$L-1,L+1$ centered at distance $L$ along a ray contains the
unit ball at its origin. Bishop--Gromov bounds its volume by
$(C/L)V(2L+1)$.

\begin{lemma}\label{fiberlinear}
Let $\pi:(X,o)\to(M,p)$ be a connected Riemannian covering of a
complete manifold. Put $N_o(t)=\#(\pi^{-1}(p)\cap\overline B_t(o))$.
Then for $R,t>0$,
\begin{equation}\label{countest}
 V_X(R)\le N_o(2R)V_M(R),\qquad N_o(t)V_M(R)\le V_X(R+t).
\end{equation}
If a finitely generated subgroup of $\pi_1(M,p)$ has an infinite
orbit of $o$ in the fiber, then for all large $R$,
\begin{equation}\label{orbitlinear}
   N_o(R)\ge cR,\qquad V_X(2R)\ge cR\,V_M(R).
\end{equation}
\end{lemma}
\begin{proof}
For each $y\in B_R(p)$ a minimizing segment from $p$ to $y$
induces a bijection between the two fibers by path lifting.
It moves each point by less than $R$. Thus at most $N_o(2R)$
lifts of $y$ lie in $B_R(o)$, and at least $N_o(t)$ lie in
$B_{R+t}(o)$. Integration gives \eqref{countest}.

Represent a finite symmetric generating set of the subgroup by
loops of length at most $L$. The orbit graph is infinite, connected
and locally finite. Its ball of integer radius $m$ contains at
least $m+1$ vertices, all reached by lifts of length at most $mL$.
Take $m=\lfloor R/L\rfloor$ and apply \eqref{countest} with $t=R$.
\end{proof}

When $\Ric_M\ge0$, Bishop--Gromov and \eqref{countest} give
\begin{equation}\label{divratio}
           \frac{V_X(R)}{V_M(R)}\ge 2^{-n}N_o(R).
\end{equation}
In particular this ratio diverges for any infinite-sheeted cover.

\begin{cor}\label{fibers}
Let $\pi:X\to M$ be a connected Riemannian covering of a complete
open manifold with $\Ric_M\ge0$. If $V_X(R)=o(R^2)$, the covering
has finite degree.
\end{cor}
\begin{proof}
Since $V_M(R)\le V_X(R)$ by path lifting, Theorem~\ref{fg}
gives finite generation of $\pi_1(M)$. It acts transitively
on the fiber. An infinite fiber would give $V_X(2R)\ge cR^2$
by Lemma~\ref{fiberlinear} and the linear lower bound.
\end{proof}

\subsection{Quadratic growth on the universal cover}\label{sec:coverproof}
For $X=\widetilde M$ the deck group $\Gamma=\pi_1(M,p)$ acts
freely and transitively on the fiber, so
$N_o(t)=\#\{\gamma\in\Gamma:d_X(o,\gamma o)\le t\}$.

\begin{proof}[Proof of Theorem~\ref{quadraticcover}]
Since $V_M(R)\le V_X(R)=O(R^2)$, Theorem~\ref{fg} gives finite
generation. If $\Gamma$ is infinite, its orbit is the entire
fiber. By \eqref{orbitlinear},
\[
           cR\le V_M(R)\le C R^{-1}V_X(2R)\le C'R .
\]

By Huang and Huang \cite[Theorem A]{HH}, $X$ is isometric to
$\R^k\times Y$, where $\Gamma$ contains a normal $\Z^k$ of finite
index and $Y$ is noncompact with linear growth. Since $\Gamma$ is
infinite, $k\ge1$. Product ball inclusion gives $V_X(R)\ge cR^{k+1}$.
The quadratic upper bound forces $k=1$.
Write $b=\lim_{r\to\infty}V_Y(r)/r\in(0,\infty)$ by
\cite[Proposition A.2]{NPZ} (immediate if $\dim Y=1$).
Slicing the product ball gives
\[
 \frac{V_X(R)}{R^2}=\int_{-1}^1
     \frac{V_Y(R\sqrt{1-t^2})}{R}\,dt
       \longrightarrow b\int_{-1}^1\sqrt{1-t^2}\,dt
       =\frac{\pi b}2 .
\]
Dominated convergence applies since $V_Y(r)\le Cr$ at all
radii. In particular the infinite case excludes $V_X(R)=o(R^2)$.
\end{proof}

\begin{cor}\label{coverfinite}
Assume $\Ric_M\ge0$ and $V_X(R)=O(R^2)$. If $\Ric_M$ is positive
definite at one point, $\liminf_{R\to\infty}V_X(R)/R^2=0$, or
$V_M(R)\as R^2$, then $\pi_1(M)$ is finite.
\end{cor}
\begin{proof}
In the infinite case the line factor gives a Ricci-null direction
at every lift, and Theorem~\ref{quadraticcover} gives a positive
quadratic limit on $X$ and linear growth on $M$.
\end{proof}

The infinite alternative in Theorem~\ref{quadraticcover} occurs
on $S^1\times\R$ and in each dimension $n\ge3$ on $S^1\times N$,
where $N=\R^{n-1}$ has the smooth rotational metric
$dr^2+\tanh^2(r)g_{S^{n-2}}$. Indeed, $f(r)=\tanh r$ is odd
with $f'(0)=1$, $f''\le0$ and $|f'|\le1$, so both types of
sectional curvature are nonnegative. The areas of its radial
spheres tend to a positive constant.

\begin{remark}
If only $\liminf V_X(R)/R^2<\infty$ is assumed and $\Gamma$
contains an infinite finitely generated subgroup, then
\eqref{orbitlinear} gives $0<\liminf V_M(R)/R<\infty$.
By \cite[Proposition A.1]{NPZ} the base has linear
growth and hence \cite[Theorem A]{HH} gives the splitting.
The finite lower limit upstairs forces rank one as before.
Thus if the group is infinitely generated and this lower limit
upstairs is finite, every finitely generated subgroup is finite.
\end{remark}

\section{Subquadratic growth and the geometry at infinity}\label{geo}

An asymptotic cone of $(M,p)$ means a pointed Gromov--Hausdorff
limit of $(M,R_i^{-1}d,p)$ with $R_i\to\infty$. We impose no
metric cone structure. For $n\ge3$ the following lemma follows
from \cite[Theorem 1.7]{CM} and \cite[Theorem 1.1]{Chen}.
Section~\ref{patch} gives a proof using the heat comparison
needed later for the study of periods.

\begin{lemma}\label{lines}
If $\Ric_M\ge0$ and $V_M(R)=o(R^2)$, each asymptotic cone
is isometric to the line or a closed half-line.
\end{lemma}

We isolate the geometric argument since we will also need it
without a volume bound.

\begin{lemma}\label{onedalt}
If $\Ric_M\ge0$ and every asymptotic cone is a line or a closed
half-line, then $M=\R\times K$ isometrically with $K$ compact,
or \eqref{diameter} holds. In the latter case every blow-down
is a ray based at its endpoint.
\end{lemma}
\begin{proof}
If $M$ contains a line, it splits as $\R\times K$ \cite{CG}.
A ray in $K$ would give a Euclidean half-plane in every blow-down,
so $K$ is compact. Suppose there is no line and \eqref{diameter}
fails. Take
$x_j,y_j\in\partial B_{R_j}(p)$ with $R_j\to\infty$ and
$d(x_j,y_j)\ge\epsilon R_j$ for a fixed $\epsilon>0$.
Let $\sigma_j$ be a minimizing segment between them and
$d_j=d(p,\sigma_j)$. In a limit at scale $R_j$ two distinct
points at distance one from the limit basepoint in a line or half-line
are on opposite sides of it. Their segment contains the limit basepoint.
Thus after passing to a subsequence $d_j=o(R_j)$.

Choose a nearest point $z_j\in\sigma_j$.
The distances from it to both ends are at least $R_j-d_j$.
If $d_j$ is bounded along a subsequence, compactness around
$z_j$ gives a line in $M$, a contradiction.
Otherwise take a limit at scale $d_j\to\infty$.
The segments centered at $z_j$ now converge subsequentially
to a line at distance exactly one from the limit basepoint. No line
or half-line contains such an isometric copy of $\R$.
For a related second rescaling see \cite[Claim 3.16]{Ye}.

Thus \eqref{diameter} holds. Comparing with a fixed ray at equal
radii gives the endpoint-based limit, since for each $A>0$,
$\sup_{0<r\le AR}\diam S_r(p)=o(R)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{small}]
Apply Theorem~\ref{fg} for finite generation and
Lemmas~\ref{lines} and~\ref{onedalt} for the geometric alternative.
\end{proof}
\subsection{Relative volume and the two-ended exception}
Relative growth compares volumes at a fixed ratio of radii.

\begin{cor}\label{relcor}
Suppose $\Ric_M\ge0$ and
\[
  \RV(t):=\limsup_{R\to\infty}\frac{V_M(tR)}{V_M(R)}
                       =o(t^2) \qquad(t\to\infty).
\]
Then $\pi_1(M)$ is virtually free abelian of rank at most $n-1$.
If $\Ric_M$ is positive definite at a point, $\pi_1(M)$ is finite.
Unless $M=\R\times K$ isometrically with $K$ compact,
\eqref{diameter} holds. These conclusions hold, in particular, if $V_M(R)\as R^\alpha$
with $\alpha<2$.
\end{cor}

\begin{proof}
Choose $t_0>1$ and $1<\gamma<2$ with $\RV(t_0)<t_0^\gamma$.
Then $V_M(t_0R)\le t_0^\gamma V_M(R)$ for all sufficiently large
$R$. Iteration and monotonicity give $V_M(R)\le CR^\gamma$ and
$\RV(t)\le t_0^\gamma t^\gamma$ for $t\ge1$.
Choose $0<\delta<1$ with $\gamma<1+\delta$. Then
$\RV(t)=o(t^{1+\delta})$. By Theorem~\ref{small}, either $M$
has a compact factor transverse to a line, in which case the
compact structure theorem of Cheeger and Gromoll \cite{CG}
applies and positive Ricci curvature at a point is impossible,
or $M$ has sublinear diameter growth. In the latter case apply
Navarro, Pan and Zhu \cite[Theorems A and B]{NPZR}.
For two-sided power growth one has $\RV(t)\le Ct^\alpha$.
\end{proof}

In particular, the literal implication about diameter in
\cite[Question 1.3]{NPZR} needs the two-ended exception. Indeed,
on $\R\times K$ with $K$ compact one has $\RV(t)=t$ and
$\diam S_R(p)=2R$. The corollary interprets the relative smallness
condition as the little-oh limit used in \cite[Theorem A]{NPZR}.

\section{Heat flow with a terminal weight}\label{heat}

At unit outer scale we record two harmonic coordinates to
precision $\sqrt s$. The record carries at least $\log(1/s)-C$
units of information at bounded rescaled energy. We localize
the heat distribution to the coordinate region and compare this
information with the volume ratio. Retaining the negative part of
the heat Hessian in the comparison will be important in Part~IV.
The use of heat entropy is motivated in part by \cite{Ren}. All
the heat identities are proved before taking limits.

In Sections~\ref{heat}--\ref{patch} we work on a complete open
manifold with $\Ric\ge0$, basepoint $o$, ball volumes $V(r)$ and
outer scale one. Write $P_t$ for the heat semigroup with generator
$\Delta=\diver\nabla$, $p_t$ for the heat density from $o$,
and $\mu_t=p_t\,d\vol$. We use stochastic completeness under
$\Ric\ge0$. For $d_o(x)=d(o,x)$ the Gaussian and gradient
estimates of Li--Yau \cite{LY} and Kotschwar \cite[Theorem 1]{Kot}
give, with dimensional constants,
\begin{align}
 c e^{-C d_o^2/t}&\le V(\sqrt t)p_t\le C e^{-c d_o^2/t},
                                                        \label{gauss}\\
 |\nabla\log p_t|^2&\le (C/t)(1+d_o^2/t).               \label{grad}
\end{align}
The same estimates hold at every pole. All constants in this
section and the next, unless specified, depend only on $n$
and the parameter $L$ introduced below.

Take a smooth positive function $g_1$ constant off a compact
set, with
\begin{equation}\label{wt}
 \int g_1\,d\mu_1=1,\quad g_1\le L,\qquad
 \int \frac{|\nabla g_1|^2}{g_1}\,d\mu_1\le L .
\end{equation}
For $0<t\le1$ define
\[
    g_t=P_{1-t}g_1,\quad d\nu_t=p_tg_t\,d\vol,\qquad
    u=-\log p_t,\quad v=\log g_t .
\]
The semigroup property makes $\nu_t$ a probability measure.
The minimum of $g_1$ is positive for each fixed choice, but
our final bounds will be uniform as this minimum tends to zero.
For $w=u,v$ put
\[
  I_w(t)=\int|\nabla w|^2d\nu_t,\qquad
  B_w(t)=\int|\Hess w|^2d\nu_t,\qquad h(t)=\int u\,d\nu_t .
\]

\begin{lemma}\label{weighted}
For $0<s<1$,
\begin{align}
   \int_{s^2}^1 t B_u(t)\,dt
      &\le \tfrac12\log\frac{V(1)}{V(s)}+C,
                                                       \label{mainheat}\\
   \int_0^1 t^2 B_u(t)\,dt+\int_0^1 B_v(t)\,dt&\le C .
                                                       \label{crosst}
\end{align}
\end{lemma}

\begin{proof}
Equations \eqref{gauss}--\eqref{grad}, $g_t\le L$ and
volume doubling imply
\[
    |h(t)-\log V(\sqrt t)|+t I_u(t)\le C .
\]
Indeed the second moment of $d_o/\sqrt t$ against $\nu_t$
is bounded by summing the Gaussian upper bound on annuli.
The three evolution formulas, in integrated form on compact
subintervals of $(0,1]$, are
\begin{align}
  h'&=I_u,\nonumber\\
  I_u'&=-2\int \big(|\Hess u|^2+\Ric(\nabla u,\nabla u)\big)d\nu_t,
                                                     \label{diss}\\
  I_v'&=\phantom{-}2\int \big(|\Hess v|^2+\Ric(\nabla v,\nabla v)\big)d\nu_t.
                                                     \nonumber
\end{align}
To see why the terminal weight introduces no additional terms,
recall that a positive heat solution $P$ satisfies
\begin{align*}
 (\partial_t-\Delta)(-P\log P)&=P|\nabla\log P|^2,\\
 (\partial_t-\Delta)(P|\nabla\log P|^2)
      &=-2P\big(|\Hess\log P|^2+
                          \Ric(\nabla\log P,\nabla\log P)\big).
\end{align*}
Pair both identities for $P=p_t$ with $g_t$, which solves the
backward heat equation. For the last identity in \eqref{diss}
reverse time, interchanging $p_t$ and $g_t$.

Here and below take smooth cutoffs $\chi_R\in[0,1]$ equal to
one on $B_R(o)$ and supported in $B_{2R}(o)$, with
$|\nabla\chi_R|\le C/R$ and $|\Delta\chi_R|\le C/R^2$
\cite[proof of Theorem 2.2]{cut}. For a fixed choice of $g_1$
both $g_t$ and $\nabla g_t$ are bounded on $0<t\le1$.
For the gradient, use heat-kernel symmetry to apply
\eqref{grad} in the pole variable when differentiating $P_\tau$,
and subtract the constant $g_1(x)$ inside the integral at $x$.
The bound follows from \eqref{grad}, the Lipschitz bound on
$g_1$, and the uniform Gaussian moments at pole $x$.

When a quantity $W$ is paired with $g_t$, the integrated
cutoff error is the integral of
$W(g_t\Delta\chi_R+2\ip{\nabla g_t}{\nabla\chi_R})$.
For $W=-p_t\log p_t$ and $W=p_t|\nabla\log p_t|^2$ this
tends to zero on every compact positive time interval by
\eqref{gauss}--\eqref{grad}. In reverse time use
$W=g_t|\nabla\log g_t|^2$, bounded for fixed data, and
put $p_t$ in the cutoff error in place of $g_t$.
Again the error tends to zero. Fatou's lemma first gives
integrability of the nonnegative dissipation terms, after
which dominated convergence gives the identities and local
absolute continuity.

Now
\[
 2\int_{s^2}^1 tB_u\,dt\le
    s^2 I_u(s^2)-I_u(1)+h(1)-h(s^2),
\]
which proves \eqref{mainheat}. Integration with $t^2$ in
place of $t$ costs at most $C$ since $tI_u(t)\le C$.
Finally $2\int_0^1 B_v\,dt\le I_v(1)\le L$.
\end{proof}

For a symmetric tensor write $S=S_+-S_-$ for its decomposition
into positive and negative parts, both positive semidefinite.
At any scale, for the pole under consideration, put $h_t=-\log p_t$
and set
\[
 B(t)=\int|\Hess h_t|^2\dd\mu_t,\quad
 \mathcal N(t)=\int |(\Hess h_t)_-|^2\dd\mu_t,\quad
 \mathcal L(R)=\int_1^{R^2}t\mathcal N(t)\dd t\quad(R\ge1).
\]
All tensor norms are Hilbert--Schmidt. With constant terminal
weight, \eqref{diss} and \eqref{grad} give, after rescaling,
\begin{equation}\label{per:fisher}
 \int_\tau^{2\tau}t B(t)\dd t
 \le \tau\int|\nabla h_\tau|^2\dd\mu_\tau\le C(n).
\end{equation}

\section{An entropy inequality for a finite partition}\label{prob}

Let $f=(f_i)_{i=1}^m$ be a smooth map into the probability
simplex, constant off a compact set. It describes the
conditional probabilities of a random label given a point.
For a probability measure $\nu$ put
\begin{align*}
 q_i&=\int f_i\,d\nu,\qquad
 \Ical_\nu(f)=\int\sum_i f_i\log(f_i/q_i)\,d\nu,\\
 A_f&=\sum_{f_i>0}\frac{df_i\otimes df_i}{f_i},\qquad
 \Jcal_\nu(f)=\int\tr A_f\,d\nu .
\end{align*}
Use $0\log 0=0$ and omit zero marginals. With
$S(q)=-\sum_i q_i\log q_i$ we have
$\Ical_\nu(f)=S(q)-\int S(f)\,d\nu$.

\begin{prop}\label{comparison}
Let $g_1$ be smooth and nonnegative, constant off a compact set,
satisfying \eqref{wt} with the energy integrated over $\{g_1>0\}$.
For $\nu_1=g_1\mu_1$ and $0<s<1$,
\begin{equation}\label{key}
 \Ical_{\nu_1}(f)-s\Jcal_{\nu_1}(f)
 \le \frac12\log\frac{V(1)}{V(s)}+C
              -c\int_{s^2}^1 t\mathcal N(t)\dd t ,
\end{equation}
where $c>0$ and $C$ depend only on $n,L$.
\end{prop}

\begin{proof}
First take $g_1$ and all terminal labels strictly positive.

\paragraph{Evolution from the inner scale.}
On $\tau=s^2\le t\le1$ put
\[
             a=s\sqrt t,\qquad \beta=a'=s/(2\sqrt t).
\]
Thus $a(\tau)=\tau$, $a(1)=s$ and $a/(2\beta)=t$. Set
\[
 Z=(1-\beta)\nabla u+(1+\beta)\nabla v,\qquad
 \Lcal=\partial_t+\beta\Delta+\nabla_Z .
\]
For $\rho_t=p_tg_t$ a direct differentiation gives
\begin{equation}\label{dual}
 \partial_t\rho_t=-\diver\big(\rho_t\nabla(u+v)\big)
              =\beta\Delta\rho_t-\diver(\rho_t Z).
\end{equation}
Indeed $\nabla\log\rho_t=-\nabla u+\nabla v$.
This choice of drift preserves the same measures $\nu_t$
for each choice of diffusivity.

Write $f_i(t)$ for solutions of $\Lcal f_i=0$ with the
specified terminal values at time one. On $[s^2,1]$
these can be obtained on a smooth relatively compact exhaustion
with lateral data the constant exterior vector. After reversing
time, the equations on each domain are uniformly parabolic.
The maximum principle preserves the componentwise lower bounds
and the sum one. Local parabolic estimates and diagonal
compactness give a solution smooth on compact subsets up to
the terminal time. Here the terminal data are fixed and smooth
on each such subset, and the coefficients and the parabolicity
bounds there are independent of the exhaustion.

\paragraph{The differential inequality.}
Temporarily write $f=f(t)$ and set $q_i=\int f_i(1)\,d\nu_1$.
Define
\[
      D=\sum_i f_i\log(f_i/q_i),\qquad
      A=A_f,\quad J=\tr A,\qquad W=D-aJ.
\]
We have $\Lcal D=\beta J$ and, by the Bochner formula,
\begin{align*}
 \Lcal J={}&2\beta\sum_i f_i\left(|\Hess\log f_i|^2+
              \Ric(\nabla\log f_i,\nabla\log f_i)\right)
                        -2\ip{A}{\nabla Z}\\
       \ge{}& 2\beta |A|^2-2\ip{A}{\nabla Z}.
\end{align*}
In detail, for $\phi=\log f_i$ one has
$\Lcal\phi=-\beta|\nabla\phi|^2$.
In $\Lcal(f_i|\nabla\phi|^2)$ the resulting gradient term
cancels the cross term from the product rule. Commuting
the gradient with the drift leaves
$-2f_i\ip{\nabla_{\nabla\phi} Z}{\nabla\phi}$.
The inequality follows from nonnegative Ricci curvature
and Jensen's inequality since
\[
          \sum_i f_i\Hess\log f_i
                   =\sum_i\Hess f_i-A=-A .
\]
Since $A$ is positive semidefinite and $0<\beta\le1/2$, we
may replace $\Hess u$ in the pairing $\ip{A}{\nabla Z}$ by its
positive part to bound $\Lcal W$ from above. Put
$T=(1-\beta)(\Hess u)_++(1+\beta)\Hess v$.
The cancellation $a'=\beta$ and completion of the square give
\begin{equation}\label{point}
 \Lcal W\le -2a\beta |A|^2+2a\ip{A}{T}\le t|T|^2 .
\end{equation}

\paragraph{Integration on a complete manifold.}
For a smooth scalar $U$, using \eqref{dual} and integrating
the cross term by parts gives the exact compactly supported
identity
\begin{align}
 \frac{d}{dt}\int\chi_R U\,d\nu_t
   &=\int\chi_R\Lcal U\,d\nu_t+
                   \int U E_R\,d\nu_t,\label{ibp}\\
 E_R&=-\beta\Delta\chi_R+
       \ip{Z-2\beta\nabla\log\rho_t}{\nabla\chi_R}.\nonumber
\end{align}
On $[\tau,1]$ these errors are supported in escaping annuli
and uniformly bounded for the fixed data, by \eqref{grad} and
the bounded gradient of $v$. Applying \eqref{ibp} first to $f_i$
gives $\int f_i(t)\,d\nu_t=q_i$. Applying it to the bounded $D$,
with $\Lcal D=\beta J$ and $\beta\ge s/2$, gives
$\int_\tau^1\int J\,d\nu_t\,dt<\infty$ by Fatou's lemma.
Thus the integrated error for $W$ also vanishes. By \eqref{point},
\[
 \int W(1)\,d\nu_1\le\int W(\tau)\,d\nu_\tau
                         +\int_\tau^1 t\int|T|^2\,d\nu_t\,dt .
\]
For the initial term use Fatou's lemma on $aJ$ with its negative sign.
The cost is finite by Lemma~\ref{weighted}, so this also gives
$\int J(\tau)\,d\nu_\tau<\infty$.

\paragraph{The initial term.}
For a smooth function $F$ with $0<\inf F\le\sup F<\infty$,
\[
 \operatorname{Ent}_{\mu_\tau}(F):=
 \int F\log F\,d\mu_\tau-\mu_\tau(F)\log\mu_\tau(F)
 \le\tau\int\frac{|\nabla F|^2}{F}\,d\mu_\tau .
\]
Indeed for data constant off a compact set, differentiation
of $P_t(F_t\log F_t)(o)$ with $F_t=P_{\tau-t}F$ gives
$P_t(|\nabla F_t|^2/F_t)(o)$, nondecreasing by the reverse
Bochner identity in \eqref{diss}. Integrate from $0$ to $\tau$.
Smooth finite-energy data follow by replacing $F$ by
$1+\chi_R(F-1)$ and passing to the limit.
Apply this to $F_i=g_\tau f_i(\tau)$ and sum. Since $\sum f_i=1$
the gradient cross terms cancel, giving
\[
 \int W(\tau)\,d\nu_\tau
 \le \tau I_v(\tau)-\operatorname{Ent}_{\mu_\tau}(g_\tau)
 \le \tau I_v(1)\le L .
\]

\paragraph{The integrated cost.}
Using $|(\Hess u)_+|^2=|\Hess u|^2-|(\Hess u)_-|^2$ we have
\[
 \int_\tau^1 t\int |T|^2\,d\nu_t\,dt
 \le \int_\tau^1 t\left(B_u(t)-\int|(\Hess u)_-|^2\,d\nu_t\right)dt+C .
\]
Indeed the mixed term is bounded by
$3(\int_0^1 t^2 B_u)^{1/2}(\int_0^1 B_v)^{1/2}$ and the remaining
$v$ term by $\tfrac94\int_0^1 B_v$, both bounded by \eqref{crosst}.

For $t\le1/2$ we have $g_t\ge c(n,L)$ on $B_1(o)$. Choose
$A_0=A_0(n,L)$ so that $L\mu_1(M\setminus B_{A_0}(o))\le1/2$ using
\eqref{gauss}. Then $\int_{B_{A_0}(o)}g_1\,d\vol\ge cV(1)$ by
normalization. The time $1-t$ kernel from $B_1(o)$ is bounded
below on $B_{A_0}(o)$ by $c(n,L)/V(1)$, proving the claim.
The interval $[1/2,1]$ costs at most a constant by
\eqref{per:fisher}. To pass from $\nu_t$ to $\mu_t$ in the
negative term it remains to bound
\[
 \int_0^{1/2} t\int_{M\setminus B_1(o)}|\Hess u|^2\,d\mu_t\,dt .
\]
Take a smooth cutoff $\eta$ vanishing on $B_{1/2}(o)$ and equal
to one outside $B_1(o)$, with bounded gradient and Laplacian.
For $F=p_t|\nabla u|^2$, the heat identity in \eqref{diss} gives
\[
 2\int\eta|\Hess u|^2\,d\mu_t\le
 -\frac d{dt}\int\eta F\,d\vol+\int F\Delta\eta\,d\vol .
\]
This holds in integrated form by the same cutoff argument.
Both integrals on the right before differentiation are
$O(t^{-1}e^{-c/t})$ by \eqref{gauss}--\eqref{grad}. Multiply by
$t$ and integrate by parts. Together with \eqref{mainheat} this
proves \eqref{key}.

To allow vanishing weights, first take
$(g_1+\epsilon)/(1+\epsilon)$ with strictly positive
terminal labels. The bounds in \eqref{wt} are preserved
since $L\ge1$. Let $\epsilon\downarrow0$. For general
labels use $(f_i+\epsilon)/(1+m\epsilon)$.
Entropy converges by its continuous formula on the finite
simplex. The energy integrand increases to the one specified
above as $\epsilon$ decreases to zero, since $df_i=0$
where $f_i=0$. This proves the proposition.
\end{proof}

\section{Two harmonic coordinates and the diameter alternative}\label{patch}
We give the local geometric input with its scale dependence.
All derivatives in this section are in the metric for which
the outer radius is one. Let $\lambda=d\vol/V(1)$.

\begin{prop}\label{local}
Fix $b>0$, $A_0<\infty$ and $0<\kappa<1$.
Suppose $d(o,z)\le A_0$ and $F:B_{4b}(z)\to\R^2$ is smooth.
Write $G_{\alpha\gamma}=
\ip{\nabla F_\alpha}{\nabla F_\gamma}$. Assume
\begin{align}
 |dF|&\le A_0,\qquad
 \int_{B_{4b}(z)}|\Hess F|^2\,d\lambda\le A_0,\nonumber\\
 \lambda\big(B_b(z)\cap\{\det G\ge\kappa\}\big)&\ge\kappa .
                                                    \label{patchcond}
\end{align}
There exists $c=c(n,b,A_0,\kappa)>0$ such that
\begin{equation}\label{patchgain}
 \frac{V(1)}{V(s)}\ge c\,s^{-2}
      \exp\left(c\int_{s^2}^1 t\mathcal N(t)\dd t\right)
                  \qquad (0<s\le1).
\end{equation}
\end{prop}

\begin{proof}
All bounds in this proof may depend on the displayed data.
We construct the terminal weight first. Take a smooth
spatial cutoff supported in $B_{2b}(z)$, equal to one on
$B_b(z)$ and with gradient bounded by $C(n)/b$ as in
Section~\ref{heat}. Multiply it by a smooth
function of $\det G$ between zero and one, vanishing on
$(-\infty,\kappa/2]$ and equal to one on $[\kappa,\infty)$.
Write $\psi$ for the product. We have
\[
      |\nabla\psi|\le C(1+|\Hess F|),\qquad
      Z_0=\int\psi^2\,d\mu_1\ge c>0 .
\]
Indeed by \eqref{gauss} the density of $\mu_1$ relative
to $\lambda$ is bounded above and below on the region
in question. Also $\lambda(B_{4b}(z))\le C$ by
Bishop--Gromov comparison at $o$. The function
$g_1=\psi^2/Z_0$ therefore satisfies \eqref{wt} in the
nonnegative sense by \eqref{patchcond} and
\[
           \int_{\{g_1>0\}}\frac{|\nabla g_1|^2}{g_1}\,d\mu_1
                            \le 4 Z_0^{-1}\int|\nabla\psi|^2\,d\mu_1 .
\]

\paragraph{A finite partition in the two coordinates.}
Extend $F$ by a cutoff to a smooth map constant off a compact set,
unchanged near $\supp\psi$. Put $h_0=V(1)p_1g_1$ and define
\[
 Y_\alpha=h_0\sum_\gamma (G^{-1})_{\alpha\gamma}\nabla F_\gamma,
 \qquad \alpha=1,2,
\]
extended by zero outside the region of invertibility. On the
support, $G$ and $G^{-1}$ are uniformly bounded. The product
rule, \eqref{gauss}--\eqref{grad} and \eqref{patchcond} give
$\int|\diver Y_\alpha|\,d\lambda\le C$. The key identity is
$Y_\alpha F_\gamma=h_0\delta_{\alpha\gamma}$.

Put $\delta=\sqrt s$ and choose smooth functions $\theta_i$ on
$\R$ with $\sum_i\theta_i^2=1$, bounded overlap, support intervals
of length $C\delta$ and $|\theta_i'|\le C/\delta$. Normalized
translates of a bump on $\delta\Z$ suffice. Write $u_i=\theta_i^2$
and take $f_{ij}=u_i(F_1)u_j(F_2)$. Only finitely many occur.
Bounded overlap gives $S(f)\le C$ and, by differentiating the
products $\theta_i(F_1)\theta_j(F_2)$,
$s\Jcal_{\nu_1}(f)\le Cs/\delta^2=C$.

Let $U_i(x)=\int_{-\infty}^x u_i(t)\,dt$, so $0\le U_i\le C\delta$.
Integration by parts in the first coordinate gives
\begin{align*}
 q_{ij}=\int f_{ij}\,d\nu_1
 &=-\int U_i(F_1)u_j(F_2)\diver Y_1\,d\lambda\le C\delta\,a_j,\\
 a_j&=\int u_j(F_2)|\diver Y_1|\,d\lambda .
\end{align*}
The other coordinate gives $q_{ij}\le C\delta\, b_i$ analogously.
Since $\sum_j a_j+\sum_i b_i\le C$, multiplying the two bounds
and summing yields $\sum_{ij}q_{ij}^2\le C\delta^2$. Thus
\[
 \Ical_{\nu_1}(f)-s\Jcal_{\nu_1}(f)
      \ge -\log\sum_{ij}q_{ij}^2-C\ge\log(1/s)-C
\]
by Jensen's inequality. Apply \eqref{key} and exponentiate.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lines}]
Suppose that a limit at radii $R_j\to\infty$ is neither a
line nor a closed half-line. It is unbounded since a ray from
$p$ survives in the limit. By Cheeger--Colding \cite{CC} it
has a regular point, meaning one whose tangent cones are all
the same Euclidean space. No regular point can have a line
as tangent space. Otherwise Chen \cite[Theorem 1.1]{Chen}
would make the limit a one-dimensional topological manifold
with possible boundary. Completeness, unboundedness and the
length metric would then give one of the two excluded spaces,
by arclength parametrization. Thus at a regular point the
tangent space has at least two independent Euclidean directions.

Write $o=p$. Use $g_j=R_j^{-2}g$ and divide its volume measure by
the volume of the unit ball at $o$. Denote the normalized
measure by $\lambda_j$ and balls in this metric by $B^j$.
Take $z_j$ converging to such a point $z$. For a small fixed
$b>0$, after rescaling distances again by $b^{-1}$, a sufficiently
large fixed ball at $z$ is as close as desired to a ball in a
product $\R^2\times\R^{l-2}$ for some $l\ge2$. We use only
the first two coordinates.
The required size and accuracy are those of the harmonic
splitting map theorem \cite[Lemma 1.21(2)]{CN}, with
working radius four.
Choose the initial approximation strictly better than
required, so it holds for all large $j$ as well.

Use a splitting tolerance smaller than $\epsilon$ by a
dimensional factor to allow summation of the component
estimates in \cite[Definition 1.20]{CN}. Multiplying the
maps by $b$ and returning to $g_j$ gives
\[
 |dF_j|\le C(n),\qquad
 \frac{1}{\lambda_j(B^j_{4b}(z_j))}
    \int_{B^j_{4b}(z_j)}
       \left(|G_j-\mathrm{Id}|^2+b^2|\Hess F_j|^2\right)d\lambda_j
        \le \epsilon^2 ,
\]
where $\epsilon$ can be chosen sufficiently small depending
only on $n$. Here $G_j$ is the Gram matrix of the component
gradients. By volume doubling this makes the proportion of
$B^j_b(z_j)$ on which $\det G_j\ge1/2$ at least one half.
The measures of these fixed-radius balls are bounded above
and below uniformly in $j$, by Bishop--Gromov comparison
and the bounded distances to $o$. Thus the hypotheses of
Proposition~\ref{local} hold with fixed constants. Set $s=1/R_j$.
Under $t\mapsto R_j^2t$ the squared Hessian norm acquires a
factor $R_j^4$ which cancels the two time factors in $t\,dt$.
Thus \eqref{patchgain} gives in the original metric
\begin{equation}\label{patchglobal}
       V_M(R_j)\ge c V_M(1)R_j^2\exp(c\mathcal L(R_j)).
\end{equation}
Even the bound without the exponential contradicts $V_M(R)=o(R^2)$.
\end{proof}

The estimate \eqref{patchglobal} uses only the presence of a
regular point of dimension at least two in the chosen limit.
We will use it with no lower growth assumption in Part~IV.

\section{Prescribing powers on the base and the universal cover}
We now turn to Theorems~\ref{main} and~\ref{allcovers}. We use
\eqref{countest} to separate the volume estimates from the
construction of the metric on the cover.

\subsection{The required estimates on compact pieces}
Put $q_j=2^{j+1}$ for $j\ge0$. Throughout the construction choose
one of the two sequences
\[
           Q_j=q_j\quad\text{for all }j,\qquad
       \text{or}\qquad Q_j=1\quad\text{for all }j.
\]
The first prescribes growth on the quotient and the second
prescribes growth on the universal cover.

\begin{prop}\label{stage}
Fix $n\ge6$, $2<\alpha<n$ and either choice of $Q_j$. Given
any positive lower bounds $L_j^{\min}$, there are a complete simply
connected open $n$-manifold $(X,o)$ of positive Ricci curvature,
a free properly discontinuous isometric action of
$\Gamma=\bigcup_j\Gamma_j\cong\pru$ with $\Gamma_j$ cyclic of
order $q_j$, and a compact exhaustion
$o\in K_0\subset\operatorname{int} K_1\subset\cdots$
with scales $s_j\ge L_j^{\min}$, $s_{j+1}\ge10s_j$, satisfying the following.
\begin{enumerate}
\item $\Gamma_j$ preserves $K_j$, and $\gamma K_j\cap K_j$
is empty for every $\gamma\notin\Gamma_j$.
\item The intrinsic diameter of $K_j$ is at most $5s_j$, and
$d_X(o,\partial K_j)>s_j/4$.
\item With constants uniform in $j$ and $R$,
\begin{equation}\label{stagevol}
                 V_X(R)\as Q_j R^\alpha
                      \qquad(s_j\le R<s_{j+1}).
\end{equation}
\end{enumerate}
\end{prop}

\begin{proof}[Proof of Theorem~\ref{main} assuming Proposition~\ref{stage}]
For $s_j\le R<s_{j+1}$ all the translates of $o$ by $\Gamma_j$
are within $5R$ of $o$. The ball of radius $R/4$ about $o$ lies
in $K_{j+1}$, so it contains no translate by an element outside
$\Gamma_{j+1}$. Hence $N_o(5R)\ge q_j$ and $N_o(R/4)\le 2q_j$.
By \eqref{countest},
\[
      \frac{V_X(R/8)}{2q_j}\le V_M(R)\le\frac{V_X(6R)}{q_j}.
\]
Apply Bishop--Gromov comparison on $X$ to compare both outside
volumes with $V_X(R)$ before using \eqref{stagevol}. This order
avoids any assumption that the three radii lie in the same
interval. We obtain
\begin{equation}\label{bothvol}
  V_M(R)\as\frac{V_X(R)}{q_j}\as\frac{Q_j}{q_j}R^\alpha
                       \qquad (s_j\le R<s_{j+1}).
\end{equation}
Choosing $Q_j=q_j$ proves \eqref{mainpowers}.

For the last assertion choose $L_j^{\min}\ge4$ so large that
$H(L_j^{\min}/4)\ge q_{j+1}$. If $s_j/4\le R<s_{j+1}/4$, the ball
$B_R(o)$ lies in $K_{j+1}$. At most $q_{j+1}$ points of any
fiber belong to this set. Consequently $V_X(R)\le q_{j+1}V_M(R)
\le H(R)V_M(R)$. The divergence follows from \eqref{divratio}.
\end{proof}

\begin{cor}\label{other}
For every $n\ge6$ and $2<\alpha<n$ there is a complete open
$n$-manifold with $\Ric_M>0$ and $\pi_1(M)\cong\pru$ such that
\[
 V_X(R)\as R^\alpha,\qquad V_M(R)=o(R^\alpha),\qquad
 \lim_{R\to\infty}\frac{\log V_M(R)}{\log R}=\alpha.
\]
\end{cor}
\begin{proof}
Use $Q_j=1$ and $L_j^{\min}=\exp(q_j)$ in Proposition~\ref{stage}.
Then $q_j\le\log R$ in \eqref{bothvol}.
\end{proof}

\subsection{A description of one step}
From here through Section~\ref{sec:group}, the letter $p$ denotes
a dimension. The basepoint in the cover is still denoted by $o$.
Write $m=u+1$. The angular sphere will be $S^m$ with orbits $S^u$.
The other factor $F$, of dimension $p$, carries its unit round or
unit product metric $\sg$. We use the following choices.
\[
\begin{array}{c|cccc}
 n & m & u & F & p\\ \hline
 6 &2&1&S^3&3\\
 7 &3&2&S^3&3\\
 n\ge8 &2&1&S^3\times S^{n-6}&n-3
\end{array}
\]
In all cases $1+m+p=n$, $F$ is simply connected and
$\Ric_F\ge \sg$. The circle acts on the first $S^3$ of $F$ by
left Hopf rotations and trivially on the remaining factor, if present.
Set
\begin{equation}\label{exp}
 k=\frac{\alpha-2}{n-2},\quad d=1+(u+p)k=\alpha-1,\quad
 a=\frac{d}{n-1},\quad g_*=\sg+\tg,\quad
 \cV=\vol(F\times S^m,g_*).
\end{equation}
Both $k$ and $a$ lie strictly between zero and one. On the long
part of a neck the meridian contributes one power of the radius
and the $u+p$ remaining directions contribute $k$ powers each.
The volume of a slice is kept of order $Q_j R^d$ as its shape changes.
On the final cylinder all $n-1$ directions can grow at rate $a$
in logarithmic coordinates.

A completed compact stage $K_j$ has boundary $F\times S^m$ with
metric $b^2g_*$ and outward second fundamental form
\begin{equation}\label{ind}
      b^{n-1}=Q_j s^d,\qquad \II_{\rm out}=(a/s)g_{\partial},
                  \qquad s=s_j .
\end{equation}
Here $\II(X,Y)=\ip{\nabla_X\nu}{Y}$ for the indicated normal $\nu$.
The generator acts on the boundary by a Hopf rotation of angle
$2\pi/q_j$ on $F$ alone. At each stage $s$ may be taken arbitrarily
large for the given $Q_j$, so $b/s$ may be as small as required.
All comparison constants below are independent of $j$ unless
explicitly indicated. They may depend on $n,\alpha$ and on the
fixed choices in the construction.

The ratio
\[
              \frac bs=\left(\frac{Q_j}{s^{n-\alpha}}\right)^{1/(n-1)}
\]
explains the upper restriction on $\alpha$. The lower restriction
makes $k$ positive, so that the concavity of the expanding factor
$F$ can contribute positive radial Ricci curvature.

Starting from two copies of $K_j$, we extend each boundary by
a neck, keeping its slice volume comparable to $Q_j(s+x)^d$
at distance $x$ along the neck. A region $P_c$ with two holes
joins their far ends. A generator of order $2q_j$ exchanges
the holes. Its square acts on each copy by the old generator.
The angular part of this exchange remains visible on the outer
boundary of $P_c$. A final cylinder changes the boundary metric
and its parametrization until the action again has the form
required in \eqref{ind}. The cylinder may be very long. Its
volume profile has estimates independent of the length of this
change of action.

We first work with a piecewise smooth metric. At every interface
the sum of the two outward second fundamental forms will be positive
definite. We use \cite[Lemma 3.2]{WY} for relative equivariant
smoothing with a uniform metric comparison in disjoint collars.

\section{The angular region}\label{sec:inputs}
Fix $r_0>0$ with $5r_0<\pi/8$. Use $0\le y<5r_0$ throughout the
angular chart. Put $\ell_0=\cos r_0$, and choose
$\ell_0^2<\xi_*<1$. Our rotational angular model is adapted from \cite[Section 4 and Lemma A.1]{WY} in the coordinates
used below. Given $0<W<1$ sufficiently small, choose a smooth
nonincreasing cutoff $\xi$ equal to $1$ near zero and $\xi_*$ away
from zero so that
\[
 P(y)=\sin y\exp\!\left(\int_0^y(\xi(v)-1)\cot v\,dv\right),
 \qquad P(r_0)= W\sin r_0 .
\]
Indeed take $\xi=\xi_*+(1-\xi_*)\chi(y/\delta)$ with $\chi$ equal
to one through $1$ and zero from $2$ on. The ratio $P(r_0)/\sin r_0$
depends continuously on $\delta$ and goes from $0$ in the limit
$\delta\downarrow0$ to $1$ for $\delta\ge r_0$.
Then $P$ is increasing, equals $\sin y$ near zero and satisfies
\begin{equation}\label{cutoff}
  (P'/P)\tan y=\xi,\qquad
  -P''/P=-\xi'\cot y+\xi+\xi(1-\xi)\cot^2 y\ge\xi_* .
\end{equation}

Use the metric
\begin{equation}\label{body}
       \cot^2 r_0\,(dy^2+\cos^2y\,dz^2+P(y)^2\go),
\end{equation}
with the round orbit collapsing at $y=0$. Take the angular ball
of radius $4r_0$ about $z=0$ on that axis, and remove the interiors
of the balls of angular radius $r_0$ about $z=\pm 2r_0$. The angular
distance to the axis point $z=z_0$ on each of the indicated
balls, before the constant rescaling, is
$\arccos(\cos y\cos(z-z_0))$, as is seen by
projection to the meridional round two-sphere and radial lifts. The
overall distance factor is $\cot r_0$. Thus the resulting $\Omega$
is a closed $(m+1)$-ball with two holes. The involution
$(y,z,v)\mapsto(y,-z,\mathcal R v)$, with $\mathcal R$ a reflection of $S^1$
for $u=1$ and the antipodal map on $S^2$ for $u=2$, exchanges the holes. Its
restriction to the outer boundary is meridian reversal together
with the map $\mathcal R$.

Before the constant scaling in \eqref{body} the meridional and mixed
sectional curvatures are $1,-P''/P,\xi$, with diagonal curvature
operator. When $u=2$ there is also the orbit curvature
$(1-(P')^2)/P^2\ge \xi_*$, by differentiating
$(P')^2+\xi_*P^2$ and using \eqref{cutoff}. On a sphere of angular radius $r$ about an axis point,
the principal curvatures (with multiplicities $1,u$) for the normal out of the ball, after
scaling, are
\[
                  \frac{\cot r}{\cot r_0}(1,\xi).
\]
For the second entry use $\partial_y\arccos(\cos y\cos(z-z_0))
=\cot r\tan y$ on that sphere. In particular, on each small
sphere the entries are positive and at most one. On the outer
sphere both have uniform positive lower bounds.

\subsection{A path in meridian arclength}
Parametrize a small sphere by polar angle $\phi\in[0,\pi]$ in
the meridional plane. Then $\sin y=\sin r_0\sin\phi$, and its
induced metric is
\[
     \ell_0^2(d\phi^2+\psi(\phi)^2 \go),\qquad
     \psi=P(y)/\sin r_0 .
\]
The Gauss equation and \eqref{cutoff} give
\[
      -\psi''/\psi\ge \xi_*,\qquad
      K_{\rm ang}:=\xi_*/\ell_0^2>1 .
\]
Indeed the ambient curvature is at least $\xi_*\tan^2 r_0$
and in a meridian plane the product of the principal curvatures is at least $\xi_*$.
Also $W\sin\phi\le\psi\le W$ since $P/\sin y$ is nonincreasing
and $P$ is increasing. The profile equals $\sin\phi$ near both poles.

For $z_1\in[0,1]$ set
\begin{equation}\label{psi}
 \psi_{z_1}=(1-z_1)\sin\phi+z_1\psi,\qquad
 M_{z_1}=1-z_1+z_1 W.
\end{equation}
Thus
\[
   -\psi_{z_1}''/\psi_{z_1}\ge\xi_*,\qquad
   M_{z_1}\sin\phi\le\psi_{z_1}\le M_{z_1}.
\]
Primes on these profiles mean $\phi$-derivatives. This interpolation
allows very small $W$ without losing the lower curvature bound.

By symmetry and concavity, each $\psi_{z_1}$ increases to the
equator and then decreases. Differentiating on the first half and
using symmetry gives
\begin{equation}\label{gradineq}
          (\partial_\phi\psi_{z_1})^2+\xi_*\psi_{z_1}^2\le 1 .
\end{equation}

\section{A neck with a growing factor}\label{sec:neck}
Choose $0<\epsilon<\min(1/20,a/4)$ and fix $C_*=4\sqrt{p+1}$.
Set $h=C_*b/\rho$ and choose $\rho,W$ by
\begin{equation}\label{params}
       \rho=\epsilon b/s,\qquad
       W^{uk}=(\rho/\ell_0)^{1+uk}.
\end{equation}
In particular $h=C_*s/\epsilon$. Since $a<1$, taking $s$ large
makes $\rho$ as small as required. Choose
$1<\Lambda<\sqrt{K_{\rm ang}}$, and put $\mu=K_{\rm ang}/\Lambda^2-1>0$.

To modify the orbit radius, choose a smooth nonincreasing
function $\kappa$ equal to $1$ on $(0,b]$ and $k$ on $[2b,\infty)$.
Define
\[
 f(y)=b\exp\left(\int_b^y \kappa(v)\frac{dv}{v}\right),\qquad f(0)=0 .
\]
Then $f(y)=y$ near zero, $f'>0$, $f''\le0$ by
$y^2f''/f=y\kappa'+\kappa^2-\kappa$, and
\begin{equation}\label{F}
       b(y/b)^k\le f(y)\le 2b(y/b)^k\qquad (y\ge b).
\end{equation}

In the local metric formulas below $Y$ denotes the uncompressed orbit radius. Use $t=r/h$ and $\tau=\log t$ on the neck. A dot means
$d/d\tau$. The metric is
\begin{equation}\label{neck}
  dr^2+A^2 d\phi^2+f(Y)^2\go+L^2\sg,
     \qquad Y=A\psi_{z_1},\qquad \lambda=\dot L/L .
\end{equation}
The functions $z_1,A,L$ depend solely on $\tau$, with $L(0)=b$.
The pole neighborhoods are smooth since $\psi_{z_1}=\sin\phi$ there
and $f$ is the identity near zero. Indeed $A$ is bounded on
each finite neck, so $f(Y)=A\sin\phi$ on a neighborhood of each
pole throughout that neck.

\subsection{Three intervals}
Let $D>1$ be a constant, to be fixed in Section~\ref{sec:reset}.
Fix a smooth cutoff $\zeta$ on $[0,1]$ increasing from zero to one
and constant near each endpoint. Choose
\[
       0<\theta_*<\min(k/2,k\mu/(4p)).
\]
We use a length $H$ depending on $n,k,r_0,\Lambda,\theta_*,\zeta$,
and a length $P_0$ that can be made arbitrarily large at each
stage after all other data are chosen.

\paragraph{I. Change the shape, $0\le\tau\le P_0$.}
Define
\[
 z_1=\zeta(\tau/P_0),\qquad
 A=\frac{r\rho}{C_*} M_{z_1}^{-uk/(1+uk)},\qquad
 \lambda=k+\sigma .
\]
The normalized meridian radius $A/r$ increases from $\rho/C_*$
to $\ell_0/C_*$.

\paragraph{II. Slow the expansion of $F$, $P_0\le\tau\le P_0+1$.}
Keep $z_1=1$, $A/r=\ell_0/C_*$, and decrease $\lambda$ by
\[
    \lambda=\theta_*+(k+\sigma-\theta_*)[1-\zeta(\tau-P_0)] .
\]

\paragraph{III. Enlarge the angular sphere, $P_0+1\le\tau\le\tau_1=P_0+1+H$.}
Keep $z_1=1$, $\lambda=\theta_*$ and set
\[
    A=r\ell_0\,\omega(\tau),\qquad
    \log\omega=-\log C_*+\log(C_*\Lambda)\,
           \zeta((\tau-P_0-1)/H).
\]
The first two derivatives of $\log\omega$ can be made as small
as required by increasing $H$, independently of $W$.

\paragraph{Compensation for the last two intervals.}
Put $I=\int_0^1(1-\zeta(v))\,dv$. Choose
\begin{equation}\label{comp}
 \sigma=\frac{\log D+(k-\theta_*)(1+H-I)}{P_0+I}.
\end{equation}
Take $P_0$ sufficiently large that $0<\sigma<\min(k,(1-k)/2)$.
Writing $r_1=h e^{\tau_1}$, $t_1=r_1/h$ and $L_1=L(\tau_1)$, we have
\begin{equation}\label{Lend}
  L_1=D b t_1^k,\qquad
   1\le \frac{L}{b t^k}\le D\,e^{(k-\theta_*)(1+H)},\qquad
  L/r\le b/h=\rho/C_* .
\end{equation}
Indeed $\int_0^{\tau_1}(\lambda-k)=\log D$,
$\log(L/(b t^k))$ is concave with endpoint values $0,\log D$,
and the possible decrease in the last two intervals is bounded
by $(k-\theta_*)(1+H)$. The final inequality uses $\lambda<1$.

\subsection{The Ricci tensor}
\begin{lemma}\label{necklemma}
For $H$ sufficiently large and then $P_0$ sufficiently large
at the given stage, \eqref{neck} has positive Ricci curvature.
The initial metric is $b^2g_*$ and the outward second fundamental
form is bounded below by $-(2/h)g_\partial$. At the terminal
boundary the principal curvatures in the increasing $r$ direction
are $1/r_1,\kappa(Y)/r_1,\theta_*/r_1$, with respective multiplicities $1,u,p$.
\end{lemma}
\begin{proof}
For the next computation, denote the logarithmic
meridian rate by $m_1$. At interior latitudes let $T_r=\partial_r$, $E=A^{-1}\partial_\phi$
and let $V$ denote the unit orbit direction. Put
\[
 m_1=\dot A/A,\qquad l=\dot Y/Y,\qquad
 Q=m_1(1-m_1)-\dot m_1,\qquad U=l(1-l)-\dot l,\qquad
 K=-\frac{r^2}{A^2}\frac{\partial_\phi^2\psi_{z_1}}{\psi_{z_1}} .
\]
The last quantity is the meridian sectional curvature of the
angular sphere before compression, in the metric scaled by $r^{-2}$. Let $\bar g=dr^2+A^2d\phi^2$.
Its Gaussian curvature times $r^2$ is $Q$. In the frame $(T_r,E)$,
\begin{equation}\label{mixed}
 -\frac{r^2}{Y}\Hess_{\bar g}Y=
 \begin{pmatrix}U&J\\J&K-m_1l\end{pmatrix},\qquad
 J=-\frac rY \dot z_1(\psi'-\cos\phi).
\end{equation}
The mixed formula follows by differentiating $EY=\partial_\phi\psi_{z_1}$
in $r$, since $\nabla_{T_r}E=0$. In particular $J$ vanishes on the
pole neighborhoods. The lower right entry also follows by the Gauss
equation.

For clarity, put $B=f(Y)$ in this calculation. The horizontal
block and the orbit entry in the doubly warped product are
\begin{align*}
 \Ric_{\rm hor}&=\Ric_{\bar g}
        -u B^{-1}\Hess_{\bar g} B-pL^{-1}\Hess_{\bar g}L,\\
 \Ric(V,V)&=(u-1)\frac{1-|\nabla B|^2}{B^2}
              -\frac{\Delta B}{B}
              -p\frac{\ip{\nabla B}{\nabla L}}{BL}.
\end{align*}
The corresponding entry on a unit vector along $F$ is bounded
below by
\[
 \frac{1-(p-1)|\nabla L|^2}{L^2}
           -\frac{\Delta L}L-u\frac{\ip{\nabla B}{\nabla L}}{BL}.
\]
All derivatives on the right are taken in $\bar g$. Substitution
of \eqref{mixed} shows that the $(T_r,E)$ block of $r^2\Ric$
is bounded below in the quadratic form sense by
\begin{equation}\label{block}
 \begin{pmatrix}
 Q+u\kappa U+p[\lambda(1-\lambda)-\dot\lambda] & u\kappa J\\
 u\kappa J & Q+u\kappa(K-m_1l)-p\lambda m_1
 \end{pmatrix},
\end{equation}
where $\kappa=\kappa(Y)$. The omitted term is
$-ur^2(f''(Y)/f(Y))\,dY\otimes dY\ge0$. The orbit entry and
each unit entry along $F$ satisfy respectively
\begin{align}
 r^2\Ric(V,V)&\ge \kappa\,[U+K-m_1l-p\lambda l]+(u-1)r^2\frac{1-|\nabla f(Y)|^2}{f(Y)^2},\label{circle}\\
 r^2\Ric_{F}&\ge (r/L)^2-\dot\lambda
                        -\lambda(p\lambda-1+m_1+u\kappa l).\label{large}
\end{align}
All remaining mixed entries vanish. For example, the correction
from warping $F$ on the meridian and orbit is obtained from the
Hessian of $L$ with principal entries ${m_1}L'/r,\kappa l L'/r$,
where $L'$ here denotes the $r$ derivative.

The extra term for $u=2$ is nonnegative. In fact
\[
 |\nabla Y|^2=(\partial_\phi\psi_{z_1})^2+
                 (lA/r)^2\psi_{z_1}^2\le1 .
\]
Here \eqref{gradineq} applies since $|l|A/r\le\sqrt{\xi_*}$.
On I and II this follows from $|l|\le2$ for sufficiently large
$P_0$ as shown below, and $A/r\le\ell_0/C_*$. On III it follows
by taking $H$ large since $\Lambda\ell_0<\sqrt{\xi_*}$ and $l$
tends uniformly to one. Concavity gives $0<f'\le1$.

On interval I we have $K\ge C_*^2 K_{\rm ang}>16(p+1)$. For the fixed angular data
of this stage, taking $P_0\to\infty$ yields uniformly
\[
            m_1,l=1+o(1),\qquad Q,U,J=o(1).
\]
Indeed $m_1=1-\frac{uk}{1+uk}(\log M_{z_1})^{\displaystyle\cdot}$ and
$l=m_1+\dot z_1(\psi-\sin\phi)/\psi_{z_1}$. The ratios of the profiles
and their needed derivatives are bounded at a fixed stage by
compactness away from the poles and equality near them. Also
$r/A\le C_*/\rho$ and the derivatives of $z_1$ are of orders
$P_0^{-1}$ and $P_0^{-2}$. No uniform bound in $W$ is used.
Thus the first diagonal entry in \eqref{block} is bounded below
by a positive constant for large $P_0$, since
$k\le\lambda\le(1+k)/2$. The second entry has a positive lower
bound by $\kappa\ge k$ and $p\lambda\le2pk$. The determinant is
positive by the mixed bound. The same estimates give \eqref{circle}
strictly positive. On interval II, $m_1=l=1$, $Q=U=J=0$ and
$\dot\lambda\le0$. The same conclusion holds there since
$\theta_*\le\lambda\le k+\sigma$.

On interval III, $K\ge K_{\rm ang}/\Lambda^2=1+\mu$.
Here $m_1=l=1+\nu$ with $\nu=(\log\omega)^{\displaystyle\cdot}$,
$Q=U=-\nu-\nu^2-\dot\nu$ and $J=0$. At $\nu=\dot\nu=0$ the lower
bounds in \eqref{block} and \eqref{circle} are at least
$p\theta_*(1-\theta_*)$, $uk\mu-p\theta_*$ and $k(\mu-p\theta_*)$,
respectively. These are strictly positive. Choosing $H$ large
preserves the inequalities uniformly, since only a lower bound on $K$
is used. On all three intervals \eqref{large}
is positive by $L/r\le\rho/C_*$, $\dot\lambda\le0$ and $|m_1|,|l|\le2$
after the indicated choices. The estimates persist at the poles by
smoothness and the strict lower bounds on each stage.

The principal curvatures with normal $\partial_r$ are
$m_1/r,\kappa l/r,\lambda/r$. At the entrance $A=b$ and $Y\le b$.
At both endpoints $m_1=l=1$. This proves the boundary statements.
\end{proof}

\begin{lemma}\label{neckvol}
Let $x=r-h$ denote distance along the neck and $N_x$ its slice.
There are constants independent of $s,P_0,W,D$ such that
\begin{equation}\label{neckarea}
      c_k b^{n-1}t^d\le \area(N_x)\le C_k D^p b^{n-1} t^d .
\end{equation}
In particular $\area(N_x)\as Q_j(s+x)^d$ for fixed $D$.
\end{lemma}
\begin{proof}
Set $B=A M_{z_1}$. On interval I,
$B=b t M_{z_1}^{1/(1+uk)}$. It increases from $b$, as
$|(\log M_{z_1})^{\displaystyle\cdot}|$ can be made smaller than
$1/2$. It continues increasing on II and III. By concavity of $f$
and \eqref{psi},
\[
       f(B)\sin\phi\le f(Y)\le f(B).
\]
Integration and \eqref{F} give $\area(N_x)\as L^p A b^{u(1-k)}B^{uk}$.
On interval I the matching identity is
\[
          A B^{uk}=(b t)^{1+uk} .
\]
It also holds on II, and on III the right side gains the bounded
factor $(C_*\omega)^{1+uk}$. Apply \eqref{Lend} and use $d=1+(u+p)k$.
Finally $t=1+\epsilon x/(C_*s)$ and $b^{n-1}=Q_j s^d$.
\end{proof}

\section{The region joining the two necks}\label{sec:body}
Put $N=r_1-h$ for the neck length and $c=\Lambda r_1$. We arrange $N\ge10h$, so $c\as N$.
Scale \eqref{body} by $c^2$ and replace the orbit radius
$Y=c\cot r_0\,P(y)$ by $f(Y)$ using exactly the function from
the necks. Take the product with the factor $(F,L_1^2\sg)$. Call this region $P_c$ and its outer metric
$G_0=L_1^2\sg+g_\Sigma$.

\begin{lemma}\label{bodylemma}
The region $P_c$ has positive Ricci curvature and its two inner
boundaries match the terminal necks with positive sums of outward
second fundamental forms. Its exterior satisfies
\begin{equation}\label{centralarea}
 \II_\Sigma\ge c_0 c^{-1}g_\Sigma,\qquad \sec_\Sigma\ge c_0 c^{-2},
 \qquad
 \frac{\area(G_0)}{c^d}\as
       \frac{D^p\epsilon^d}{\ell_0(\Lambda C_*)^{pk}}\,\frac{b^{n-1}}{s^d}.
\end{equation}
The exterior principal curvatures on the factor $F$ vanish.
Moreover
\begin{equation}\label{centraldiam}
    \diam(P_c)\le C_2 c,\qquad \vol(P_c)\le C_2 c\,\area(G_0).
\end{equation}
The comparison constants here are independent of $s,D,P_0$ and $Q_j$.
\end{lemma}
\begin{proof}
For the orbit warp the mixed sectional curvature matrix
$-\Hess Y/Y$ on the meridional surface is positive definite.
The change to $f(Y)$ multiplies it by $\kappa(Y)$ and adds
$-(f''/f)dY\otimes dY\ge0$. The horizontal curvature stays positive.
For $u=2$ the orbit plane has positive curvature since
$|\nabla f(Y)|\le P'(y)<1$ off the axis. At the axis $f$ is the identity. The product with the factor $F$
has positive Ricci curvature.

At the inner sphere $A(r_1)=c\ell_0$ and the orbit radius before
compression is $c\ell_0\psi(\phi)$ on both sides. Before compression
the neck principal curvatures on the angular sphere are $1/r_1>1/c$,
while those of the central region are bounded below by $-1/c$.
Compression multiplies both orbit entries by the same positive
$\kappa$, leaving the meridian entries unchanged. On the factor $F$
the sum is $\theta_*/r_1>0$. The outer angular sphere has the asserted
lower shape bound with coefficient
$\eta=k\xi_*\cot(4r_0)/\cot r_0$ by $\kappa\ge k$ and
\eqref{cutoff}. The Gauss equation gives a sectional curvature
lower bound of $\eta^2/c^2$ on $\Sigma$.

Write $w=\ell_0 W$, so $w^{uk}=\rho^{1+uk}/\ell_0$.
The outer meridian has length comparable to $c$. On a fixed positive
fraction of its length $y\ge r_0$ and $Y\ge cw$, while $Y\le4cw$
throughout $P_c$ by concavity of $P$. At the end of the neck
$B=cw\ge b$. Thus
\[
 \area(G_0)\as L_1^p c f(cw)^u
      \as D^p b^{p+u(1-k)} t_1^{pk} c^{1+uk}w^{uk} .
\]
Use $c=\Lambda h t_1$ and \eqref{params} to obtain
\eqref{centralarea}. The meridional domain is fixed up to scale,
of diameter $O(c)$ and area $O(c^2)$. Meridional paths lift at
constant orbit variable. Changing that variable costs at most
$\pi f(4cw)\le4\pi cw$. For the volume bound use
$f(4cw)\le4f(cw)$ and for the remaining diameter use $L_1\le c$ by
\eqref{Lend}. This gives \eqref{centraldiam}.
\end{proof}

\section{A cylinder with a prescribed terminal scale}\label{sec:reset}
Write $q=q_j$. The action at the outer boundary of $P_c$ will have order $2q$.
Its generator acts by a left Hopf rotation of angle $2\pi/(2q)$ on
$F$ and the involution of Section~\ref{sec:inputs} on $\Sigma$.
We describe a cylinder starting at $G_0$ with this action. Its terminal
metric will be a round product in coordinates where the same generator
acts only on $F$.

\subsection{Deforming the link}
The rotational metric on $\Sigma$ is invariant under meridian reversal
and the orbit involution $\mathcal R$. In meridian arclength $z\in[0,L_\Sigma]$
it has the form $dz^2+\varphi_\Sigma(z)^2\go$, where
$\varphi_\Sigma$ is the restriction of the compressed orbit
radius to the outer sphere. Interpolate $\varphi_\Sigma$ linearly
to $(L_\Sigma/\pi)\sin(\pi z/L_\Sigma)$. The two profiles have strictly negative
second derivative in the interior, identical first derivatives at
the poles, and the required odd pole expansions. The pole curvatures
stay positive by the cubic terms of these expansions. This gives an
invariant path through positive sectional curvature to a round $m$-sphere. For $u=2$ use also that the slope stays strictly between $-1$ and $1$ in the interior.
In the round identification the involution is a rotation by $\pi$ about an axis if $m=2$ and the antipodal map if $m=3$. The latter equals Hopf rotation by $\pi$.

The same reasoning applies after any separate constant scalings of
the two factors of $G_0$. After rounding, vary the two radii to reach
the unit product. The generator now lies in the circle action of
weights $(1,q)$ at angle $2\pi/(2q)$. Since $q$ is even,
\cite[Theorem 2.2]{BNS} for $m=2$ and \cite[Theorem 3.2]{BNS7} for $m=3$ give a smooth path of invariant positive
Ricci metrics from $g_*$ to $\Phi^*g_*$, where $\Phi$ conjugates
this circle action to the one of weights $(1,0)$. Here the weights refer to Hopf rotation on the first factor and to the chosen axial rotation or Hopf rotation on the angular sphere. If $F$ has a second factor, take the product of the path with its round metric and extend $\Phi$ by the identity. Reparametrize each
path to be constant near its ends. Only continuity in the $C^2$
topology would be needed for this input. Indeed one can interpolate
smoothly between sufficiently close samples, by openness of positive
Ricci curvature and linearity of invariance for a fixed action.
By multiplying the path metrics by
positive scalar constants depending smoothly on the path parameter,
we obtain a concatenated invariant path of \emph{constant total
$(n-1)$-volume} equal to the initial volume. The endpoint is a positive
multiple of $\Phi^*g_*$. Pointwise constancy of the volume form is
unnecessary. The diffeomorphism $\Phi$ is used only to parametrize
the terminal boundary. No extension across the preceding region
is required.

\subsection{Starting the cylinder}
Use $A$ and $F$ as subscripts for the angular and other factors. Let $y\ge0$ denote arclength on the cylinder, and set
$x=\log(1+y/T)$ for a scale $T$ to be specified. In this
and the next subsection primes on functions of $x$ denote
$x$-derivatives. Choose smooth
functions $w_A,w_F$ beginning with $(1/2,-1/(100p))$ and ending with
$(a,a)$, constant near $0$ and for $x\ge x_0$. They can be taken
on the line segment between these values with
\begin{equation}\label{rad0}
 \mathcal H-\mathcal H'-m w_A^2-p w_F^2\ge c_1>0,\qquad \mathcal H=m w_A+p w_F .
\end{equation}
Indeed $\mathcal H-m w_A^2-p w_F^2$ is concave in the pair, and positive at
both endpoints. A slow fixed interpolation makes $|\mathcal H'|$ small.
Put $P_i(x)=\int_0^x w_i(v)\,dv$ and initially use
\begin{equation}\label{begin}
            dy^2+ e^{2P_A(x)}g_\Sigma+
                       e^{2P_F(x)}L_1^2\sg .
\end{equation}
The radial Ricci curvature is \eqref{rad0} divided by $(T+y)^2$,
and the mixed Ricci entries vanish. In each unit tangential direction
the correction to the intrinsic slice Ricci curvature is
$-(w_i'+(\mathcal H-1)w_i)/(T+y)^2$. The intrinsic lower bounds are
$c_0 e^{-2P_A}/c^2$ and $e^{-2P_F}/L_1^2$. Since each $w_i<1$,
$T\ge C_1\max(c,L_1)$ suffices for strict positivity. The constant
$C_1$ depends only on the fixed choices of $k,r_0$ and rates.
Increase it so that $1/(2T)<c_0/c$. At the initial boundary the
outward curvatures of the cylinder are $-1/(2T)$ on $\Sigma$ and
$1/(100pT)$ on $F$. Hence the gluing inequality is strict.

For $x\ge x_0$ the link metric in \eqref{begin} is $e^{2ax}G$
for a fixed product metric $G$ on this stage. Set
\begin{equation}\label{reset}
       E_0=\exp\int_0^{x_0}(\mathcal H-d)\,dx,\qquad
       T=\left(\frac{E_0\,\area(G_0)}{\cV Q_{j+1}}\right)^{1/d}.
\end{equation}
Then $\area(G)=E_0\area(G_0)=\cV Q_{j+1} T^d$. By \eqref{centralarea},
$T/c\as D^{p/d}\epsilon$. We now fix $D$ large enough to ensure
$T\ge C_1 c$ at every stage. All constants in this choice are
independent of $P_0$. To summarize the order of choices, first
fix $H$ in Lemma~\ref{necklemma} independently of $D$ and $W$.
Fix $D$ by the preceding uniform estimate. At each stage choose
$s$ sufficiently large, determine $\rho,W$, and finally increase
$P_0$ until all the neck estimates hold. The parameter $H$ here
is a length in logarithmic coordinates and is unrelated to the
function in Theorem~\ref{main}.

\subsection{Changing the action}
Let $G_\lambda$, $0\le\lambda\le1$, be the path above starting at
$G$, normalized to have $(n-1)$-volume $\cV Q_{j+1} T^d$. Its last metric is
$Q_{j+1}^{2/(n-1)}T^{2a}\Phi^*g_*$. For $x\ge x_0$ continue \eqref{begin} by
\begin{equation}\label{late}
                     dy^2+ e^{2ax}G_{\lambda(x)} .
\end{equation}
We may postpone the start of the path as long as needed and
then follow it arbitrarily slowly. Here are the estimates verifying
that these choices suffice. Write $m_0>0$ for a common Ricci lower
bound on the fixed compact path in its own metrics. The shape
operator of a slice is $(T+y)^{-1}(a\Id+Z)$, where
$Z=\frac12\lambda' G_\lambda^{-1}\partial_\lambda G_\lambda$.
For $|\lambda'|+|\lambda''|\le\zeta\le1$ the norms of $Z$, its
$x$-derivative and its slice covariant derivative in $G_\lambda$
are at most $C_G\zeta$. The constant may depend on the entire path.

For $dy^2+g_y$ with $S=\frac12g_y^{-1}\partial_y g_y$, the normal
Ricci entry is $-\partial_y\tr S-\tr S^2$, the mixed entry is the
Codazzi contraction of $\nabla S$, and the tangential Ricci endomorphism
is the intrinsic one minus $\partial_y S+(\tr S)S$.
Consequently, for a unit tangential vector $U$ in \eqref{late},
\begin{align*}
 \Ric_{yy}&\ge [(n-1)a(1-a)-C_G\zeta](T+y)^{-2},\\
 |\Ric(\partial_y,U)|&\le C_G\zeta\, e^{-ax}(T+y)^{-1},\\
 \Ric(U,U)&\ge m_0e^{-2ax}-C_G(T+y)^{-2}.
\end{align*}
Choose $\zeta$ small enough that the first numerator is at least
$(n-1)a(1-a)/2$ and $C_G^2\zeta^2<(n-1)a(1-a)m_0/4$. Start the deformation
so late that the last lower bound is at least $(m_0/2)e^{-2ax}$,
which is possible because $a<1$. Positivity follows by the determinant
test. The waiting region satisfies \eqref{begin}. A rescaled smooth
cutoff gives the required $\lambda$ from zero to one.

After the change of coordinates $\Phi$, the metric is exactly
$dy^2+Q_{j+1}^{2/(n-1)}(T+y)^{2a}g_*$ on the terminal interval. Stop at any sufficiently
large $Y_0$ and define
\begin{equation}\label{next}
            s'=T+Y_0,\qquad b'=Q_{j+1}^{1/(n-1)}(s')^a .
\end{equation}
The generator now acts by a pure Hopf rotation. Equation~\eqref{ind}
holds with $(s',b')$. On the whole cylinder the $(n-1)$-volume $A(y)$
satisfies
\begin{equation}\label{cylvol}
             A(y)\as Q_{j+1}(T+y)^d,\qquad 0\le y\le Y_0 .
\end{equation}
For $x\ge x_0$ there is equality with $\cV Q_{j+1}(T+y)^d$ by the volume
normalization. On $0\le x\le x_0$ use the single fixed profile
$\exp\int_0^x(\mathcal H-d)\,dv$ relative to $E_0$. Neither the length of
the waiting period nor the size of the curvature bounds for the
deformation path enters \eqref{cylvol}.

\section{Assembly and covering group}\label{sec:group}
\paragraph{Initialization.}
Start with $(F,B_0^2\sg)$ times a closed geodesic ball of radius $\pi B_0/4$
in the round $S^{m+1}$ of radius $B_0$. The order-two group acts antipodally on
the Hopf three-sphere of $F$ and trivially elsewhere. On the boundary the angular sphere has positive constant
curvature and outward principal curvature $1/B_0$. The $F$
directions have zero second fundamental form. Apply the cylinder
construction with this boundary in place of $G_0$. The path only
needs to change the relative scales of the two factors, followed
by volume normalization, with no change of action. In \eqref{reset}
use $Q_0$ in place of $Q_{j+1}$, giving $T\as B_0^{(n-1)/d}$. Since $(n-1)/d>1$, a sufficiently large $B_0$
ensures all initial gluing and curvature inequalities. Stop late
enough to obtain an arbitrarily large first scale $s_0$. This gives
a simply connected compact piece $K_0$ satisfying \eqref{ind} with
a free cyclic action of order two.

\paragraph{Doubling the group.}
Suppose $K_j$ has group $\Gamma_j$ of order $q=2^{j+1}$.
To the two holes of $P_c$ attach two copies of the neck and then
two copies of $K_j$ at their entrances. The boundary metrics agree.
At the latter interfaces the sum of the outward second fundamental
forms is bounded below by $(a-2\epsilon)g_{\partial}/s>0$ by
Lemma~\ref{necklemma}. At the outer boundary attach the cylinder
just constructed, with $s'=s_{j+1}$ chosen as large as needed.
This defines $K_{j+1}$, with one copy of $K_j$ distinguished.

On $P_c$ let the new generator act by the Hopf rotation of angle
$2\pi/(2q)$ and the involution of $\Omega$. Parametrize the two small
spheres by identifications carried into one another by the involution.
Then on the necks the generator exchanges the copies with the same
Hopf rotation and the identity in the angular sphere coordinates.
These are isometries and the square acts by the old boundary action.
More explicitly, if $g$ denotes the generator on $K_j$, let the
new generator take the first copy identically to the second, and
the second back to the first by $g$. Choose the first attachment
equivariant for $g$ and the square of the new generator and define
the second attachment by transport under the new generator. Equality
of the square actions ensures compatibility on both interfaces.

This action extends over the cylinder by its construction. It is free
on the new regions because every nonidentity power acts nontrivially
by Hopf rotation in the original coordinates. On the old copies odd
powers exchange them, and nontrivial even powers act freely by the
induction hypothesis. Thus $\Gamma_{j+1}$ is cyclic of order $2q$
and contains $\Gamma_j$ via the square of its generator. The $(m+1)$-ball
with two holes is simply connected, and all the boundary links are
simply connected. Van Kampen's theorem applied along the tree of
pieces proves that $K_{j+1}$ is simply connected.

\paragraph{The limit.}
Let $X=\bigcup_j K_j$ under the distinguished inclusions. This is
a smooth open manifold, with the usual collars at the interfaces.
Since $K_j\subset\operatorname{int}K_{j+1}$, every compact set lies in
one stage. In particular $X$ is simply connected. The group
$\Gamma=\bigcup_j\Gamma_j\cong\pru$ acts freely. If an element lies
outside $\Gamma_j$, choose the least $\ell>j$ containing it in
$\Gamma_\ell$. It exchanges the two copies of $K_{\ell-1}$ and
thus takes $K_j$ disjointly off itself. This proves proper discontinuity.

The interfaces are locally finite. Choose the smoothing of each
orbit of interfaces by transporting a single choice invariant under
its finite stabilizer, using \cite[Lemma 3.2]{WY} on short
closed collars. Each stabilizer preserves both sides since the
action preserves the types of the adjacent pieces. One may choose
disjoint collars in every block and its copies, since each component
of the decomposition is compact with finitely many boundary components.
Equivalently, smooth each new interface at its first appearance and
repeat that choice in every subsequent copy. Reserve a collar at
each exposed boundary for its future attachment. The resulting
smooth invariant metric $g$ has $\Ric_g>0$ and
\begin{equation}\label{smooth}
               \tfrac12 g_{\rm pw}\le g\le 2g_{\rm pw}
\end{equation}
relative to the piecewise metric. Since the collars have disjoint
interiors, the comparison constants remain the same at every step. To leave $K_{j+1}$ from $K_j$ one must traverse its
whole final cylinder. We arrange $Y_0\ge s_{j+1}/2$ in \eqref{next}.
Hence metric balls lie in compact stages and the metric is complete.
Its quotient $M=X/\Gamma$ is complete, with universal cover $X$.
The quotient is open, since the nested quotients
$K_j/\Gamma_j$ embed in it and their interiors give an exhaustion
by proper subsets. Indeed any additional group element moves $K_j$
disjointly off itself.

\subsection{Ball estimates on the universal cover}
\begin{proof}[Completion of the proof of Proposition~\ref{stage}]
Fix $o$ in the interior of the initial product cap before the
first cylinder. First work with the piecewise smooth metric.
Use the notation
\[
  s=s_j,\qquad s'=s_{j+1},\qquad N=r_1-h,\qquad
  N\as c\as T,\qquad N\ge10s,\qquad Y_0=s'-T.
\]
The comparisons are uniform once $D$ is fixed. By the time we
choose $s'$, all parts of $K_{j+1}$ before the last cylinder,
as well as the entire nonconstant part of the cylinder deformation,
are fixed. Choose the terminal parameter large enough that
\begin{equation}\label{scale}
 \begin{gathered}
 s'\ge\max\{L_{j+1}^{\min},10s,10T,10N\},\qquad
 \diam_{\rm pw} K_{j+1}\le3s',\\
                  \vol_{\rm pw} K_{j+1}\as Q_{j+1}(s')^\alpha .
 \end{gathered}
\end{equation}
Also take $b'/s'$ small enough for the next neck.
Indeed the intrinsic diameter of the part preceding the cylinder
can be made less than $s'$, and its volume less than
$Q_{j+1}(s')^\alpha$. Every cylinder point can be joined to the
initial slice by a coordinate line of length at most $Y_0$.
The volume bounds follow by integrating \eqref{cylvol}, using
only the last half of the cylinder for the lower bound.
The same choices at initialization give $s_0\ge L_0^{\min}$ and the
corresponding diameter and volume estimates. Thus the constants
in \eqref{scale} do not accumulate with $j$.

Any path from $o$ to $\partial K_j$ crosses the last cylinder of
$K_j$ before its first exit. Its length in the smooth metric is
at least $s_j/(2\sqrt2)$ by \eqref{smooth}. The smooth intrinsic
diameter is at most $3\sqrt2\,s_j$. This proves the second
assertion of the proposition.

Fix $s\le R<s'$. For a uniform $C_3>1$ we claim
\begin{equation}\label{sandwich}
 \vol_{\rm pw} B^{\rm pw}_{R/4}(o)\le C_3 Q_j R^\alpha,\qquad
 \vol_{\rm pw} B^{\rm pw}_{C_3R}(o)\ge C_3^{-1}Q_j R^\alpha .
\end{equation}
The smaller ball lies in $K_{j+1}$. The radial coordinate on each
neck or cylinder measures arclength, so traversing an interval
of this coordinate costs at least the length of that interval.

If $s\le R\le N$, the small ball can meet only $K_j$ and the
first $R/4$ units of the adjacent neck. Conversely, the whole
first $R$ units of that neck lie within distance $3s+R$ of $o$,
by reaching the appropriate entrance point in $K_j$ and following
a coordinate line. By \eqref{neckarea},
\[
         \int_0^R\area(N_x)\,dx
              \as Q_j\int_0^R(s+x)^d\,dx\as Q_jR^\alpha.
\]
Together with \eqref{scale} this proves \eqref{sandwich} in
the first range.

If $N\le R<s'$, the two old copies, the two necks and $P_c$
have total volume at most $C Q_j N^\alpha$, by \eqref{scale},
\eqref{neckarea}, \eqref{centralarea} and \eqref{centraldiam}.
The small ball reaches at most $R/4$ units along the cylinder.
Its additional volume is therefore at most
$C Q_{j+1}R(T+R)^d\le C' Q_j R^\alpha$.
For the lower bound, the first $R/2$ units of the cylinder
exist by \eqref{scale}. Every point there can be reached from
$o$ by a path of length at most $3s+N+C_2 c+R/2$.
By \eqref{cylvol} this part has volume at least
$c_4 Q_{j+1}\int_0^{R/2}y^d\,dy\ge c_5Q_j R^\alpha$.
This establishes \eqref{sandwich}.

Finally \eqref{smooth} turns these two inequalities into an
upper bound for $V_X(R/(4\sqrt2))$ and a lower bound for
$V_X(\sqrt2 C_3R)$, up to dimensional factors. Bishop--Gromov
comparison for the smooth metric transfers both bounds to $R$,
proving \eqref{stagevol}.
\end{proof}

\section{Infinite generation at logarithmic order two}\label{sec:logfg}

The constants in Proposition~\ref{stage} may deteriorate as $k$
tends to zero. We change the exponent only at the exposed boundary
of a completed stage. Changing the coefficient in the volume law
lets the entire step, including its cylinder, use one exponent.

\begin{proof}[Proof of Theorem~\ref{logfg}]
Write
\[
 \alpha_j=2+\frac{1}{j+1},\qquad d_j=\alpha_j-1,\qquad
 k_j=\frac{\alpha_j-2}{n-2},\qquad a_j=\frac{d_j}{n-1}.
\]
Retain the groups of orders $q_j=2^{j+1}$. Fix
$0<\epsilon<\min\{1/20,1/(4(n-1))\}$. All other choices of
constants in a step may depend on $j$.

\paragraph{The coefficient in one step.}
At scale $s=s_j$ use the boundary condition
\begin{equation}\label{changing}
 b^{n-1}=U_j s^{d_j},\qquad
 \II_{\rm out}\ge (a_j/s)g_\partial,\qquad U_j>0.
\end{equation}
The boundary metric is $b^2 g_*$ with the same cyclic action as in
\eqref{ind}. In this step use $\alpha_j$ and put
$Q_j=Q_{j+1}=U_j$ in the metric formulas, keeping the group orders
$q_j,q_{j+1}$ unchanged. Indeed, the neck requires only that $b/s$
be sufficiently small, and \eqref{changing} gives the strict gluing
margin $(a_j-2\epsilon)/s$. In \eqref{centralarea} the factor
$b^{n-1}/s^{d_j}=U_j$ cancels the denominator $Q_{j+1}$ in
\eqref{reset}. Thus the same choice of $D$ as for $Q=1$ gives
the required bounds on $T/c$, independently of $U_j$.

After all the deformations the exact terminal metric is
\[
       dy^2+U_j^{2/(n-1)}(T+y)^{2a_j}g_* .
\]
Stop at $s'=s_{j+1}=T+Y_0$ as late as desired. Its boundary
satisfies \eqref{changing} for the next step upon setting
\begin{equation}\label{relabel}
 U_{j+1}=U_j(s')^{d_j-d_{j+1}} .
\end{equation}
In fact the outgoing curvature is $a_j/s'\ge a_{j+1}/s'$,
and $b'/s'\to0$ as $s'\to\infty$ with $U_j$ fixed. Initialize
as in Section~\ref{sec:group} with $U_0=1$ and exponent $\alpha_0$.

\paragraph{Uniform bounds.}
Choose $s'\ge10\max\{s,N,T\}$ sufficiently large to ensure the
diameter bound in \eqref{scale} and the volume estimates
\[
 c\,U_j(s')^{\alpha_j}
 \le \vol_{\rm pw} K_{j+1}
 \le C\,U_j(s')^{\alpha_j}.
\]
Here $c,C$ may be fixed throughout. The volume before the exact
terminal metric begins is fixed when $s'$ is chosen. For the rest
integrate $\cV U_j(T+y)^{d_j}$, using $1<d_j\le2$ and including
the entire range $s'/2<T+y<s'$ for the lower bound. By
\eqref{relabel} the normalizing factor is exactly
$U_{j+1}(s')^{\alpha_{j+1}}$. The initial cap has the same bounds
by taking $s_0$ large.

The group action, disjoint smoothing collars, comparison
\eqref{smooth} and completeness follow as in Section~\ref{sec:group}.
There are constants $C_j\ge1$ such that for $s_j\le R<s_{j+1}$
\begin{equation}\label{logsand}
 \frac{U_j}{C_jq_j}R^{\alpha_j}
     \le V_M(R)\le V_X(R)\le C_jU_j R^{\alpha_j}.
\end{equation}
Indeed \eqref{neckarea} and \eqref{cylvol} give slice areas
comparable to $U_j(s_j+x)^{d_j}$ and $U_j(T+y)^{d_j}$,
respectively. The constants and the bounds on $T/N$ depend only
on the fixed data of step $j$, not on the length of the deformation.
The proof of \eqref{sandwich} followed by Bishop--Gromov comparison
and \eqref{bothvol} therefore gives \eqref{logsand} with $C_j$
chosen before $s_j$, independently of $U_j$ and the old piece
subject to the preceding volume and diameter bounds.

\paragraph{Choice of scales.}
For $j\ge1$, at the end of step $j-1$ the number $U_{j-1}\ge1$
is fixed. In addition to all preceding requirements impose
\[
 s_j\ge \exp((j+1)^2),\qquad
 C_j q_j U_{j-1}\le s_j^{1/(3(j+1))},\qquad H(s_j/4)\ge q_{j+1}.
\]
These are lower bounds only. Substitute
$U_j=U_{j-1}s_j^{\alpha_{j-1}-\alpha_j}$ in \eqref{logsand}.
Throughout the $j$-th interval this gives
\[
 R^{2+2/(3(j+1))}\le V_M(R)\le V_X(R)
              \le R^{\alpha_{j-1}+1/(3(j+1))}.
\]
The first expression divided by $R^2$ is at least
$\exp(2(j+1)/3)$. The two exponents converge to two.
The assertion for the quotient of volumes follows by the same
fiber count on $[s_j/4,s_{j+1}/4)$ as in Theorem~\ref{main}.
\end{proof}

\begin{cor}\label{locfinite}
Let $\Ric_M\ge0$ and $\limsup\log V_X(R)/\log R\le2$.
If $\Gamma$ contains an infinite finitely generated subgroup,
then $\Gamma$ is virtually infinite cyclic, $X$ splits off a
line and $V_M(R)=R^{1+o(1)}$. In particular every infinitely
generated example under this bound has locally finite fundamental
group.
\end{cor}
\begin{proof}
By \eqref{orbitlinear} and the linear lower bound,
$cR\le V_M(R)\le C V_X(2R)/R$, so $V_M(R)=R^{1+o(1)}$. Hence
Theorem~\ref{thm:periods} applies. The finite-index free abelian
subgroup has positive rank $k$, and $N_o(R)\ge c'R^k$ forces
$k=1$ by the same inequality. Local finiteness means that every
finitely generated subgroup is finite.
\end{proof}

\section{Endpoints and restrictions in low dimensions}\label{limits}
Return to the notation of the introduction. In this section
$X$ is the universal cover, $\Gamma=\pi_1(M)$ and $\Ric_M\ge0$.

For $V_M(R)\as R^2$ the lower bound obtained from two harmonic
coordinates is consistent with the hypothesis. Theorem~\ref{fg}
gives finite generation by a different argument. On the
construction side $k=0$ in \eqref{exp} would remove the positive
lower bound for the radial entry in \eqref{block}. At the other
endpoint, the distinction between the two volume functions
is essential.

\subsection{The Euclidean exponent and a gap for volume ratios}
Let $\omega_n$ be the Euclidean unit ball volume. The classical
theorem of Li \cite{Li} and Anderson \cite{And} gives
\[
  \AVR(M):=\lim_{R\to\infty}\frac{V_M(R)}{\omega_nR^n}>0
            \quad\Longrightarrow\quad
  |\Gamma|\le\frac{1}{\AVR(M)} .
\]
Indeed fix $t$ in \eqref{countest}, use
$V_X(R+t)\le\omega_n(R+t)^n$ and let $R\to\infty$, then
$t\to\infty$. This excludes $\alpha=n$ in Theorem~\ref{main}.
For $n-1<\alpha<n$, even a lower bound $V_M(R)\ge cR^\alpha$
forces every finitely generated subgroup of $\Gamma$ to be finite.
Otherwise \eqref{orbitlinear} would give $V_X(2R)\ge cR^{1+\alpha}$,
contrary to Bishop--Gromov. The group $\pru$ satisfies this restriction.

\begin{prop}\label{wan}
Let $C_n<2^n$ be the constant in Wan's volume ratio theorem
\cite[Theorem 1.1(2)]{Wan}. Suppose $\Gamma$ is infinite and
$V_M(R)\as R^\alpha$ with $2^\alpha>C_n$. Then
\[
 0<\liminf_{R\to\infty}\frac{V_M(R)}{R^\alpha}
 \le\frac{C_n}{2^\alpha}
       \limsup_{R\to\infty}\frac{V_M(R)}{R^\alpha}<\infty .
\]
In particular $V_M(R)/R^\alpha$ cannot converge.
\end{prop}
\begin{proof}
By Wan's theorem there are $R_i\to\infty$ with
$V_M(2R_i)/V_M(R_i)\le C_n+o(1)$. Divide both volumes by
their respective powers of the radius and take upper limits
along this sequence. The global lower limit is at most the
resulting upper limit at $2R_i$.
\end{proof}

\subsection{The Euclidean power on the universal cover}\label{sec:euclid}
For $V_X(R)\as R^n$ the relevant question is the Pan--Rong
problem, motivated by \cite[Theorem 0.5 and Conjecture 0.7]{PR}
and stated explicitly in \cite[Question 1.4]{BNS}.
Finite generation holds through
dimension five by the soul theorem, Pan, Huang--Huang and Huang
\cite{Soul,Pan,HH4,H5}. The note \cite[Proposed Theorems A and B, pp.~9 and 20]{Anon}
gives two candidate counterexamples. In dimension six it proposes
the torsion-free group $\Z[1/2]$. In dimension seven it proposes
a separate free action giving $\pru$, the group used for the
strict powers in Corollary~\ref{other}. The note states the two
arguments separately and flags both for independent verification.
Its Proposition~11 propagates the respective conclusions to all
higher dimensions. A second draft \cite[Theorem 1.1]{Hex}
states the six-dimensional result with prescribed volume ratio.
We use only that existence statement as an external input below.
Neither the estimates in Proposition~\ref{stage} nor the results
at the quadratic bound depend on this input.

\begin{proof}[Proof of Theorem~\ref{allcovers} with the cited endpoint input]
For $2<\alpha<n$ use Corollary~\ref{other}. We explain why the
remaining exponent is a separate case. For $Q_j=1$ the ratio
$b/s$ following \eqref{ind} equals $s^{-(n-\alpha)/(n-1)}$.
At $\alpha=n$ it is identically one. The two exponents $k,a$
in \eqref{exp} are then also one. Thus taking longer cylinders
cannot give the small boundary ratio and strict concavity used
in the construction.

For the endpoint we need only the six-dimensional input. It gives
an open $P^6$ with $\Ric_P\ge0$, fundamental group $\Z[1/2]$ and
$\AVR(\widetilde P)=\theta$ for any sufficiently small $\theta>0$.
For $k=n-6>0$ take $M=P\times\R^k$. This product has the same
fundamental group and universal cover $X=\widetilde P\times\R^k$.
Write $\Theta_Y(r)=\vol B_r^Y/(\omega_{\dim Y}r^{\dim Y})$
at fixed compatible centers. Slicing the product ball gives
\begin{equation}\label{Eproduct}
 \Theta_X(R)=\frac{\omega_6}{\omega_n}
   \int_{|v|<1}(1-|v|^2)^3
       \Theta_{\widetilde P}\big(R\sqrt{1-|v|^2}\big)\,dv .
\end{equation}
The weight integrates to one including the prefactor, as seen
by taking the six-dimensional factor Euclidean. Since
$0\le\Theta_{\widetilde P}\le1$, dominated convergence gives
$\AVR(X)=\theta$. The admissible interval is thus independent
of $n$. Every finite set of dyadic rationals lies in
$2^{-j}\Z$ for some $j$, proving infinite generation.
\end{proof}

For this endpoint example the base even satisfies
$V_M(R)=o(R^{n-1})$. In fact choose arbitrarily many distinct
cosets of $\Z$ in $\Z[1/2]$ and fix representatives. For each
representative, multiplication by integer powers of the deck
element $1$ produces at least $cR$ elements moving $o$ by at
most $R$, once $R$ exceeds twice the largest representative
displacement. The constant $c>0$ is independent of the number
of cosets. Therefore $N_o(R)/R\to\infty$, and the assertion
follows from \eqref{divratio}. This also explains why the
logarithmic order conclusion on the base in
Corollary~\ref{other} has not been included at $\alpha=n$.

\subsection{An interpolation below Euclidean growth}\label{sec:logprod}
The same six-dimensional input admits a useful modification.
It separates a logarithmic volume exponent of $n$ from a positive
asymptotic volume ratio while keeping the torsion-free group fixed.

\begin{prop}\label{logprod}
Assume the six-dimensional example of \cite[Theorem 1.1]{Hex}.
For every $n\ge8$ and $\beta>0$ there is an open $M^n$ with
$\Ric_M\ge0$ and $\pi_1(M)\cong\Z[1/2]$ for which
\[
       V_X(R)\sim c_\beta\frac{R^n}{(\log R)^\beta},
                       \qquad c_\beta>0 .
\]
\end{prop}
\begin{proof}
Put $m=n-6\ge2$, $\lambda=\beta/(m-1)$ and give $\R^m$ the
rotational metric $dr^2+f(r)^2g_{S^{m-1}}$ with
\[
             f(r)=\int_0^r(\log(e+t^2))^{-\lambda}\,dt .
\]
The function is smooth and odd with $f'(0)=1$. For $r>0$,
$0<f'\le1$ and $f''\le0$, giving nonnegative sectional curvature.
The metric is complete. By l'H\^opital's rule
$f(r)\sim r(2\log r)^{-\lambda}$. Take the product of $P$
with this simply connected factor. At a center over the pole,
\[
 V_X(R)=m\omega_m R\int_0^1 f(Ru)^{m-1}
      V_{\widetilde P}(R\sqrt{1-u^2})\,du .
\]
Divide by $R^7f(R)^{m-1}$. The first ratio
$f(Ru)/f(R)$ is at most one and tends to $u$.
Bishop--Gromov bounds the second ratio after division by $R^6$.
The limit is
$m\omega_m\theta\omega_6\int_0^1 u^{m-1}(1-u^2)^3\,du
=\theta\omega_n$. Thus $c_\beta=2^{-\beta}\theta\omega_n$.
\end{proof}

\subsection{Dimensions four and five}
The construction above needs $m\ge2$ for the angular link and a
simply connected positive Ricci factor with a free circle action.
A two-sphere cannot carry such an action, by the Euler characteristic.
This explains the lower dimension of this construction. It gives
no general obstruction in dimensions four or five.

There is, however, a quantitative obstruction to merely retuning
the parameters in the original dyadic construction of Wu and Yan.
We record it separately since an oscillatory choice of the parameters
alone would not exclude the existence of better choices.

\paragraph{Boundary layers.}
Both obstructions below use the following comparison. Let $\Omega$
be a smooth compact domain with $\Ric\ge0$ and outward mean curvature
at least $H\ge0$ in the trace convention. Then
\begin{equation}\label{boundarylayer}
 \vol\{x\in\Omega:d(x,\partial\Omega)\le t\}
   \le \area(\partial\Omega)\min\{t,(n-1)/H\},
\end{equation}
where the second term is infinite for $H=0$. Along each inward unit
normal up to the cut time, the $(n-1)$-st root of the volume Jacobian
is concave by the Riccati inequality. It starts at one with slope
at most $-H/(n-1)$. Integrating up to the cut time gives
\eqref{boundarylayer}, since each interior point is reached by a
minimizing normal segment.

\begin{prop}\label{obstruction}
In the dyadic construction with the profiles and parameter inequalities
used in the proofs of Propositions 6.3 and 7.1 and the assembly
following Lemma 7.2 of \cite{WY}, every permitted choice in
dimension $n=m+2$ with $m=2,3$ satisfies
\[
       \liminf_{R\to\infty}\frac{V_{\widetilde M}(R)}{R^2}
       =\liminf_{R\to\infty}\frac{V_M(R)}{R^2}=0 .
\]
\end{prop}
\begin{proof}
In this proof we use the notation of \cite{WY}. In block $j$
let $\bar\ell_j,\bar\rho_j$ be the incoming circle and sphere radii,
and $L_j,B_j$ the corresponding radii at the start of the holonomy
cylinder. Write $s_j$ for its length. By \cite[(6.12)--(6.17)]{WY},
with cylinder expansion $\Lambda_j\ge2$,
\[
 \bar\ell_{j+1}=\Lambda_jL_j,\quad
 \bar\rho_{j+1}=B_j,\quad p_{1,j}=p_{0,j}/\Lambda_j^2,\quad
 s_j=(\Lambda_j^2-1)/(2p_{0,j})\ge2^{j+2}.
\]
Set $D_j=p_{1,j}\bar\ell_{j+1}\bar\rho_{j+1}^{\,m}$.

Before smoothing, the metric on the preceding mapping torus
lifts to $h+f^2 dt^2$.
The axial Ricci inequality is $\Delta_h f<0$. The two inner
spheres of the transverse piece have radius $\bar\rho_j$ and the
outer one has radius $B_j$. The normal derivatives of $\log f$
are greater than $-\delta_j$ on the inner spheres and greater than
$2p_{0,j}$ on the outer one, by the choices in the proof of
\cite[Proposition 7.1]{WY}. For period $T_j$ in the mapping torus,
the radii satisfy $L_j=T_j f_{\rm out}/(2\pi)$ and
$\bar\ell_j=T_j f_{\rm in}/\pi$ since the inner return time is
$2T_j$. Integrating the axial inequality over the transverse piece
and multiplying by $T_j/(2\pi\vol S^m)$ gives
\begin{equation}\label{axial}
                 2p_{0,j}L_j B_j^m
                      <\delta_j\bar\ell_j\bar\rho_j^m .
\end{equation}
For $j\ge1$, $\delta_j$ is smaller than half the least outgoing
principal curvature of the previous block. Evaluating its second
fundamental form on a unit sphere direction gives $p_{1,j-1}/100$.
Hence
\[
       D_j=\frac{p_{0,j}L_j B_j^m}{\Lambda_j}
              <\frac{D_{j-1}}{400\Lambda_j}
              \le\frac{D_{j-1}}{800}.
\]

By \cite[(7.3)]{WY}, the middle half of the cylinder is
disjoint from all smoothing collars. In the final metric the
midpoint slice $\Sigma_j$ has area at most $C_m\bar\ell_{j+1}\bar\rho_{j+1}^{\,m}$,
since twist does not change the volume form. Its outward mean
curvature, using the trace convention, is
\[
       H_j=\frac{2p_{0,j}}{\Lambda_j^2+1}\ge p_{1,j}.
\]
Indeed the logarithmic derivative of the sphere radius vanishes
at the midpoint. By \eqref{boundarylayer} the compact region up to
this slice has volume at most $(n-1)\area(\Sigma_j)/H_j$.

Take a center in the initial cap. Reaching the midpoint costs
at least $s_j/4$ by the unchanged middle half of the cylinder.
The component lifting the compact region has degree $2^{j+1}$,
by the injective cyclic inclusions in \cite[(7.5)]{WY}. Therefore,
putting $R_j=s_j/4$ and using $p_{1,j}s_j\ge3/8$, we obtain
\[
  \frac{V_M(R_j)}{R_j^2}\le\frac{V_{\widetilde M}(R_j)}{R_j^2}
    \le C_m 2^{j+1}
         \frac{\bar\ell_{j+1}\bar\rho_{j+1}^{\,m}}{p_{1,j}s_j^2}
    \le C'_m 2^{j+1} D_j\longrightarrow0 .
\]
\end{proof}

Proposition~\ref{obstruction} uses the specific holonomy cylinders
and gluing inequalities of \cite{WY}. It does not exclude a new
four- or five-dimensional construction with two-sided power growth.
In dimensions at most three finite generation already holds for
complete manifolds of nonnegative Ricci curvature, by the soul
theorem \cite{Soul} in dimension two and, for example, \cite{Pan} in
dimension three.

\subsection{Allowing arbitrary holonomy profiles}

The argument above uses a fixed expansion formula. The next result
allows arbitrary profiles, under explicit conditions on how the
radii and derivatives pass between cylinders. We give these conditions
as hypotheses so the precise scope of the obstruction is clear.

Consider a piecewise smooth open manifold built from a compact core
and a chain of compact pieces with separating cylinders
$[0,T_j]\times S^1\times S^m$, $m=2,3$. Use the topology of the
dyadic construction, or just assume that the compact region up to
each interior slice lifts in a component of degree at most $2^{j+1}$.
Assume the pieces have positive Ricci curvature, the interfaces
are locally finite with strict second fundamental form inequalities,
and the metric is complete. We allow any smoothing uniformly
bilipschitz to this metric. On each cylinder assume the metric before
smoothing has the form
\begin{equation}\label{arbitrary}
  ds^2+\ell(s)^2d\theta^2+
      b(s)^2|dy+\omega(s)K(y)\,d\theta|_{S^m}^2 ,
  \qquad |\omega(T_j)-\omega(0)|\ge\tfrac12 .
\end{equation}
Here $K$ generates unit-speed axial rotation on the equator of
$S^2$ or Hopf rotation on $S^3$, with maximum norm one.
Let $L_j,B_j$ denote the initial radii $\ell,b$, and $L_j^+,B_j^+$
their terminal values. Assume strict convexity at the terminal end
with normal $\partial_s$. Set
\[
 A=\ell b^m,\quad P=\ell'/\ell,\quad h=A'/A,\qquad
 A_j=A(0),\qquad F_j=P(0)A_j.
\]
The hypotheses on the intervening pieces are, with fixed $c>0$,
\begin{equation}\label{jump}
 \sup_j F_j<\infty,\qquad
 \tfrac12 L_j^+\le L_{j+1}\le 2L_j^+,\qquad
 B_{j+1}\ge\max\{20 B_j^+,c T_j\}.
\end{equation}
Bounded initial axial flux is natural for mapping tori. For example,
if the intervening piece is a warped circle as above with strict
gluing at both interfaces, the divergence argument of \eqref{axial}
bounds the new flux by the preceding terminal flux. Indeed, each
boundary slice is locally a product of a line and a round
$m$-sphere. Its axial direction is the unique null line of the
intrinsic Ricci tensor since $m\ge2$. Every boundary isometry
therefore identifies these lines, so both shape inequalities can
be tested on the corresponding unit axial vectors. The lower
bounds on the next sphere radius are additional assumptions.

The following obstruction concerns only the profiles and
successive radii just specified.
\begin{prop}\label{flexible}
Under \eqref{arbitrary} and \eqref{jump}, for each $\eta>0$ one has
\[
         \liminf_{R\to\infty}R^{-2-\eta}V_{\widetilde M}(R)=0 .
\]
\end{prop}

\begin{proof}
Throughout, constants implicit in $\lesssim$ are independent of $j$.
Using the radial and axial entries of \cite[Lemma 6.1]{WY}, evaluated
where $|K|=1$, gives
\begin{equation}\label{flux}
  h'\le-P^2-(h-P)^2/m,\qquad
  (AP)'\le-\tfrac12 A b^2(\omega')^2/\ell^2 .
\end{equation}
Terminal convexity implies $h,P>0$ throughout. Hence $A\ge A_j$,
$h\le(m+1)/s$ and $P\le P(0)$. The second inequality in
\eqref{flux} and Cauchy--Schwarz give
\begin{equation}\label{twistcost}
           \tfrac18\le F_j\int_0^{T_j}\ell b^{-m-2}\,ds .
\end{equation}
Indeed the weight in the integral of $(\omega')^2$ is
$b^{m+2}/\ell$.

\paragraph{Control of the circle radius.}
Write $S_j=A_j/F_j=1/P(0)$. For $s\le S_j$ we have
$\ell(s)\le eL_j$. Beyond this time we claim
\begin{equation}\label{linear}
                       \ell(s)\lesssim L_j s/S_j .
\end{equation}
Put $v=sP$, $z=s(h-P)$ and $H=sh=v+z$, and use a dot for
$d/d\log s$. From \eqref{flux},
\[
 \dot H\le H-v^2-z^2/m,\qquad \dot v\le v-vH .
\]
Thus
\[
    (\dot H+\dot v)+2(v-1)
      \le-2(v-1)^2-(v-1)z-z^2/m\le0,
\]
where the quadratic form has the indicated sign for $m=2,3$.
Integrate from $S_j$ to $s$, using $H(S_j)+v(S_j)\le m+2$ and
positivity at $s$. Since $v=d\log\ell/d\log s$, this proves
\eqref{linear}.

\paragraph{Growth of the separation scales.}
The inequalities \eqref{jump} imply
$A_{j+1}\ge (20^m/2)A_j$. Call a cylinder short if $T_j\le S_j$.
On a short cylinder $B_j^+\ge e^{-1/m}B_j$ by monotonicity of
$A$. Therefore
\[
 B_{j+1}\ge 10 B_j,\qquad
 \frac{L_{j+1}}{B_{j+1}}\le
           \frac{2e^{1+1/m}}{20}\frac{L_j}{B_j}.
\]
On a long cylinder $B_{j+1}\ge c S_j\gtrsim A_j$, while
\eqref{linear} gives $L_{j+1}/B_{j+1}\lesssim
L_j/S_j=F_j/B_j^m$. These alternatives imply first $B_j\to\infty$
and then $L_j/B_j\to0$. For the first assertion the long steps
give a lower bound tending to infinity and the short steps increase
$B_j$ at least tenfold. For the second the short steps contract the
ratio uniformly and the long steps bound it by a sequence tending
to zero.

On any short cylinder $b(s)\ge e^{-1/m}B_j$ throughout. Equation
\eqref{twistcost} would imply
\[
       1\lesssim F_j S_j L_j B_j^{-m-2}=(L_j/B_j)^2 .
\]
Thus all sufficiently late cylinders are long. In particular
$L_j\ge 2^{-j}L_0$ and eventually
$B_{j+1}\gtrsim 2^{-j} B_j^m$. Also $B_j\gtrsim (20^m/2)^{j-1}$
for large $j$ since all these steps are long. Consequently
$B_{j+1}/B_j\to\infty$ and $S_j\gtrsim 2^{-j}B_j^m$ grows faster
than every fixed exponential in $j$.

\paragraph{A power lower bound contradicts the twist.}
Suppose that $V_{\widetilde M}(R)\gtrsim R^{2+\eta}$ for large $R$.
For every sufficiently large $j$ and $S_j\le s<T_j$,
\begin{equation}\label{slicebound}
                         A(s)\gtrsim 2^{-j}s^{1+\eta}.
\end{equation}
To justify this for an arbitrary interior slice, use a smoothing
leaving that slice unchanged and with all metric comparisons bounded
by a common factor. This is possible by \cite[Lemma 3.2]{WY} in
arbitrarily small disjoint collars. All such metrics are complete
and uniformly bilipschitz to the original metric, also on their
lifts. The assumed power lower bound transfers uniformly. Work in
the lifted compact region containing the center over the core.
The distance $D$ of the center to its boundary is at least a fixed
multiple of $s$, since the cylinder must be traversed up to that
parameter. The open ball of radius $D$ lies in the region, within
distance $2D$ of the boundary by way of the center. The boundary
has $h>0$ and area at most $C2^j A(s)$ by the covering degree.
Thus \eqref{boundarylayer} with $t=2D$ gives
$D^{2+\eta}\lesssim 2^j D A(s)$, proving \eqref{slicebound}.

Using $A\ge A_j$ up to $S_j$ and \eqref{slicebound} thereafter,
we obtain
\[
 F_j\int_0^{T_j}\frac{ds}{A(s)}
 \le \frac{F_jS_j}{A_j}+C_\eta F_j2^jS_j^{-\eta}=1+o(1).
\]
Since $P=(\log\ell)'\le F_j/A$, this gives $\ell\le4L_j$ for
large $j$, and $A\ge A_j$ then gives $b\ge4^{-1/m}B_j$.
Consequently
\[
 F_j\int_0^{T_j}\frac{\ell}{b^{m+2}}\,ds
   = F_j\int_0^{T_j}\left(\frac{\ell}{b}\right)^2\frac{ds}{A}
   \lesssim (L_j/B_j)^2\longrightarrow0,
\]
contrary to \eqref{twistcost}.
\end{proof}

\topic{II}{Volume growth and proper Busemann functions}
\section{The subquadratic regime}\label{b:regime}
We first deduce the positive assertion about Busemann functions
from the diameter alternative of Part I. This argument is
independent of the proof of virtual abelianness. It also records
the role of the two ends of a product, which affect individual
ray functions.

\begin{proof}[Proof of Theorem~\ref{b:small}]
All volume assumptions persist when the center is changed.
Fix $p$, write $r=d(p,x)>0$ and let $\gamma\in\mathcal R(p)$.
The monotonicity in \eqref{b:def} gives
\begin{equation}\label{b:radial}
        r-\diam S_r(p)\le r-d(x,\gamma(r))
                 \le b_\gamma(x)\le r .
\end{equation}
If $M$ does not split as the product of a line with a compact
manifold, \eqref{diameter} proves the asserted uniform limit.
Apply \eqref{b:order} for the other two functions.

In the product case write $p=(0,y_0)$ and $x=(s,y)$.
Exactly two rays issue from $p$, since the component of a ray
in a compact factor is constant. The product distance formula
gives $b_+(x)=s$ and $b_-(x)=-s$, so $b_p(x)=|s|$. As
\[
  |s|\le\widehat b_p(x)\le r=
  \sqrt{s^2+d_K(y_0,y)^2}\le |s|+\diam K ,
\]
both claimed ratios tend to one. Each individual ray function
is proper as a map to $\R$ but has noncompact sublevel sets.
\end{proof}

\section{Two distant centers and an intermediate annulus}\label{sec:band}
Write $r=d(p,\cdot)$, $V(R)=V_M(R)$, $S_R=\partial B_R(p)$
and $D(R)=\diam_M S_R$. Assume $\Ric_M\ge0$ throughout.
Chen and Ma \cite[Theorem 1.10]{CM} obtain the asymptotic
formula for $\widehat b_p$ by comparing distance functions to
points at two widely separated radii. The order in
\eqref{b:order} prevents us from deducing the same conclusion
for $b_p$ directly. We take both centers at the \emph{same}
radius and test the comparison on an intermediate annulus.

Suppose that $x_i,y_i\in S_{R_i}$, $R_i\to\infty$, and
\begin{equation}\label{separated}
               d(x_i,y_i)\ge\eta R_i\qquad(0<\eta<1).
\end{equation}
Define
\[
 h_i=R_i-d(x_i,\cdot),\qquad k_i=R_i-d(y_i,\cdot),
 \qquad s_i=h_i+k_i,\qquad t_i=h_i-k_i .
\]
Pass to a subsequence so that $h_i,k_i$ converge locally uniformly
to $h,k$. Write $s=h+k$, $t=h-k$.
We will show that a region on which both limits are nearly radial
must have small volume. The power of the width in the next lemma
will be important.

\begin{lemma}\label{band}
Under $V(R)\le CR^2$ for large $R$, there is a constant $C_1$,
depending only on $n,C,\eta$, such that for every sufficiently
large $L$ and $0<\delta<L$,
\begin{equation}\label{bandbound}
 \vol\{x\in B_{2L}(p): L<s(x)<3L,\ |t(x)|<\delta\}
          \le C_1 L\delta .
\end{equation}
\end{lemma}

\begin{proof}
We use the orthogonality identity from \cite[Section 4.1]{CM}.
The two distance functions have gradients of norm one almost
everywhere. Consequently
\begin{equation}\label{orth}
       \ip{\nabla s_i}{\nabla t_i}=0,\qquad
       |\nabla s_i|^2+|\nabla t_i|^2=4
                    \quad\text{almost everywhere}.
\end{equation}
Hold $L,\delta$ fixed and take $i$ sufficiently large. Set
$R=R_i$ and suppress $i$ until the last step. Denote the
current pair of sums and differences by $S=s_i$, $T=t_i$.
The triangle inequality gives $S\le(2-\eta)R$. On
\[
                  D=\{S\ge0,\ |T|\le2\delta\}
\]
each of $h_i,k_i$ lies between $-\delta$ and
$(1-\eta/2)R+\delta$. Thus $D$ is contained in $B_{3R}(p)$,
and both centers have distance at least $\eta R/3$ from $D$
once $\delta\le\eta R/6$. In particular $D$ is compact.

\paragraph{Two estimates for the difference.}
Choose $0\le\psi\le1$ equal to one on $D$, supported in
$B_{4R}(p)$ at distance at least $\eta R/4$ from both centers,
with $|\nabla\psi|\le C_\eta/R$. Distance cutoffs suffice.
Throughout its support, distributional Laplacian comparison gives
$\Delta h_i,\Delta k_i\ge-A/R$ with $A=A(n,\eta)$.
For $v=h_i,k_i$, the signed Radon measure $\Delta v$ therefore
satisfies $|\Delta v|\le\Delta v+(2A/R)\,d\vol$. Integration by
parts gives
\begin{equation}\label{tv}
  \int\psi\,d|\Delta T|\le
   2\int|\nabla\psi|\,d\vol+\frac{4A}R V(4R)\le C_2R .
\end{equation}
We use compactly supported Lipschitz tests, justified by smooth
approximation with uniform convergence and convergence of gradients
in $L^2$ on a common compact neighborhood.

Let $\Phi$ be smooth, nondecreasing and bounded, with
$\Phi'=1$ on $[-2,2]$. Testing $\Delta T$ against
$\psi\delta\Phi(T/\delta)$ and using $|\nabla T|\le2$ gives
\begin{equation}\label{dtouter}
 \int_D|\nabla T|^2\,d\vol
 \le\delta\|\Phi\|_\infty
   \left(\int\psi\,d|\Delta T|+2\int|\nabla\psi|\,d\vol\right)
 \le C_3\delta R .
\end{equation}
Now repeat both tests with a cutoff identically one on $B_{2L}(p)$,
supported in $B_{4L}(p)$, with gradient bounded by $C_4/L$.
For $R>8L$ both centers are at distance at least $R/2$ from
this support. The right side of \eqref{tv} is then at most
$C_5(L^{-1}+R^{-1})V(4L)$. It follows that
\begin{equation}\label{dtinner}
    \int_{B_{2L}(p)\cap\{|T|\le\delta\}}|\nabla T|^2\,d\vol
                  \le C_6\delta L .
\end{equation}

\paragraph{The sum.}
Choose $0\le\chi\le1$ smooth, supported in $(-2,2)$, equal
to one on $[-1,1]$. Take a bounded smooth nondecreasing function
$\beta$ vanishing on $(-\infty,0]$, with $\beta'\ge1$ on $[1,3]$.
Test $\Delta S\ge-2A/R$ against
\[
              \chi(T/\delta)\,\beta(S/L)\,e^{AS/R}.
\]
Its support lies in $D$, and the derivative of $\chi$ makes
no contribution by \eqref{orth}. Thus
\begin{align*}
 \frac1L\int\chi e^{AS/R}\beta'(S/L)|\nabla S|^2\,d\vol
 &\le \frac AR\int\chi e^{AS/R}\beta(S/L)
                     (2-|\nabla S|^2)\,d\vol\\
 &\le \frac{C_7}{R}\int_D |\nabla T|^2\,d\vol
 \le C_8\delta .
\end{align*}
Here $2-|\nabla S|^2\le|\nabla T|^2$ by \eqref{orth}, and
\eqref{dtouter} supplies the last bound. On
$B_{2L}(p)\cap\{L<S<3L,\ |T|<\delta\}$, the integral of
$|\nabla S|^2$ is therefore at most $C_8L\delta$. Add
\eqref{dtinner} and apply \eqref{orth} again. This proves the
volume estimate for $s_i,t_i$ with a constant independent of
$i,L,\delta$. Local uniform convergence and Fatou's lemma on the
strict inequalities yield \eqref{bandbound}.
\end{proof}

\subsection{A two-dimensional limit under an upper bound}
We normalize the rescaled volumes to give the unit ball mass one.
The essential dimension of a measured blow-down is the dimension
of the Euclidean tangent at almost every point \cite{CC,CM}.
In dimension one the limit is a line or a closed half-line by
\cite[Theorem 1.1]{Chen}, since it is complete and unbounded.

The next proposition localizes the flat cone argument of Chen
and Ma. It will let us work with a single sequence of radii even
if the lower quadratic bound fails at other scales.

\begin{prop}\label{onecone}
Suppose $V(R)=O(R^2)$ and a measured blow-down along $R_i$
has essential dimension two. Then $V(R_i)\ge cR_i^2$ for large
$i$ and this limit is a flat cone with vertex at the basepoint
and measure proportional to area. Its link is an interval of length
at most $\pi$ or a circle of length at most $2\pi$. Moreover,
\begin{equation}\label{fisherall}
    \lim_{t\to\infty}t\int_M|\nabla\log p_t(p,x)|^2p_t(p,x)\,d\vol(x)=1.
\end{equation}
\end{prop}

\begin{proof}
We treat $n\ge3$ first. The volume lower bound follows from
\cite[Theorem 1.7]{CM}, or Proposition~\ref{local} on the
regular ball of Section~\ref{patch}. We give the changes needed
in \cite[Sections 5.3 and 6]{CM}. Their Theorem 1.8 assumes
that every limit has dimension two. Here the entropy lower bound
will first be obtained only at the selected radii.

\paragraph{Dissipation on the whole time interval.}
Use unnormalized volume $dm$. In the notation of \cite{CM}, let
$e_t(x)=\int p_t(x,y)\log p_t(x,y)\,dm(y)$, $E(t)=e_t(p)$,
$I(t)=-E'(t)$ and, for fixed $\lambda>0$, put
\[
 s=\lambda\sqrt t,\quad h=p_{t-s}(p,\cdot),\quad
 \overline I_\lambda(t)=s^{-1}\int_{t-s}^t I(v)\,dv,\qquad
 J_\lambda(t)=\int h(e_s+\log s)\,dm.
\]
Here $I$ is the Fisher information in \eqref{fisherall}. The
entropy of \cite[Section 5.3]{CM} is
\[
 W_\lambda(t)=(t+s)\overline I_\lambda(t)-E(t)
                         +2J_\lambda(t)-2\log s .
\]
For $s\le t/2$ their Lemma 5.2 gives
\[
 W_\lambda'(t)\le-D_\lambda(t)+C\sqrt\lambda\,t^{-5/4}
\]
with nonnegative dissipation $D_\lambda$ as defined there.
The last estimate in their proof of Theorem 1.7, applied with
$k=2$ to our sequence, gives
\[
 W_\lambda(R_i^2)\ge-\log V(R_i)+2\log(R_i/\lambda)-C
                       \ge -2\log\lambda-C'.
\]
Here $\lambda$ is fixed before sending $i$ to infinity. Since
the positive error is integrable, subtracting its primitive
gives a nonincreasing function with a lower bound along a
divergent sequence. Thus $W_\lambda$ has a finite limit and
$\int_{T_\lambda}^\infty D_\lambda(t)\,dt<\infty$.

\paragraph{Comparing two short times.}
For any fixed $0<a<b$ the calculation in the proof of
\cite[Lemma 6.3]{CM} gives
\begin{equation}\label{twoshort}
 \int_{aT}^{bT}(J_\lambda-J_1)\frac{dt}{t}
   =\log\lambda\int_{aT}^{bT}(1-tI(t))\frac{dt}{t}+o(1).
\end{equation}
Indeed, differentiating $J_\lambda$ in $\log\lambda$ gives
$1-s\int h\,i_s\,dm+O(\sqrt{s/t})$, where $i_s(x)=-\partial_s e_s(x)$.
By \cite[(5.9)]{CM}, replacing $s\int h\,i_s\,dm$ by $tI(t)$
costs at most
$\big(\tfrac n2\log(b/a)\int_{aT}^{bT}D_\lambda\,dt\big)^{1/2}$
in the integral. The differentiated quantities are uniformly
bounded on the fixed parameter interval by the heat estimates
of \cite[Section 5]{CM}. Dominated convergence in $\log\lambda$
gives \eqref{twoshort}.

We use the limits of $W_\lambda$ and $W_1$ to evaluate the
left side. Since $I$ is nonincreasing and $I(t)\le n/(2t)$,
\[
 \int_{aT}^{bT}\big|(t+s)\overline I_\lambda(t)-tI(t)\big|
                     \frac{dt}{t}=O_{a,b,\lambda}(T^{-1/2}).
\]
In fact the difference of the averages contributes at most
$\int_{aT}^{bT}(I(t-\lambda\sqrt{bT})-I(t))\,dt$, bounded
by the integral over the first shifted interval of length
$\lambda\sqrt{bT}$. The extra term $s\overline I_\lambda$
is uniformly $O(T^{-1/2})$ there. Fix $\lambda\ne1$. Subtracting
the identities for $W_\lambda,W_1$ in \eqref{twoshort} now gives
\[
  \lim_{T\to\infty}\int_{aT}^{bT} I(t)\,dt
   =\frac{W_1(\infty)-W_\lambda(\infty)}{2\log\lambda}
                                   \log(b/a).
\]
Call the coefficient $c_*$. Monotonicity on
$[T,(1+\delta)T]$ and $[(1-\delta)T,T]$ and then
$\delta\downarrow0$ give $tI(t)\to c_*$. Integrating yields
$-E(t)/\log t\to c_*$. The Gaussian entropy comparison
$-E(t)=\log V(\sqrt t)+O(1)$ at $t=R_i^2$ forces $c_*=1$.
This proves \eqref{fisherall} without using a uniform lower
volume bound away from the chosen sequence.

\paragraph{Identification of the chosen limit.}
We detail the localization of \cite[Sections 6.4--6.6]{CM}.
Put $g_i=R_i^{-2}g$, $m_i=m/V(R_i)$, and let $p_i$ denote
the heat kernel based at $p$ at time $\tau$ in these units.
Write $u_i=-\log p_i$, $\mathcal H_i=\Hess_{g_i}u_i$ and
$d\mu_i=p_i\,dm_i\,d\tau$ on a fixed interval
$[a,b]\subset(0,\infty)$ with $a<b$. All norms and derivatives below are
in the rescaled metrics. By \eqref{fisherall},
$R_i^2 I(R_i^2\tau)\to1/\tau$ uniformly on this interval.
The integrated Bochner identity gives
\[
 \limsup_i\int |\mathcal H_i|^2\,d\mu_i
     \le \tfrac12(a^{-1}-b^{-1}).
\]
This is (6.5) of \cite{CM}. For their (6.6) the short time in
rescaled units is $\sqrt\tau/R_i$. The ratio of the two times
is unchanged and the error is at most
$a^{-1}\int_{aR_i^2}^{bR_i^2}D_1(t)\,dt\to0$,
where $D_1(t)$ denotes the dissipation with $\lambda=1$.
The testing argument of \cite[Lemma 6.4]{CM} now applies.
For smooth local functions $v_i$ with uniformly bounded gradients and
uniform local $L^2$ bounds on their Laplacians, it gives
\[
 \int_a^b\left|\int\zeta_i
 \left(\mathcal H_i-\frac{g_i}{2\tau}\right)(\nabla v_i,\nabla v_i)
               \,dm_i\right|d\tau\longrightarrow0
\]
for the uniformly bounded, uniformly Lipschitz cutoffs of that lemma,
supported with a fixed interior margin. For time-dependent
tests these bounds are required uniformly in $\tau$.

Here the dimension of the selected limit enters. Let $\Pi_i$
maximize $\langle \mathcal H_i,\Pi\rangle$ over rank-two orthogonal
projections, with tensors identified using $g_i$. Choose these
projections measurably as in \cite[Lemma 6.5]{CM}. For each
$\epsilon>0$ the Gaussian tail permits restriction to a fixed
large ball. On the limit almost every point of this ball is
two-dimensional regular. The finite disjoint ball selection in
that lemma therefore gives harmonic pairs $v_i^1,v_i^2$ on
enlarged balls, with cutoffs supported on smaller balls, such
that the uncovered heat mass and the sum of the weighted squared
Gram errors are at most $C\epsilon$, uniformly in $\tau$.
Only regular points of this limit are used.

On each ball set $H_i=\sum_{\alpha=1}^2dv_i^\alpha\otimes
dv_i^\alpha$ and let $G_i$ be the Gram matrix. The distance
of $H_i$ to the set of rank-two projections is $|G_i-I_2|$
by singular value decomposition. Thus
\[
 \langle \mathcal H_i,\Pi_i\rangle\ge
 \langle \mathcal H_i,H_i\rangle-|\mathcal H_i|\,|G_i-I_2|.
\]
Apply the testing identity to each coordinate with the cutoff
multiplied by $p_i/\tau$. These are admissible by the heat
kernel bounds on fixed balls. The Gram error and the omitted
part of the linear pairing each cost $O_{a,b}(\sqrt\epsilon)$
by Cauchy--Schwarz. First let $i\to\infty$ and then
$\epsilon\downarrow0$. We obtain
\[
 \liminf_i\int\frac{\langle \mathcal H_i,\Pi_i\rangle}{\tau}\,d\mu_i
       \ge\int_a^b\frac{d\tau}{\tau^2}.
\]
Expanding the square and using $|\Pi_i|^2=2$ now gives
\[
 \int\left|\mathcal H_i-\frac{\Pi_i}{2\tau}\right|^2\,d\mu_i\to0 .
\]
Substitution in the testing identity, using a nonnegative cutoff
equal to one on a smaller ball and the local lower bound on
$p_i$, gives $(\Id-\Pi_i)\nabla v_i\to0$ there in spacetime
$L^2(dm_i\,d\tau)$. These are precisely (6.9) and (6.10)
of \cite{CM}.

For completeness, the two inputs to the rigidity step in
\cite[Section 6.6]{CM} are now available along this sequence.
The trace gives $\Delta u_i-1/\tau\to0$ locally in spacetime
$L^2$, and the gradient conclusion applies to $v_i=u_i$ by
the heat kernel estimates. Consequently
\[
 \nabla\big(|du_i|^2-u_i/\tau\big)
 =2\big(\mathcal H_i-\Pi_i/(2\tau)\big)\nabla u_i
       -\tau^{-1}(\Id-\Pi_i)\nabla u_i\longrightarrow0
\]
in the same local norm. The heat equation gives
\[
 \partial_\tau(\tau u_i)=\tau\Delta u_i-
                    \tau\big(|du_i|^2-u_i/\tau\big).
\]
By spatial Poincar\'e, the right side differs from its spatial
mean on each fixed ball by a term tending to zero in spacetime
$L^2$. As in \cite[Section 6.6]{CM}, integration in time and
local uniform heat kernel convergence show that
$\tau(u(\tau,x)-u(\tau,o))$ is independent of $\tau$ on the
limit, where $o$ is its basepoint and $u$ is the negative
logarithm of its heat kernel based at $o$. The Gaussian bounds as
$\tau\downarrow0$ identify this common value as $d(o,x)^2/4$.
Integrating $2\tau(u_i(\tau,x)-u_i(\tau,p))$ over $[1,2]$
therefore gives functions converging locally uniformly to
$F=d(o,\cdot)^2/2$, with Laplacians converging locally in
$L^2$ to $2$. The limit Laplacian argument there gives
$\Delta F=2$.

The heat gradient argument of \cite[Section 6.6]{CM} uses the
same projection estimates to establish $\mathrm{RCD}(0,2)$
for this fixed measured limit. To recover ball masses, let
$\nu$ be the pushforward of the limit measure by $F$.
Testing $\Delta F=2$ with $\varphi(F)$ and using
$|\nabla F|^2=2F$ gives
\[
 \int \big(\varphi(v)+v\varphi'(v)\big)\,d\nu(v)=0
             \qquad(\varphi\in C_c^\infty(0,\infty)).
\]
Since every test function on this interval is of the form
$v\varphi(v)$, the distributional derivative of $\nu$ is zero.
There is no mass at $v=0$ since the limit measure has finite
two-dimensional density almost everywhere. Normalization at
radius one now gives mass $r^2$ at every radius $r>0$.
The volume cone rigidity and link classification in the same
section give the claimed cone with its area measure. We stop
before the comparison among different limits used in \cite{CM}
to bound all link lengths away from zero.

For $n=2$ apply the argument to $M\times S^1$ with a unit circle.
The compact factor disappears under rescaling. Product balls
are squeezed between products of the circle with balls of radii
$R-\pi$ and $R$, whose volume ratio tends to one by
Bishop--Gromov. This proves the agreement of measured limits.
Fisher information adds for product kernels and that of the
circle decays exponentially by the Fourier series.
\end{proof}

\subsection{Approximation by rays}
\begin{proof}[Proof of Theorem~\ref{pointed}]
The assertion is immediate on the line. For $n\ge2$,
\cite[Theorem 1.7]{CM} excludes essential dimension greater
than two, using the compact circle product for a surface. If
all limits are one-dimensional, Lemma~\ref{onedalt} gives
$D(R)=o(R)$ or $M=\R\times K$ with $K$ compact. In the first case
$d(q_i,\gamma(R_i))\le D(R_i)$. In the second, the speed in $K$
is at most $\diam K/R_i$, and the sign of the line velocity
eventually agrees with that of the limiting ray. This proves
\eqref{tracking} in both cases.

Suppose therefore that some limit has dimension two. If
\eqref{tracking} fails, pass to a subsequence
and set $x_i=q_i$, $y_i=\gamma(R_i)$. After passing to a
subsequence we have \eqref{separated}. In this case both $h$ and
$k$ agree with arclength on $\gamma$, since the original segments
to $q_i$ converge to $\gamma$. For every $L>0$ we have
\begin{equation}\label{bandpair}
       2L-d(x,\gamma(2L))\le h(x),k(x)\le r(x).
\end{equation}
Choose $L_j\to\infty$ giving the two-dimensional limit.
Proposition~\ref{onecone} identifies it as a measured flat cone
and gives $V(L_j)\ge c L_j^2$.
After passing to a subsequence the rescaled ray converges to a
radial ray with direction $\xi$. Write $(u,\zeta)$ for polar
coordinates on the cone, and let $\theta$ be link distance to $\xi$.
For $1<u<6/5$ and $\theta<\varepsilon$ the difference between
the limiting upper and lower bounds in \eqref{bandpair} divided
by $L_j$ is
\[
  \sqrt{(2-u)^2+4u(1-\cos\theta)}-(2-u)
                       \le 3\varepsilon^2 .
\]
For all small $\varepsilon>0$ this open sector has mass at least
$c_2\varepsilon$ since the measure is proportional to area.
At a boundary ray the sector is one-sided and the same bound holds.

Take $\delta=5\varepsilon^2 L_j$ in \eqref{bandbound}. The
prelimit regions there have normalized lower limiting mass at
least $c_2\varepsilon$. To see this, take compact subsets of
the sector. On each such subset the inequalities $1<s/L_j<3$,
$|t|/L_j<5\varepsilon^2$ and $r/L_j<2$ have strict margins by
\eqref{bandpair} and the cone estimate. Small neighborhoods in
a common realization of the convergence inherit the inequalities.
The open-set bound and inner regularity give the assertion.
By the lower bound along $L_j$, this contradicts the upper bound
$5C_1\varepsilon^2L_j^2$ as $\varepsilon\downarrow0$.
The limit defining $h,k$ was taken first, with $L$ fixed.
Thus no convergence of the original segments on growing intervals
has been assumed.

Finally $b_\gamma(q_i)\ge R_i-d(q_i,\gamma(R_i))$ by monotonicity.
A sequence violating the uniform assertion on spheres would have
a subsequence of minimizing segments converging to some ray,
contrary to \eqref{tracking}. The conclusions about $b_p$ and
$\widehat b_p$ follow from \eqref{b:order} and completeness.
\end{proof}

In particular, if $V_X(R)=O(R^2)$, the pointed and spherical
Busemann functions on both $M$ and $X$ are asymptotic to distance
from their respective basepoints. Indeed, $V_M(R)\le V_X(R)$,
so Theorem~\ref{pointed} applies to both spaces.

\section{Uniqueness of the cone by comparison of two rays}\label{sec:flux}

We prove Theorem~\ref{unique}. The argument compares the same two
Busemann functions at different radii. The width of a strip in
their difference will be fixed during a comparison. It therefore
becomes arbitrarily small in units of the larger radius. This
is the reason for the estimate in Lemma~\ref{thinflux} below.

Throughout this section suppose $V(R)=O(R^2)$. In each
two-dimensional limit along $R_i$ subdivide the sequence so that
$V(R_i)/R_i^2$ converges. By Proposition~\ref{onecone} we then
have, in the metric $R_i^{-1}d$,
\[
     R_i^{-2}d\vol\longrightarrow \rho\,d\area
           \quad\text{on } C(L),\qquad 0<\rho<\infty.
\]
Here $L$ is the link, $\ell$ is its length and the area of the
unit ball is $\ell/2$. Volume convergence follows from measured
convergence with unit ball normalization, since the boundary has
zero limit measure. We call the point of $L$ determined by the
limit of a ray its direction.

\subsection{Directions and limits of Busemann functions}
Give $\mathcal R(p)$ the compact topology of local uniform
convergence. After a further subsequence all rays have directions
simultaneously, defining a continuous surjection
$D:\mathcal R(p)\to L$. Indeed, if $\gamma_i\to\gamma$ and
$t_i\to\infty$, Theorem~\ref{pointed} gives
\[
            d(\gamma_i(t_i),\gamma(t_i))/t_i\to0 .
\]
By compactness this gives equicontinuity for the maps at times
$R_i$ in a common realization of the convergence on bounded
balls. Every limiting ray from the vertex of a cone is radial.
For surjectivity approximate a unit point by points of radii
$t_i$ with $t_i/R_i\to1$, and take a subsequential limit of the
segments to them. Use \eqref{tracking} once more.

Two rays with distinct directions in one such limit have distinct
directions in every such limit. In fact put
\[
 b=b_\gamma,\qquad c=b_\sigma,\qquad s=b+c,\qquad t=b-c.
\]
The separated centers $\gamma(R_i),\sigma(R_i)$ give
Lemma~\ref{band} for this fixed $s,t$. We will use the slight
extension, for any fixed $A>1$,
\begin{equation}\label{wideband}
 \vol\{r<AR,\ R<s<3R,\ |t|<w\}\le C_A Rw
                \qquad(R\gg1,\ 0<w<R).
\end{equation}
In the proof of that lemma one only changes the inner cutoff in
\eqref{dtinner} to radii $AR,2AR$, sending the center radius
to infinity first. The same estimate holds on any fixed compact
subinterval of $0<s/R<\infty$ for sufficiently small $w/R$,
by a finite covering. In any other two-dimensional limit the
estimate passes to locally uniform limits of the rescaled functions
on the strict open inequalities. If the directions coincided there,
both functions would be calibrated on the common ray. The sector
test following \eqref{bandpair} would give mass at least
$c_0\varepsilon$ in a band of width $5\varepsilon^2$ in the
unit annulus, which is impossible. Interchanging the limits proves
the assertion. In particular two direction maps have the same
fibers. Their links are canonically homeomorphic, since both are
Hausdorff quotients of the same compact ray space.

\begin{lemma}\label{cosprofile}
For each fixed $\gamma$ with direction $\xi$ the locally uniform
limit of $b_\gamma/R_i$ is
\[
                    B(r,\zeta)=r\cos d_L(\xi,\zeta).
\]
\end{lemma}
\begin{proof}
Take any subsequential limit $B$. The triangle inequality along
$\gamma$ gives $B(x)\ge T-d(x,(T,\xi))$ for each fixed $T>0$.
Letting $T\to\infty$ gives the asserted lower bound. Also $B\le r$.
Through each $x$ in the cone there is a unit ray $z$ with
$z(0)=x$ and $B(z(u))=B(x)+u$. On the manifold such rays are
obtained by taking limits of minimizers to $\gamma(T)$ as
$T\to\infty$, using monotonicity in the Busemann definition.
Take a further limit from points approximating $x$.

If the directions of $z(u_j)$ tend to $\zeta\ne\xi$ along
$u_j\to\infty$, choose a ray $\sigma$ with direction $\zeta$.
Extract a limit $C$ of $b_\sigma/R_i$ with the same $B$. On the
cone $B+C,B-C$ satisfy \eqref{wideband} at every radius, by
rescaling before passing to the limit. Dilate this cone by
$2/u_j$, scaling both functions by the same factor and the measure
by its square. The estimate is invariant under this operation.
Any new limits of both functions equal $2$ at $(2,\zeta)$, for
$B$ by the calibration of $z$ and $r(z(u_j))/u_j\to1$, and for
$C$ by the calibration of the radial ray. The same sector test
gives a contradiction. Thus the direction of $z(u)$ tends to $\xi$.
The cosine law, with $d(x,z(u))=u$, now gives
\[
 B(x)\le\lim_{u\to\infty}(r(z(u))-u)
             =r(x)\cos d_L(\xi,\operatorname{dir}x).
\]
At the vertex both sides vanish.
\end{proof}

\subsection{Flux in a narrow strip}
Fix two distinct directions. In an interval link take the
subinterval joining them. In a circular link take both complementary
arcs between them. Write $d$ for an arc length, counting the two
arcs separately. We assume no such length is $\pi$. This holds
for all sufficiently close distinct directions in each fixed link.
Call an arc contributing if $d<\pi$.

Write $S,T$ for the limits of $s/R_i,t/R_i$. By
Lemma~\ref{cosprofile}, $T=0$ off the vertex precisely on the
midpoint rays of these arcs. There $S/r=2\cos(d/2)$, so only
contributing arcs meet $T=0$, $1\le S\le2$. Near each resulting
segment, the cone is locally Euclidean and the two nearest angular
paths to the directions vary continuously. In orthogonal coordinates
along and across the bisector, with a choice of sign,
\begin{equation}\label{bisec}
 S=aX,\qquad T=b_0Y,\qquad
 a=2\cos(d/2)>0,\qquad b_0=2\sin(d/2)>0 .
\end{equation}
In particular $a^2+b_0^2=4$. For two limits under comparison
choose $C>3$ so large that, on $C\le r\le 2C$ in either cone,
$T=0$ implies $S>3$ or $S<0$, with strict margins. The positive
bisector segments under consideration then lie in $r<C$.

Choose smooth nonnegative $\psi,\chi$ of integral one supported
in $(1,2)$ and $(-1,1)$ respectively. Define
\[
 A(R,w)=\frac1{Rw}\int_{B_{CR}(p)}
          \psi(s/R)\chi(t/w)|\nabla s|^2\,d\vol .
\]
Laplacian comparison gives $\Delta b,\Delta c\ge0$ in distributions.
These functions have unit gradient almost everywhere by the
existence of calibrating rays. Hence $\Delta s\ge|\Delta t|$ as
measures and \eqref{orth} holds for $s,t$.

\begin{lemma}\label{fluxmon}
If $R'>R$ and $R'$ goes to infinity along either selected
sequence, then for all sufficiently large $R'$ and sufficiently
small $w/R'$,
\[
                        A(R,w)\le A(R',w).
\]
\end{lemma}
\begin{proof}
Let $\Psi$ be the primitive of $\psi$ vanishing on $(-\infty,1]$.
Test $\Delta s\ge0$ with
\[
         \big(\Psi(s/R)-\Psi(s/R')\big)\chi(t/w)
\]
times a radial cutoff equal to one up to $CR'$ and zero beyond
$2CR'$. This test is nonnegative. On the cutoff annulus with
$|t|\le w$, the two primitives agree by the choice of $C$ and
uniform convergence. The term with $\chi'$ vanishes by
orthogonality. The inner derivative term includes the integral
over $B_{CR}(p)$ and possibly further nonnegative contributions,
and the outer one has no contribution on the cutoff annulus.
Dividing by $w$ proves the claim.
\end{proof}

\begin{lemma}\label{thinflux}
Put $F=\rho\sum_{d<\pi}\cot(d/2)$ for the chosen pair on the
selected cone. Then
\[
 \lim_{\varepsilon\downarrow0}\lim_{i\to\infty}
      A(R_i,\varepsilon R_i)=F,\qquad
 \limsup_{i\to\infty}A(R_i,w_i)\le F
                  \quad\text{if }0<w_i=o(R_i).
\]
\end{lemma}
\begin{proof}
Use the rescaled metric and measure $\nu_i=R_i^{-2}d\vol$,
and put $S_i=s/R_i$, $T_i=t/R_i$, $r_i=r/R_i$. Laplacians
below are measures for $\nu_i$. For small fixed widths in these
units the integrals are supported in disjoint neighborhoods of
the segments in \eqref{bisec}, strictly inside $r<C$.

\paragraph{Convergence off the cut directions.}
On compact subsets of these neighborhoods the energy densities
$|\nabla S_i|^2,|\nabla T_i|^2$ converge in local $L^1$ to
$a^2,b_0^2$, and the mass of $\Delta S_i$ tends to zero.
Here are details to account for the possible singular Laplacians.
Cover each compact set by finitely many smaller Euclidean balls.
The limiting functions of $b/R_i,c/R_i$ are linear there.
By \cite[Lemma 4.4(iv)]{CM} approximate them by linear combinations
of harmonic coordinate functions with locally uniform convergence
and convergent gradient Gram matrices. If $u_i$ denotes one such
Busemann function and $v_i$ the harmonic approximation, the
nonnegative measure $\Delta u_i$ has locally bounded mass by
testing with a cutoff and using the Lipschitz bound. Testing
$\Delta(u_i-v_i)$ with $\zeta_i^2(u_i-v_i)$ for a cutoff with
bounded gradient gives
$\int\zeta_i^2|\nabla(u_i-v_i)|^2\,d\nu_i=o(1)$ by uniform
convergence. Testing once more with a cutoff equal to one on
a smaller ball gives vanishing Laplacian mass there. This proves
both assertions.

For fixed sufficiently small $\varepsilon>0$, the limiting
contribution of one segment is consequently
\[
 \frac{\rho}{\varepsilon}\int
     \psi(aX)\chi(b_0Y/\varepsilon)a^2\,dX\,dY
                =\rho a/b_0.
\]
The analogous integral with $|\nabla T_i|^2$ gives $\rho b_0/a$.
Summing proves the first assertion.

\paragraph{Arbitrarily thin strips.}
Fix one segment and put $\phi_i=\psi(S_i)\zeta_i$. In a common
realization of the convergence, take $\zeta_i$ to be a Lipschitz
function of distance to the segment, equal to one within distance
$d_0$ and zero beyond $2d_0$. Choose $d_0>0$ so the closed
$2d_0$-neighborhoods on the cone are disjoint and lie in the
coordinate regions of \eqref{bisec} inside $r<C$. For some
fixed small $\delta>0$ and all large $i$, the set
\[
   \{r_i\le C,\ S_i\in\supp\psi,\ |T_i|\le\delta\}
\]
lies within distance $d_0/2$ of the union of the segments.
Otherwise a limit point as $\delta\downarrow0$ would satisfy
$T=0$ and $1\le S\le2$ away from all these segments.
Write $W_i=w_i/R_i\to0$ and set
\[
 (A_i,B_i)=\frac1{W_i}\int\phi_i\chi(T_i/W_i)
              \big(|\nabla S_i|^2,|\nabla T_i|^2\big)\,d\nu_i.
\]
The strip in the support of $\phi_i$ has mass $O(W_i)$ by
\eqref{wideband}, so both quantities are bounded.

Write $B_i(\delta)$ for the same integral at width $\delta$.
For $W_i<\delta$, take $P'=\chi$ and put
$P_i=P(T_i/W_i)-P(T_i/\delta)$. Then $|P_i|\le1$ and $P_i=0$
for $|T_i|\ge\delta$. Integration by parts gives
\[
 B_i-B_i(\delta)=-\int\phi_iP_i\,d\Delta T_i=o(1).
\]
Indeed, the derivative of $\psi(S_i)$ pairs to zero with
$\nabla T_i$ by orthogonality, and $\zeta_i$ is locally constant
where $\psi(S_i)P_i\ne0$ by the fixed margin above. The estimate
follows from $|\Delta T_i|\le\Delta S_i$ and vanishing Laplacian
mass on the support of $\phi_i$. The fixed-width calculation
therefore gives $B_i\to\rho b_0/a$.

To control $A_i$ we need an estimate uniform in the width.
Write $e_i=S_i-a r_i$, $\chi_i=\chi(T_i/W_i)$ and put
\[
 \eta_i=\sup\{|e_i(x)|:x\in\supp\zeta_i,\quad |T_i(x)|\le W_i\}.
\]
The supports lie in a fixed compact subregion of the coordinate
neighborhood in the limit. Any limit point in this supremum lies
on $T=0$, where \eqref{bisec} gives $S=a r$. Thus $\eta_i=o(1)$.
No comparison of $\eta_i$ with $W_i$ is available.

Since $\ip{\nabla S_i}{\nabla T_i}=0$ almost everywhere,
differentiating $\chi_i$ contributes zero in tests against
$\Delta S_i$. Positivity of that measure and \eqref{wideband}
therefore give
\[
 0\le\int\phi_i\chi_i\,d\Delta S_i
   =-\int\chi_i\ip{\nabla\phi_i}{\nabla S_i}\,d\nu_i
   \le C W_i.
\]
Here the band estimate applies also to the support of
$\nabla\phi_i$ since $\psi$ has compact support in $(1,2)$.
Testing with $e_i\phi_i\chi_i$ gives
\begin{align*}
 \left|\int\phi_i\chi_i\ip{\nabla e_i}{\nabla S_i}\,d\nu_i\right|
 &\le\eta_i\left(\int\phi_i\chi_i\,d\Delta S_i+
      2\int\chi_i|\nabla\phi_i|\,d\nu_i\right)\\
 &\le C\eta_i W_i=o(W_i).
\end{align*}
Divide by $W_i$ and use $2a\ip{\nabla S_i}{\nabla r_i}
\le|\nabla S_i|^2+a^2$. By \eqref{orth},
$\int\phi_i\chi_i\,d\nu_i=W_i(A_i+B_i)/4$, so
\[
 2A_i\le A_i+\frac{a^2}{4}(A_i+B_i)+o(1).
\]
Since $4-a^2=b_0^2$, this gives $b_0^2 A_i\le a^2 B_i+o(1)$
and hence $\limsup_i A_i\le\rho a/b_0$. Summing over the
contributing segments proves the second assertion.
\end{proof}

\subsection{Identification of the length and the density}
\begin{proof}[Proof of Theorem~\ref{unique}]
Consider any two two-dimensional limits, with direction maps
as above. For a sufficiently close pair of distinct directions
and their corresponding pair, both satisfy the arc restriction.
Select subsequences of the first and second sequences of
radii so that $R'_i/R_i\to\infty$. Fix a sufficiently small
$\varepsilon>0$. Keep the physical width $w_i=\varepsilon R_i$
unchanged in Lemma~\ref{fluxmon}. Its relative width on the
second sequence tends to zero. Hence Lemma~\ref{thinflux} yields
\[
 \lim_{i\to\infty} A(R_i,\varepsilon R_i)
     \le \limsup_{i\to\infty}A(R'_i,\varepsilon R_i)\le F_2 .
\]
Now send $\varepsilon\downarrow0$ to get $F_1\le F_2$. A new
selection with $R_i/R'_i\to\infty$, using $w_i=\varepsilon R'_i$,
gives the reverse inequality. Thus $F_1=F_2$ for every such pair.

For a pair at small link distance $x$, the short arc contributes
$\rho\cot(x/2)$ and the other arc, if present, contributes a
bounded term. Thus $F\sim2\rho/x$. By uniform continuity of the
link homeomorphism, corresponding distances satisfy
$x_2/x_1\to k=\rho_2/\rho_1$ uniformly as $x_1\to0$.
Subdivide any arc into equal short arcs. For fine subdivisions
their images are minimizing, again by uniform continuity.
Summing lengths and passing to the limit shows that every arc
length is multiplied by $k$.

Interchange the links if necessary so $k\ge1$. For a close pair
of distinct points, let $d$ range over the lengths of the arcs
joining them in the first link. Equality of the fluxes gives
\[
   \sum_d \big(\cot(d/2)\big)_+
    =\sum_d k\big(\cot(kd/2)\big)_+ .
\]
For $1\le t\le k$ we have $td<2\pi$. The function
$t\mapsto t(\cot(td/2))_+$ decreases strictly until $td=\pi$
and vanishes thereafter, since $u\cot u$ decreases on $(0,\pi/2)$.
The short arc would give strict inequality if $k>1$. Thus $k=1$,
and the links are isometric with equal densities.

Finally the family of pointed closed unit balls in the rescaled
metrics has a connected set of limits as $R\to\infty$. Indeed
it is a continuous family in pointed Gromov--Hausdorff distance
by radial truncation of minimizers, and its tails have compact
closure by doubling. Their nested intersection is connected.
Every limiting ball occurs in a measured blow-down by pointed
measured compactness and radial truncation to closed unit balls.
The unit balls of one-dimensional limits belong to the compact
family of pointed intervals $([-a,1],0)$, $0\le a\le1$.
The single two-dimensional ball, if present, has positive
distance from that family. Thus the two types cannot coexist.
In the two-dimensional case every subsequential volume ratio
is $\rho\ell/2$, proving the asserted convergence.
In the one-dimensional case, Lemma~\ref{onedalt} gives a ray
based at its endpoint unless $M=\R\times K$ with $K$ compact.
Such a product has linear volume growth and its unique metric
limit is the line.
\end{proof}

\begin{remark}\label{xue:end}
For comparison, at positive asymptotic volume ratio the pointed and
spherical functions satisfy $b_p(x)\sim\widehat b_p(x)\sim d(p,x)$
under $\Ric\ge0$ (cf.\ Shen \cite{Shen}). Indeed, write
$\mathcal R_p$ for the union of rays from $p$ and $c(\xi)$ for
the cut time in direction $\xi$. The polar Jacobian bound gives
\[
 \frac{\vol(B_{2R}(p)\setminus\mathcal R_p)}{R^n}
 \le\frac1n\int_{\{c(\xi)<\infty\}}\min\{2,c(\xi)/R\}^n\,d\xi
 \longrightarrow0 .
\]
For $d(p,x)=R$ and fixed $0<\delta<1$, Bishop--Gromov gives
$\vol B_{\delta R}(x)\ge \nu(\delta R)^n$, where
$\nu=\lim V_p(R)/R^n>0$ is independent of the center. Thus
$B_{\delta R}(x)$ meets a ray from $p$ for all large $R$, giving
$(1-2\delta)R\le b_p(x)\le\widehat b_p(x)\le R$.
An individual ray function can fail to be proper even in Euclidean
space. The logarithmic example in Theorem~\ref{thm:xue} below
shows that a logarithmic volume exponent equal to $n$ alone
does not force properness of either point-based function.
\end{remark}

\section{Prescribed volume and nonproper Busemann functions}\label{sec:xue}

The properness question appears as Questions 3.1 and 3.2 of Wei
\cite{WeiNotes} and Questions 7 and 11 of Pan and Wei
\cite{PWSurvey}, the second question in each pair singling out
dimension three. Pan and Wei \cite[Theorem A]{PW} gave counterexamples
in dimensions at least four, and Xue \cite[Theorem 1.1]{Xue3}
settled dimension three. Xue subsequently obtained a $2$-positive
curvature operator in every dimension at least three
\cite[Theorem 1.4]{Xue}. We prescribe the asymptotic volume
while retaining this curvature inequality.

\begin{theorem}\label{thm:xue}
Let $n\ge3$, $2<a<n$ and $c>0$. There is a smooth complete metric
on $\R^n$ with bounded curvature and $2$-positive curvature operator
such that
\[
                    V_p(R):=\vol B_R(p)\sim cR^a
\]
for every $p$. Each of $b_p$, $\widehat b_p$ and $b_\gamma$, for
every $p$ and every ray $\gamma$, is constant on the same closed
noncompact axis. All these functions are therefore nonproper.
The unique pointed asymptotic cone is the Euclidean half-plane
based at a boundary point. The same conclusions hold with the
volume law replaced by
\[
             V_p(R)\sim c_0\,\frac{R^n}{(\log R)^{n-2}}
\]
for some $c_0>0$.
\end{theorem}

Here $2$-positivity means that the two smallest eigenvalues of
the curvature operator, counted with multiplicities, have positive
sum. In particular $\Ric>0$, since the sum of any two distinct
terms in a Ricci trace in an orthonormal frame is bounded below
by that sum of eigenvalues.
The half-plane is polar, so these examples also exhibit the
phenomenon of \cite[Theorem B]{PW} in every dimension $n\ge3$.

\subsection{Choice of the metric}
Write $m=n-2$ and use polar coordinates $(r,\omega)$ on the first
factor of $\R^{m+1}\times\R$, with $z$ the coordinate on the
second. In Xue's metric \cite[Section 5]{Xue} the unperturbed
sphere radius grows like $r^{1/2}$. We allow growth like
$r^\beta$, where $\beta=(a-2)/m$, and use $\beta=1$ to denote
the logarithmically corrected case. For $L\ge4$ put
\[
 s=\sqrt{1+r^2},\quad v=\sqrt{1+z^2},\quad u=v/s,\quad
 q=r^2/s^2,\qquad \eta(t)=(L+\log t)^{-1}\quad (t\ge1).
\]
Set $\theta=\beta/2$ and define
\[
 (F(r),\tau(s))=
 \begin{cases}
 (rs^{\beta-1},1-\beta),&0<\beta<1,\\
 (rL\eta(s),\eta(s)),&\beta=1.
 \end{cases}
\]
Thus $F\le r$, $1-\tau\ge\theta$, and $w=F'/F=(1-\tau q)/r>0$
for $r>0$. With $\dot\tau=s\,d\tau/ds$ and $\kappa=-F''/F$,
\begin{equation}\label{xue:radial}
 s^2\kappa=\tau\big(3-(2+\tau)q\big)+q\dot\tau\ge c_\beta\tau.
\end{equation}
Indeed $rq'=2q(1-q)$, and $\dot\tau$ equals $0$ in the power
case and $-\tau^2$ in the logarithmic case.

The following profiles couple the axial and spherical warps.
For $u>0$ let
\[
 P(u)=\frac{1}{1+u},\quad W(u)=-uP'(u)=\frac{u}{(1+u)^2},
 \qquad \ell(u)=\frac{(uW(u))'}{W(u)}=\frac{2}{1+u}.
\]
Take a smooth nonincreasing cutoff $\chi$ valued in $[0,1]$,
equal to one on $(-\infty,\log(8/\theta)]$ and eventually zero,
with $|\chi'|\le\theta/8$. Define
\[
 B(0)=0,\qquad B'(u)=2uW(u)\chi(\log u).
\]
With $H=\eta(v)$ and a small parameter $\varepsilon>0$, put
\[
 A=\varepsilon H(P(u)-P(v)),\qquad b=\varepsilon HqB(u),
 \qquad h=1-A,\qquad f=F(1-b).
\]
The metric is
\begin{equation}\label{xue:metric}
               g=dr^2+h^2dz^2+f^2g_{S^m}.
\end{equation}
The multiplier $H$ tends to zero as $|z|\to\infty$, yet
$\int_1^\infty H\,dz/z=\infty$. The first property gives a
precise volume asymptotic and the second excludes oblique rays
starting on the axis.

Since $P$ decreases, $u\le v$ and $B$ is bounded and nonnegative,
$1/2\le h,1-b\le1$ for all sufficiently small $\varepsilon$.
Both $h$ and $f/r$ are smooth functions of $(r^2,z)$ equal to one
at $r=0$. Indeed, in Cartesian coordinates $x\in\R^{m+1}$ the
first and last terms of \eqref{xue:metric} together are
\[
 (f/r)^2|dx|^2+\frac{1-(f/r)^2}{r^2}(x\cdot dx)^2,
\]
which extends smoothly. Closed metric balls lie in bounded
coordinate cylinders by the length bound from $dr^2+dz^2/4$.
This proves completeness.

\subsection{The curvature inequality}
Let $N$ be the meridian half-plane with metric $dr^2+h^2dz^2$.
Use the sign convention that the round unit sphere has curvature
one. For $r>0$ the warped product curvature operator is block
diagonal, with one meridian entry $K$, $m$ mixed blocks $Q$,
and $\binom m2$ spherical entries $J$, given by
\[
 K=\frac{A_{rr}}h,\qquad Q=-\frac{\Hess_N f}{f},\qquad
 J=\frac{1-|\nabla_N f|^2}{f^2}.
\]
In the frame $\partial_r,h^{-1}\partial_z$ on $N$ this reads
\begin{align}
 Q_{11}&=\kappa+\frac{b_{rr}+2wb_r}{1-b},\nonumber\\
 Q_{12}&=\frac{b_{rz}+wb_z}{h(1-b)}
             +\frac{A_rb_z}{h^2(1-b)},\label{xue:Q}\\
 Q_{22}&=\frac{A_r}h\left(w-\frac{b_r}{1-b}\right)
          +\frac{b_{zz}}{h^2(1-b)}+\frac{A_zb_z}{h^3(1-b)}.\nonumber
\end{align}
For instance $\nabla_{h^{-1}\partial_z}(h^{-1}\partial_z)
=-(h_r/h)\partial_r$ and $\nabla_{\partial_r}(h^{-1}\partial_z)=0$.
Since $K$ occurs just once, it suffices to prove
$Q>0$, $Q+KI_2>0$, and $J>|K|$ when $m\ge2$.

\begin{lemma}\label{xue:bounds}
Put $G=HW(u)$. Uniformly for $r>0$, $z\in\R$, $L\ge4$ and
$0<\varepsilon\le1$, one has $G\le C\tau$ and
\begin{align}
 A_r&=\frac{\varepsilon rG}{s^2},\qquad
 A_{rr}=\frac{\varepsilon G}{s^2}(1-q-q\ell),\qquad
 |A_z|\le C\varepsilon H/v,\label{xue:axial}\\
 \frac{|b_r|}r+|b_{rr}|&\le C\varepsilon\tau/s^2,\qquad
 \frac{|b_z|}r+\frac{|b_z|}v+|b_{rz}|\le C\varepsilon G/s^2,
 \label{xue:errors}\\
 \ell-\frac\theta2-\frac CL
   &\le \frac{s^2b_{zz}}{\varepsilon qG}\le C .
 \label{xue:cancellation}
\end{align}
The constants may depend on $\beta$ and the cutoff.
\end{lemma}

\begin{proof}
For $u\ge1$, $H\le\eta(s)$. For $u<1$,
$H/\eta(s)=1-H\log u$ and $u(1-\log u)\le1$.
Thus $G\le H\min\{u,1\}\le\eta(s)\le C\tau$.
Use $u_r=-ru/s^2$, $u_z=z/(vs)$, $u_{zz}=1/(sv^3)$,
$|H_z|\le H^2/v$ and $|H_{zz}|\le3H^2/v^2$.
Differentiation gives \eqref{xue:axial}.

The key estimate is
\[
 \min\{B''(u),B'(u)/u\}\ge(\ell-\theta/2)W.
\]
In fact $B''=2W(\ell\chi+\chi')$, with the cutoff evaluated at
$\log u$. For $u\le8/\theta$ the two entries are $2\ell W$
and $2W$. For $u>8/\theta$ one has $\ell\le\theta/4$,
$B''\ge-\theta W/4$ and $B'\ge0$. The estimates
$B=O(u^3)$, $B'=O(u^2)$, $B''=O(u)$ near zero and constancy of
$B$ for large $u$ yield
\begin{align*}
 B/u+B/u^2+|B'|+|B'|/u+(1+u)|B''|&\le CW,\\
 B+u|B'|+u^2|B''|&\le C\min\{u,1\}.
\end{align*}
In particular,
\[
 b_{zz}=\frac{\varepsilon qH}{s^2}
   \left(\frac{z^2}{v^2}B''+\frac1{v^2}\frac{B'}u\right)
    +\varepsilon q(2H_zB'u_z+H_{zz}B).
\]
The last term has absolute value at most $C\varepsilon qG/(Ls^2)$.
The two coefficients in parentheses sum to one. This proves
\eqref{xue:cancellation}.

Finally $b_r=\varepsilon HrU/s^2$ for
$U(q,u)=2(1-q)B-quB'$. The preceding estimates give
\[
 |U|+|\partial_qU|+u|\partial_uU|\le C\min\{u,1\},
 \qquad |U|/u+|\partial_uU|\le CW .
\]
Differentiate $b_r$ using $q_r=2r/s^4$ to obtain the bounds
for $b_r,b_{rr},b_{rz}$. The remaining bounds follow from
$|b_z|\le C\varepsilon qH(B/u+|B'|)/s$ by dividing by $r$
and by $v=us$.
\end{proof}

\begin{prop}\label{xue:curvature}
For $L$ sufficiently large and then $\varepsilon>0$ sufficiently
small, \eqref{xue:metric} has bounded curvature and $2$-positive
curvature operator.
\end{prop}
\begin{proof}
Set $Q_j=Q+jKI_2$ for $j=0,1$. Substitution of
Lemma~\ref{xue:bounds} in \eqref{xue:Q} gives
\begin{align*}
 (Q_j)_{11}&=\kappa+O(\varepsilon\tau/s^2),\qquad
 |(Q_j)_{12}|\le C\varepsilon G/s^2,\\
 (Q_j)_{22}&=wA_r+jA_{rr}+b_{zz}+O(\varepsilon^2G/s^2).
\end{align*}
Indeed $|A_rb_r|\le C\varepsilon^2 r^2 G\tau/s^4$,
$|A_zb_z|\le C\varepsilon |b_z|/v$, and replacing the
denominators by one in the linear terms costs a relative
error $O(\varepsilon)$. The purpose of the perturbation $b$
is now visible. The negative term $-q\ell$ in $s^2A_{rr}/
(\varepsilon G)$ is compensated by \eqref{xue:cancellation},
giving
\[
 \frac{s^2(Q_j)_{22}}{\varepsilon G}\ge
 (1+j)(1-q)+q\big(1-\tau+(1-j)\ell-\theta/2\big)
          -C(L^{-1}+\varepsilon).
\]
As $1-\tau\ge\theta$, the right side is at least $\theta/4$
after the indicated choices. By \eqref{xue:radial},
$(Q_j)_{11}\ge c_\beta\tau/(2s^2)$. Since $G\le C\tau$,
we may decrease $\varepsilon$ to obtain
\[
             s^4\det Q_j\ge c\varepsilon\tau G
                         -C\varepsilon^2G^2>0 .
\]
For the spherical entries,
\[
 |\nabla_N f|\le F'+F(|b_r|+2|b_z|)
       \le (F/r)(1-\tau q+C\varepsilon\tau q)\le1-\tau q/2 .
\]
It follows that $J\ge\tau/(2s^2)>|K|$ for small $\varepsilon$.

At the axis put $k_0=\varepsilon HW(v)$ and
$j_0=3\tau(1)+6\varepsilon HB(v)$. Taylor expansion gives
\[
 h=1-k_0r^2/2+O(r^4),\qquad f=r-j_0r^3/6+O(r^5).
\]
The expansions are uniform in $z$, also after up to two
$z$-derivatives, since $P(u)=s/(s+v)$ and $B$ is constant for
large $u$. Hence $K\to k_0$, $Q\to\operatorname{diag}(j_0,k_0)$
and $J\to j_0$ wherever $J$ occurs. Both $j_0,k_0$ are positive
at each axis point. This gives strict positivity there and
uniform boundedness of the curvature near the axis. Outside
any fixed coordinate tube $r<r_0$ with $r_0>0$, the formulas
above and $f\ge F(r_0)/2$ give the global curvature bound.
\end{proof}

\subsection{Rays starting on the axis}
The profiles here fall outside the criterion of
\cite[Theorem 3.1]{Xue}. The faster angular profiles violate
$f^2\le r$. Moreover, for every profile considered here, on
$r=|z|\to\infty$ we have $-rh_r=\varepsilon qHW(u)\to0$,
so condition (iii) fails. For $r=t$, $z=t^2$ and $t\to\infty$
one has $u\sim t$ and $1-q-q\ell\sim-2/t$. Consequently
\eqref{xue:axial} gives $z^2K\sim-2\varepsilon H\to0$,
which also rules out (iv). We need only classify rays issuing
from the axis $\mathcal A=\{r=0\}$. The argument below depends
solely on the meridian geometry and therefore applies to the
varying profile in Section~\ref{sec:logx} as well.

\begin{lemma}\label{xue:rays}
All rays from $\mathcal A$ have constant $z$ and $\omega$ and
satisfy $r(t)=t$. For all $x_1,x_2\in\mathcal A$ and every
sequence $y_i$ escaping compact sets,
\begin{equation}\label{xue:difference}
             d(x_1,y_i)-d(x_2,y_i)\longrightarrow0 .
\end{equation}
\end{lemma}

\begin{proof}
Distances from the axis agree with meridian distances, since
projection shortens lengths and every meridian path lifts at
the fixed angle of its endpoint. Extend $h$ evenly across the
axis to the full meridian plane. Folding a curve by
$r\mapsto |r|$ preserves its length. Thus the projection of
any ray from the axis is a unit-speed minimizing ray in this
smooth double with $r(t)\ge0$.

If $r'(0)=0$, uniqueness gives $r=0$ and $z=z(0)\pm t$.
The Gaussian curvature there is $k_0=\varepsilon H v/(1+v)^2$.
On $[T,2T]$ this is at least $c/(T\log T)$ for large $T$.
A parallel unit normal multiplied by $\sin(\pi(t-T)/T)$
has index form at most $\pi^2/(2T)-c/(2\log T)<0$, impossible
on a minimizing segment. Thus $r'(0)>0$. The geodesic equation
and \eqref{xue:axial} give
\[
       r''=hh_r(z')^2\le0,\qquad
       -h_r=\varepsilon H\frac{r}{s}\frac{v}{(s+v)^2}.
\]
As $r\ge0$, concavity forces $r'\ge0$. If $r'(0)<1$, unit
speed gives $0<c\le|z'|\le2$ with fixed sign. Thus
$v\as t$, $s\le 1+t$, and $r/s$ stays bounded below for
large $t$. The equation yields $-r''\ge c/(t\log t)$, which
contradicts $r'\ge0$ by integration. Hence $r'(0)=1$.
Uniqueness gives the asserted radial geodesic, and equality of
speeds forces its angle to be constant.

Pass to a subsequence attaining the upper limit of the
difference in \eqref{xue:difference}. Minimizers from $x_2$
to $y_i$ subconverge locally to a radial ray. For each fixed
$T>0$, use the point at time $T$ on the minimizers and the
triangle inequality. A straight meridian segment and $h\le1$
bound the upper limit by
$\sqrt{T^2+(z(x_1)-z(x_2))^2}-T$. Let $T\to\infty$ and
interchange $x_1,x_2$.
\end{proof}

Apply \eqref{xue:difference} to points on any ray to see that
$b_\gamma$ is constant on $\mathcal A$. The assertion follows
for $b_p$ by taking the supremum. It holds for $\widehat b_p$
as well, since \eqref{xue:difference} is uniform outside
sufficiently large balls for each fixed pair $x_1,x_2$. Taking
infima of distances over a sphere therefore preserves the
conclusion. For $p\in\mathcal A$ one even has
$b_p(x)=\widehat b_p(x)=r(x)$. The radial ray from $p$ at the
angle of $x$ gives $b_p(x)\ge r(x)$ by the straight meridian
comparison. The reverse bound follows from $b_p\le\widehat b_p$
and the Lipschitz bound for $\widehat b_p$, which vanishes on
$\mathcal A$.

\subsection{Volume and the pointed limit}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:xue}]
Take $o$ at $r=z=0$ and set
\[
 Z(z)=\int_0^z\left(1-\varepsilon\eta(\sqrt{1+t^2})\right)\,dt.
\]
Since $1-\varepsilon H\le h\le1$, the projection $(r,Z(z))$
is length nonincreasing, and a straight meridian segment gives
the upper bound
\begin{equation}\label{xue:ball}
        \sqrt{r^2+Z(z)^2}\le d(o,(r,\omega,z))\le\sqrt{r^2+z^2}.
\end{equation}
In particular $|Z(z)|\ge|z|/2$ and $Z(z)/z\to1$ as
$|z|\to\infty$. Write $I_R(x,y)$ for the indicator of
$d(o,(Rx,\omega,Ry))<R$, independent of $\omega$.
With $\sigma_m=\vol S^m$, the volume element $hf^m\,dr\,dz\,d\omega$
gives
\[
 \frac{V_o(R)}{R^2F(R)^m}
 =\sigma_m\int_0^1\int_{-2}^2 I_R(x,y)h(Rx,Ry)
                   \left(\frac{f(Rx,Ry)}{F(R)}\right)^m\,dy\,dx .
\]
The integrand is bounded by one. The indicator converges almost
everywhere to that of the unit half-disk $D_+=\{x\ge0,\ x^2+y^2<1\}$.
For $x>0$ and $y\ne0$, $H(Ry)\to0$, so $h\to1$ and
$f(Rx,Ry)/F(R)\to x^\beta$. Dominated convergence gives the limit
\[
            C_\beta=\sigma_m\int_{D_+}x^{m\beta}\,dx\,dy>0 .
\]
For $\beta<1$, $F(R)\sim R^\beta$ and $2+m\beta=a$.
A homothety of distances by $\lambda>0$ changes $C_\beta$ to
$\lambda^{n-a} C_\beta$, so any $c>0$ is possible.
For $\beta=1$, $C_\beta=\omega_n$ by Euclidean polar
coordinates and $F(R)\sim LR/\log R$, giving $c_0=\omega_n L^m$.
Shifting the center by a fixed distance preserves both asymptotics.

Finally, on $B_{AR}(o)$ for fixed $A>0$, the coordinate map
$(r,z)/R$ has distortion tending to zero for the rescaled
distance $d/R$. For the lower bound use the projection
$(r,Z(z))/R$ and $\sup_{|z|\le2AR}|Z(z)-z|=o(R)$. For the upper
bound use a straight meridian segment and then change angle at
the endpoint at cost at most $\pi F(AR)=o(R)$. By
\eqref{xue:ball} the image contains the radius-$A$ half-disk
and lies within $o(1)$ of it. This proves pointed convergence
at all scales to the Euclidean half-plane.
\end{proof}

\section{Nonproperness at logarithmic order two}\label{sec:logx}

The positive margin $1-\tau$ in Proposition~\ref{xue:curvature}
can tend to zero if the cutoff in $B$ is allowed to move.

\begin{theorem}\label{logx}
For every $n\ge3$ there is a complete smooth metric of bounded
curvature and $2$-positive curvature operator on $\R^n$ with
\[
       V_p(R)=R^{2+o(1)},\qquad V_p(R)/R^2\to\infty .
\]
All ray, pointed and spherical Busemann functions are constant
on a common noncompact axis. The unique pointed asymptotic cone
is a Euclidean half-plane based at a boundary point.
\end{theorem}

\begin{proof}
Keep $m,s,v,u,q,\eta,P,W,\ell,H=\eta(v)$ and $A$ from
Section~\ref{sec:xue}. In particular the meridian metric is
unchanged. Choose a smooth nonincreasing function $\chi$ equal
to one on $(-\infty,1/4]$ and zero on $[1/2,\infty)$. Fix
$A_*>64(1+\|\chi'\|_\infty)$ and take $L$ sufficiently large.
Write
\[
 \Lambda(t)=\log(L+\log t),\quad
 \delta(s)=\frac{A_*}{\Lambda(s)}\le\frac14,\qquad
 \mu=\sqrt{\eta(s)},\qquad U=\mu^{-1}.
\]
Use \eqref{xue:metric} with $h=1-A$ and $f=F(1-b)$, where
\begin{align*}
 F(r)&=\frac r s\exp\left(\int_1^s\delta(t)\frac{dt}{t}\right),
 & b&=\varepsilon HqB(s,u),\\
 B(s,u)&=4\int_0^u xW(x)\chi\left(\frac{\log x}{\Lambda(s)}\right)dx,
 &\tau&=1-\delta(s).
\end{align*}
Then $F\le r$, $w=(1-\tau q)/r$ as before, and the identity in
\eqref{xue:radial} gives $s^2\kappa\ge(3/4)\delta(s)$ since
$\dot\tau\ge0$.

\paragraph{Estimates for the moving cutoff.}
Put $\rho=\min\{u^3,u,U\}$, $G=HW(u)$ and $D=H\rho/u$.
For $i+j\le2$ we have
\[
   |(s\partial_s)^i(u\partial_u)^jB(s,u)|\le C\rho.
\]
Here $s$ and $u$ are independent variables. Indeed $xW(x)$ is
bounded by $\min\{x^2,1\}$, the integrand vanishes for $x\ge U$,
and differentiated cutoffs are bounded and supported on
$\sqrt U\le x\le U$. Logarithmic $u$-derivatives use the upper
endpoint of the integral. We will use
\begin{equation}\label{moving}
 H\rho\le C\mu,\qquad G\le C\eta(s),\qquad
 H\rho/u^2\le CG,\qquad D^2\le C\mu G .
\end{equation}
For $u\le1$ we have $W(u)\ge u/4$, $\rho=u^3$ and
$H/\eta(s)=1-H\log u$. Since $u(1-\log u)\le1$, we have
$Hu\le\eta(s)$ and $D^2/G\le4Hu^3\le4\eta(s)$.
For $u\ge1$, $H\le\eta(s)$, $W(u)\ge1/(4u)$ and
$\rho=\min\{u,U\}$. Hence $H\rho\le\eta(s)U=\mu$ and
\[
 \frac{D^2}{G}\le4H\frac{\min\{u,U\}^2}{u}
              \le4\eta(s)U=4\mu .
\]
In both ranges $\rho/u^2\le4W(u)$, giving the remaining bound.

In particular $0\le b\le C\varepsilon q\mu$. Smoothness and
completeness follow as in Section~\ref{sec:xue}. Applying
$\partial_r=(r/s^2)(s\partial_s-u\partial_u)$ to $B$,
using $q_r=2r/s^4$ and the $z$-derivatives in
Lemma~\ref{xue:bounds}, gives
\[
 \frac{|b_r|}{r}+|b_{rr}|\le \frac{C\varepsilon\mu}{s^2},\qquad
 |b_z|\le\frac{C\varepsilon qD}{s},\qquad
 |b_{rz}|\le\frac{C\varepsilon rD}{s^3}.
\]
For the second axial derivative, $s$ is fixed. Thus
\[
 \frac{s^2 b_{zz}}{\varepsilon q G}
 =\frac{z^2}{v^2}\frac{B_{uu}}{W}+
    \frac1{v^2}\frac{B_u}{uW}+O(H).
\]
The error follows from $|H_z|\le H^2/v$, $|H_{zz}|\le3H^2/v^2$
and $\rho/u^2\le CW$. The coefficients sum to one. Since
$B_{uu}=4W(\ell\chi+\chi'/\Lambda(s))$ and $B_u/u=4W\chi$,
\[
 \ell+e\le \frac{\min\{B_{uu},B_u/u\}}{W}\le C,\qquad
 e=\begin{cases}2,&u\le1,\\ -\delta(s)/4,&u>1.\end{cases}
\]
For $u\le1$ both entries divided by $W$ are at least four.
For $1<u\le\sqrt U$ they are at least $\ell$.
After that, $\ell\le2\eta(s)^{1/4}\le\delta(s)/8$ for large $L$,
and $4\|\chi'\|_\infty/\Lambda(s)<\delta(s)/16$.

\paragraph{Positivity.}
Fix $0<\varepsilon\le1$ and take $L$ large. For $Q_j=Q+jKI_2$
with $j=0,1$, equations \eqref{xue:Q}, \eqref{xue:axial} and
\eqref{moving} imply
\begin{align*}
 s^2(Q_j)_{11}&\ge(3/4)\delta(s)-C\varepsilon\mu,\qquad
 s^2|(Q_j)_{12}|\le C\varepsilon D,\\
 \frac{s^2(Q_j)_{22}}{\varepsilon G}
 &\ge (1+j)(1-q)+q\big(\delta(s)+(1-j)\ell+e\big)
                  -C(H+\varepsilon\mu).
\end{align*}
Indeed $s^2|A_z b_z|\le C\varepsilon^2 H G$ by
$D/u\le CG$, and the denominator errors are
$O(\varepsilon H+\varepsilon\mu)$ after division.
For $u\le1$ the first two terms in the last line sum to
at least one. This extra margin is needed because $H$ can be
much larger than $\delta(s)$. For $u>1$ we have $H\le\eta(s)$.
To check uniformity at infinity, put $x=L+\log s\ge L$.
Then $\mu/\delta(s)^2=(\log x)^2/(A_*^2\sqrt x)$, whose
supremum over $x\ge L$ tends to zero. With $L$ sufficiently
large we obtain $s^2(Q_j)_{11}\ge c\delta(s)$ and
$s^2(Q_j)_{22}\ge c\varepsilon G\delta(s)$ in both ranges.
Using $D^2\le C\mu G$ for the off-diagonal entry yields
\[
 s^4\det Q_j\ge c\varepsilon\delta(s)^2G-C\varepsilon^2\mu G>0.
\]
Since $D\le C\mu$, the spherical estimate becomes
$|\nabla_N f|\le(F/r)(1-\tau q+C\varepsilon\mu q)$, giving
$J\ge c/s^2>|K|$. At the axis the expansions in
Proposition~\ref{xue:curvature} hold with $B(1,v)$ in place of
$B(v)$. For $s$ near one the cutoff range in $u$ stays bounded
for fixed $L$, so the expansions and the required derivatives
are uniform in $z$. This proves bounded curvature and strict
positivity also at the axis.

\paragraph{Geometry at infinity.}
Lemma~\ref{xue:rays} uses only the meridian metric and the
length comparison under projection. It gives exactly the same
conclusion here for the three Busemann functions. Direct integration
or l'H\^opital's rule gives
\[
 \log F(R)\sim A_*\frac{\log R}{\log\log R}.
\]
Moreover $F(Rx)/F(R)\to1$ for each $x>0$, since $\delta$ tends
to zero and the integration interval has bounded logarithmic
length. In the half-disk integral following \eqref{xue:ball},
$b\to0$ for each fixed $x>0$ by \eqref{moving}. Dominated
convergence and a change of center give
\[
                 V_p(R)\sim\frac{\pi\sigma_m}{2}R^2F(R)^m .
\]
The same projection and angle estimate apply since $F(R)=o(R)$.
This proves the theorem.
\end{proof}

\topic{III}{Does properness imply finite generation?}
\section{Proper Busemann functions and infinite generation}\label{sec:caps}

Pan and Wei \cite[Question 12]{PWSurvey} ask how properness of
the Busemann function is related to finite generation. We address
the implication from properness to finite generation with a uniform
estimate for the entire family of rays from a point.

\begin{theorem}\label{thm:caps}
For each $n\ge4$ there is a complete one-ended $n$-manifold $M$
with $\Ric>0$ and $\pi_1(M)\cong\pru$ such that, for every $p\in M$,
\begin{equation}\label{caps:exhaust}
 \lim_{x\to\infty}\ \inf_{\gamma(0)=p} b_\gamma(x)=+\infty ,
\end{equation}
where $\gamma$ ranges over unit-speed minimizing rays. In fact,
as $y$ escapes compact sets the functions $d(p,y)-d(\cdot,y)$
converge locally uniformly to a common exhaustion
$b_\gamma=b_p=\widehat b_p$ for every $\gamma\in\mathcal R(p)$.
The examples may be chosen with
\[
 \liminf_{R\to\infty}\frac{\log V_M(R)}{\log R}
  =\liminf_{R\to\infty}\frac{\log V_{\widetilde M}(R)}{\log R}=1.
\]
\end{theorem}

We use the mapping tori and holonomy interpolation of Wu and Yan
\cite{WY}. The issue is metric. A point deep in a block must be able
to reach its far boundary at a cost comparable, up to a controlled
\emph{additive} error, to the shortest crossing of the block.
A multiplicative error would cost an arbitrarily large amount on a
long block. To obtain the additive estimate we change the shape of the
outer boundary around the two holes and compare paths in the angular
necks with straight segments in a Euclidean sector.

\subsection{A block with a bound on the excess distance}
For a compact connected block $P$ with incoming and outgoing boundaries
$I,O$, respectively, use intrinsic distances and put
\[
 w(P)=d_P(I,O),\qquad
 E(P)=\sup_{x\in P}d_P(x,O)-w(P).
\]
All boundary curvatures use the outward normal with
$\II(X,Y)=\langle\nabla_X\nu,Y\rangle$.

\begin{prop}\label{caps:piece}
For $m\in\{2,3\}$ and any $R_*,\delta_*>0$ there is a smooth
Ricci-positive metric on a closed $(m+1)$-ball with the interiors
of two disjoint smaller balls removed, with the following properties.
The two incoming spheres have round metric of radius $R_*$ and
principal curvatures greater than $-\delta_*$. The outgoing sphere
is round and strictly convex. An orientation-preserving isometric
involution exchanges the two incoming spheres and acts on the
outgoing sphere by an axial half-turn if $m=2$ and by the antipodal
map if $m=3$. Moreover,
\begin{equation}\label{caps:def}
                 E(P)<\pi R_*+1 .
\end{equation}
\end{prop}

In particular the error bound in \eqref{caps:def} is independent of
$\delta_*$. This feature will allow the length of a cylinder to be
chosen before constructing the next block.

\subsection{The metric surrounding the holes}
Write $k=m-1$, $0<r<\pi/40$, $\tau=\tan r$, $a=r\cot r$ and $B=2a$.
We shall take $r$ small. Let $w>0$ be the waist parameter in
\cite[Proposition 4.2 and Appendix A]{WY}. Its upper bounds will
be imposed after the choice of $r$. With $\mathcal R$ the function
of \cite[Lemma A.1]{WY} on $[0,5r]$, define
\[
 H_0(T)=\cos(\tau T),\qquad
 F_0(T)=\tau^{-1}\mathcal R(\tau T),\qquad f_0=F_0/F_0(1).
\]
The original metric in the rescaled coordinates $T,Z$ is
$dT^2+H_0^2dZ^2+F_0^2 g_{S^k}$, with the orbits collapsing
smoothly on the axis $T=0$. Here $F_0(a)=w$ and $F_0''<0$ off
the axis. By the choice of $\mathcal R$ in \cite[(A.7)--(A.9)]{WY},
\[
 \cos^2 r\le(\mathcal R'/\mathcal R)\tan t\le1,
 \qquad 0<t\le5r.
\]
Thus $f_0$ and $f_0'$ on $1\le T\le2$ are bounded above and
away from zero independently of small $r,w$. Also
$F_0(1)\le w\sin(\tau)/\sin r$ because $\mathcal R(t)/\sin t$
is nonincreasing.

\paragraph{The outer boundary.}
Choose a smooth increasing function $\zeta:[0,1]\to[0,\pi/2]$
with $\zeta(0)=0$, all its derivatives vanishing at zero,
$\zeta'>0$ on $(0,1]$ and $\zeta$ affine near $1$ with
$\zeta(1)=\pi/2$. Put $I_\zeta=\int_0^1\sin\zeta(x)\,dx$,
$L=B/I_\zeta$, and fix $C>5+3/I_\zeta$. The boundary has a
straight part $T=B$, $|Z|\le5$, and two caps exchanged by
$Z\mapsto-Z$. In the meridian metric $q=dT^2+H^2dZ^2$ specified
below, the right cap starts at $(B,5)$ and satisfies, in
arclength $v\in[0,L]$,
\begin{equation}\label{caps:meridian}
 \vartheta=\zeta(v/L),\qquad
 T'=-\sin\vartheta,\qquad Z'=H^{-1}\cos\vartheta.
\end{equation}
It ends at $T=0$. The construction will have $H\ge0.9$, so
$|Z|\le C$. Near the pole $T$ is smooth and odd as a function
of the distance from the pole with derivative one, and $Z$ is
smooth and even. This follows from the terminal affine angle
and $H=H_0$ there. Rotation about the axis therefore gives a
smooth sphere $O$.

\paragraph{Deforming away from the axis.}
For $0\le T\le 2$, $|Z|\le C$, put $Q=1+30C^2$ and
\[
 V(T)=
 \begin{cases}
 0,&T\le1,\\
 \exp(4-4/(T-1)),&1<T\le2.
 \end{cases}
\]
Use the metric
\begin{equation}\label{caps:metric}
 \begin{gathered}
 g=q+F^2g_{S^k},\qquad
 H=H_0+\tau^2 V,\qquad F=F_0(1)f,\\
 f=f_0-\varepsilon V(Q+Z^2).
 \end{gathered}
\end{equation}
First take $\varepsilon>0$ small independently of $r,w$ so
that $f,f_T$ have fixed positive lower bounds on $1\le T\le2$.
For $T\le1$ the original positive sectional curvature is unchanged.
For $1<T\le2$ one has
\[
 V\le V',\quad V''>0,\quad (V')^2\le2VV'',\quad V'(2)=4.
\]
In the basis $\partial_T,\partial_Z$ the matrix of $-\Hess_q f$ is
\[
 \begin{pmatrix}
  -f_0''+\varepsilon V''(Q+Z^2)&2\varepsilon Z(V'-(H'/H)V)\\
  2\varepsilon Z(V'-(H'/H)V)&2\varepsilon V-HH'f_T
 \end{pmatrix}.
\]
Choose $u>0$ so small that $V',V''<1/4$ on $[1,1+u]$.
There $H'<0$, $|H'/H|\le1$ and $K_q=-H''/H>0$ for small $r$.
On $(1,1+u]$ the diagonal entries are positive and the determinant
is at least $\varepsilon^2 VV''(2(Q+Z^2)-32C^2)>0$.
On $[1+u,2]$ the ordinary Hessian of $V(Q+Z^2)$ has positive
first diagonal entry and determinant at least $2VV''(Q-3Z^2)$.
Hence $-D^2f\ge c\varepsilon\,\mathrm{Id}$ for a fixed $c>0$.
The first derivatives of $f$ are uniformly bounded, and changing to
the covariant Hessian costs $O(\tau^2)$, as does $|K_q|$. We now
take $r$ sufficiently small relative to $\varepsilon$.

In particular the horizontal Ricci block $K_q q-k f^{-1}\Hess_q f$
is positive definite, and all sectional curvatures of planes
spanned by a horizontal and an orbit direction are positive.
For $m=3$ the orbit two-plane also occurs. Its curvature is
$(1-|\nabla_q F|^2)/F^2$, which is positive in the modified
region because $|\nabla_q F|\le C'F_0(1)=O(w)$ there. This is
the extra curvature check in dimension five. The mixed Ricci
components vanish, giving $\Ric_g>0$ in both dimensions.

\paragraph{Convexity.}
On the straight part and right cap the principal curvatures
in the meridian and orbit directions are respectively
\[
 \vartheta'+(H'/H)\cos\vartheta,\qquad
 f^{-1}\big(f_T\cos\vartheta+H^{-1}f_Z\sin\vartheta\big),
\]
where $\vartheta'=d\vartheta/dv$ and $H'=dH/dT$.
On the straight part $\vartheta=\vartheta'=0$.
Since $H'/\tau^2=V'-\sin(\tau T)/\tau$, one has $H'>0$ on
a fixed neighborhood of $2$ containing $B$ when $r$ is small.
On the remaining cap $v/L$ stays away from zero, so
$\vartheta'$ is bounded below by a positive constant and
$H'/H=O(\tau^2)$. Also $\cos\vartheta$ is bounded below by a
positive constant wherever $T\ge1$ on the cap. Thus
$|f_Z|\le2\varepsilon C$ gives positivity of the orbit entry
by taking $\varepsilon$ sufficiently small at the outset.
For $T<1$ this entry equals $(F_0'/F_0)\cos\vartheta$ with
positive pole limit $\zeta'(1)/L$. Reflection handles the other
cap. The Gauss equation gives positive sectional curvature on
$O$. Indeed its tangent space off the poles consists of one
meridian direction and the orbit directions, with diagonal
curvature operator in their adapted two-plane basis. At the poles
the ambient metric has positive sectional curvature.

\paragraph{Removing the holes.}
Remove the interiors of the two angular balls given by
\[
  \cos(\tau T)\cos(\tau(Z-Z_c))\ge\cos r,\qquad
  Z_c=\pm 2a,\qquad |\tau(Z-Z_c)|\le r .
\]
Let $J$ be the union of their boundaries. Both balls are in
$T\le a<1$ and their meridian radii are $a$ in the original
metric. The resulting body $P_0$ satisfies
\begin{equation}\label{caps:body}
 d_{P_0}(J,O)=B-a,\qquad \sup_{x\in P_0}d_{P_0}(x,O)\le B.
\end{equation}
Indeed a curve from a center to the straight part costs at least
$B$ by variation of $T$, and one ending on a cap costs at least
$0.9(5-2a)>B$ by variation of $Z$. Prepend a radial segment of
length $a$ to any curve from $J$ to $O$. Equality is attained
by the vertical exit at $Z=Z_c$, starting at height $a$.
Increasing $T$ at fixed longitude and orbit coordinate cannot
enter a removed ball, by its defining inequality. This gives
the second bound and gives an exit of length $B-T$ at every
point of $J$.

Write $\xi$ for the orbit variable. The involution
$(T,Z,\xi)\mapsto(T,-Z,A\xi)$ uses a reflection of $S^1$ for
$m=2$ and the antipodal map of $S^2$ for $m=3$. It preserves
orientation and exchanges the two holes. On $O$ it has precisely
two fixed points in the first case and none in the second.

\subsection{A comparison path through the angular neck}
We record the parameters from \cite[Appendix A]{WY} that enter
the distance comparison. Each hole has a boundary of the form
\[
 g_{\rm ang}=A_{\rm ang}(\phi)^2d\phi^2+
                  w^2\cos^2\phi\,g_{S^k},\qquad |\phi|\le\pi/2 .
\]
The latitude $\nu$ on the meridional round semicircle defining
the hole is measured from its equator, with the same sign as
$\phi$. Elementary spherical geometry gives
\begin{equation}\label{caps:lat}
 A_{\rm ang}(\phi)d\phi=\cos r\,d\nu,\qquad
 T(\nu)=\cot r\,\arcsin(\sin r\cos\nu),\qquad T(0)=a.
\end{equation}
In fact the semicircle before scaling has radius $\sin r$ and
vertical component $\sin r\cos\nu$. With normal out of the
removed ball the principal curvatures belong to $(0,1]$
by \cite[Lemmas A.3--A.4]{WY}.

Choose $\rho<r/\pi$ positive and sufficiently small, as specified
below, then choose $w$ sufficiently small with $w^{m-1}<\rho^m$.
In the notation of \cite[Lemmas A.5--A.8]{WY} put
\[
 U_*=\max_\phi A_{\rm ang}(\phi)/w,\qquad
 e(\phi)=\frac{A_{\rm ang}(\phi)/w-1}{U_*-1},\qquad
 f_U=1+(U-1)e,\qquad
 \alpha_0=\frac{\log U_*}{\log(\rho/w)} .
\]
One has $1<\alpha_0<m$ and $f_U>0$ for $1\le U\le U_*$.
Choose first $\epsilon_0>0$ and then $\sigma>0$ sufficiently small
as in \cite[(A.35)]{WY}. For
$\alpha=(1+\sigma)\alpha_0/(1-\epsilon_0)<m$ set
\[
 v(U)=\rho U^{-1/\alpha},\qquad
 S=\frac{w}{v(U_*)}
     =(w/\rho)^{(\sigma+\epsilon_0)/(1+\sigma)}.
\]
Here $S<1$ can be taken arbitrarily close to one.

For clarity, the neck variable $t\in[t_0,t_1]$ is defined by
$U(t_0)=1$, $U(t_1)=U_*$ and
\[
 \begin{gathered}
 (\log U)'=\alpha\beta\Xi,\qquad
 \Xi(t)=\frac{L_0}{t(\log t)^2}\chi((t-t_0)/t_0),
 \quad L_0=\log(2t_0),\\
 I_0=\int_{t_0}^\infty\Xi(t)\,dt,\qquad
 \beta=(1-\epsilon_0)\log(\rho/w)/I_0 .
 \end{gathered}
\]
Here $\chi$ is the cutoff in \cite[(A.36)]{WY}, between zero
and one and equal to one from one onwards. By
\cite[(A.38)--(A.41)]{WY},
$1\le I_0\le L_0/\log t_0$ and
$\log t_1=(1+\sigma)L_0/(\sigma I_0)$. Thus, with the other
data fixed and $t_0\to\infty$, $t_1/t_0\to\infty$.
Writing $\kappa=S/t_1$, $d_0=\kappa t_0$, $s=\kappa t-d_0$
and $\ell=S-d_0$, one obtains the Ricci-positive metric
\[
 ds^2+(s+d_0)^2v(U)^2\big(f_U(\phi)^2d\phi^2+
                                \cos^2\phi\,g_{S^k}\big)
 \qquad (0\le s\le\ell).
\]
The entrance is round of radius $\rho d_0$ with outward principal
curvatures $-1/d_0$. The exit metric is $g_{\rm ang}$ with outward
principal curvatures greater than one. Indeed the estimates
\cite[(A.44)--(A.48)]{WY} hold for all sufficiently large $t_0$
at fixed small $\sigma$. Indeed $t_1>2t_0$ for large $t_0$, so
\[
 t_1\Xi(t_1)=\frac{L_0}{(\log t_1)^2}
       =\frac{\sigma^2 I_0^2}{(1+\sigma)^2L_0}
        \longrightarrow0\qquad(t_0\to\infty).
\]
At this stage $S<1$ is fixed and $\beta$ is bounded because
$I_0\ge1$. Thus the exit lower bound
$S^{-1}(1-O(\beta t_1\Xi(t_1)))$ tends to $S^{-1}>1$.
This allows $d_0$ to tend to zero with $S$ held fixed.

\paragraph{A uniform angular margin.}
Let $\eta>0$, $h=\cos r/S$ and
$\Theta=(1+\eta)(\rho+h)\pi/2$. For $0\le\nu\le\pi/2$ put
\[
 J_0(\nu)=\ell\{1-\cos(h\nu)+\cot\Theta\sin(h\nu)\}+T(\nu)-a.
\]
In a neighborhood of $(\ell,S,\rho,\eta)=(1,1,0,0)$ we have
$\Theta<\pi/2$, $\ell>a$ and $J_0\ge0$. To see this, at the
limiting values $h=\cos r$ and $\sin(hx)/\sin x$ is increasing
for $0<x\le\pi/2$, since $x\cot x$ decreases. Hence
\[
 1-\cos(h\nu)+\cot(h\pi/2)\sin(h\nu)
   =1-\frac{\sin(h(\pi/2-\nu))}{\sin(h\pi/2)}
   \ge1-\cos\nu .
\]
To compare with the height in \eqref{caps:lat}, put
\[
 G(z)=1-a+\cot r\arcsin(\sin r\,z)-z,\qquad
 G'(z)=\frac{\cos r}{\sqrt{1-\sin^2r\,z^2}}-1.
\]
Since $G(1)=0$ and $G'<0$ on $[0,1)$, substituting
$z=\cos\nu$ gives strict positivity for $\nu>0$.
Moreover $J_0(0)=0$ identically and the limiting derivative at zero
is $h\cot(h\pi/2)>0$. The continuously extended quotient
$J_0(\nu)/\nu$ has a positive minimum at the limiting parameters.
This proves the assertion. We may therefore choose $\eta$ small,
then $\rho$ small with the additional restriction $\rho<\delta_*R_*$,
then $w$, then $S$ close to one and finally $d_0$ close to zero.

\paragraph{A straight segment in a sector.}
The meridian coefficient $q_1=v(U)f_U$ has its maximum in $U$
at an endpoint. Indeed the sign of $\partial_Uq_1$ is the sign
of $(\alpha-1)eU-(1-e)$, which is negative for $e\le0$ and
increasing in $U$ for $e>0$. Consequently
\[
 q_1\le\max\{\rho,A_{\rm ang}/S\}\le D(\phi):=\rho+A_{\rm ang}(\phi)/S .
\]
For $s\ge d_0/\eta$ we have $(s+d_0)q_1\le s(1+\eta)D$.
On the remaining interval $t/t_0\le1+1/\eta$ and
$\int_{t_0}^t\Xi=O_\eta(1/\log t_0)$. The differential equation
therefore gives $U\to1$ uniformly, hence $q_1\le2\rho$ there
for large $t_0$. Combining these bounds gives
\[
 (s+d_0)q_1\le s(1+\eta)D+2\rho d_0 .
\]
Use Euclidean polar coordinates $(s,\psi)$ with
$\psi=(1+\eta)\int_0^\phi D(y)\,dy$. By \eqref{caps:lat},
$h|\nu|\le|\psi|\le\Theta$. By the triangle inequality a
meridian path has length at most its Euclidean length in
this sector plus $2\rho d_0$ times the variation of $\phi$.

By symmetry take $\psi\ge0$. From $s>0$ write
$X=s\sin\psi$, $Y=s\cos\psi$ and increase $Y$ at fixed $X$
until the radius is $\ell$. The polar angle decreases, so the
path stays in the sector and the variation of $\phi$ is at most
$\pi/2$. Denote the terminal angles by $\psi_e,\nu_e$. The
Euclidean length plus the length of the vertical exit from this
terminal point in the body is
$\ell\cos\psi_e-Y+B-T(\nu_e)$. Subtracting it from $\ell+B-a$
gives
\[
 \ell(1-\cos\psi_e)+Y+T(\nu_e)-a\ge J_0(\nu_e)\ge0
\]
since $Y\ge X\cot\Theta=\ell\sin\psi_e\cot\Theta$ and
$1-\cos u+\sin u\cot\Theta$ increases on $[0,\Theta]$.
The error in length is at most $\pi\rho d_0$. At $s=0$ reach the
equator of the entrance sphere at cost at most $\pi\rho d_0/2$,
then use the equatorial radial segment.

\begin{proof}[Completion of the proof of Proposition~\ref{caps:piece}]
Attach a neck at each hole. Every crossing traverses at least one
neck and, after the last visit to $J$, pays at least $B-a$ in
the body. The equatorial path realizes $\ell+B-a$. Since $\ell>a$,
\eqref{caps:body} and the sector estimate give $E\le\pi\rho d_0$.
The involution exchanges the necks by
$(s,\phi,\xi)\mapsto(s,-\phi,A\xi)$ in the corresponding coordinates.

Apply \cite[Lemma 4.3 and Theorem 3.3]{WY} to the positively
curved outer sphere, with initial curvature tolerance smaller
than its least principal curvature. This adds an equivariant
Ricci-positive cylinder with round strictly convex terminal sphere.
In the arclength form $ds^2+g_s$ of \cite[(3.10)]{WY} the cylinder
adds exactly its length to the distance from each old point to
the outgoing boundary. Every point of the cylinder can reach
the new boundary within that length. Thus $E$ does not increase.
The round involution has two fixed points for $m=2$ and none
for $m=3$. Its orthogonal model therefore has a $+1$ eigenspace of
dimension one and zero, respectively, as required.

Multiply lengths by $R_*/(\rho d_0)$. The incoming principal
curvatures become $-\rho/R_*>-\delta_*$ and $E\le\pi R_*$.
All sums of outward second fundamental forms at the interfaces
are positive definite by the strict exit and entrance bounds.
Smooth equivariantly by \cite[Lemma 3.2]{WY} in disjoint collars,
leaving the exterior boundaries unchanged. Since this scaled
piece is now fixed and compact, choose the multiplicative error so
small that all intrinsic distances change by less than $1/2$.
Then $E$ increases by less than one.
\end{proof}

\subsection{Mapping tori, long cylinders and rays}

\begin{proof}[Proof of Theorem~\ref{thm:caps}]
First let $n=m+2$ with $m=2$ or $3$. We explain the construction
of a single mapping torus with prescribed incoming circle and
sphere radii $\ell_j,R_j$ and tolerance $\delta_j>0$.
Use Proposition~\ref{caps:piece} with $R_*=R_j$ and
$\delta_*=\delta_j$. Denote its metric by $h$ and its involution
by $\sigma$. As in \cite[Lemmas 5.1--5.2]{WY}, solve
\[
 \Delta_h u=0,\quad u|_I=0,\quad u|_O=1,\qquad
 \Delta_h v=-1,\quad v|_{\partial P}=0.
\]
Uniqueness gives invariance. For small $\lambda>0$ put
$f=1+\lambda u+\lambda^2 v$. The metric $h+f^2dt^2$ has
Ricci entry $\lambda^2/f$ in the unit axial direction, positive
horizontal block $\Ric_h-f^{-1}\Hess_h f$ by compactness,
and zero mixed entries. The axial principal curvature
$\partial_\nu\log f$ is positive on $O$ by the Hopf lemma for
$u$ and smallness of $\lambda$. On $I$ it can be made greater
than $-\delta_j$.

Divide by $(t,x)\mapsto(t+\pi\ell_j,\sigma x)$ to obtain $W_j$.
The incoming boundary is the product of the prescribed round
factors because the first return time to one component is
$2\pi\ell_j$. The outgoing boundary has axial radius
$\ell_*=(1+\lambda)\ell_j/2$, sphere radius $R'_j$ given by
the block, and the holonomy of Proposition~\ref{caps:piece}.
Its axial and sphere directions are orthogonal for the second
fundamental form. Distances to either boundary set agree with
distances in the base block. Projection of a lifted curve to $P$
decreases length, and constant-$t$ lifts give the reverse bound.
Thus $E(W_j)<\pi R_j+1$. Since $P$ is simply connected,
$\pi_1(W_j)=\Z$. The outgoing circle in the product parametrization
of \cite[Lemma 5.2]{WY} gives its generator. The incoming circle
represents twice that generator by its return time.

\paragraph{Lengths and the order of choices.}
Start with the positively Ricci curved cap $D^2\times S^m$
of \cite[Lemma 7.2]{WY}, with strictly convex product boundary.
Choose $\delta_0$ smaller than its least principal curvature.
Once $W_j$ is fixed, set $\Lambda\ge\max\{2,40R'_j/\ell_*\}$.
The cylinder $C_j$ of \cite[Proposition 6.3 and Lemma 6.4]{WY}
has the form
\[
 ds^2+g_{j,s/S_j},\qquad
 0\le s\le S_j=\frac{\Lambda^2-1}{2p_0},\qquad
 g_{j,u}\ \text{on }N=S^1\times S^m .
\]
For sufficiently small $p_0>0$ it has positive Ricci curvature,
matches $W_j$ with strictly positive sum of outward second
fundamental forms, and ends in a strictly convex product with
$(\ell_{j+1},R_{j+1})=(\Lambda\ell_*,R'_j)$. At fixed $u$
the slice profiles of \cite[(6.13)--(6.15)]{WY} are independent
of $p_0$ since $p_0 S_j$ is fixed. Choose a metric $H_j$ dominating
all these slice metrics with $D_j=\diam(N,H_j)$. We can decrease
$p_0$ until
\begin{equation}\label{caps:length}
 L_j:=S_j/2\ge\max\{1,(j+1)D_j^2,\pi R_{j+1}+j+4\}.
\end{equation}
Only after this choice do we take $\delta_{j+1}$ smaller than the
least terminal principal curvature. The estimate on $E(W_{j+1})$
is independent of how small this tolerance becomes.

Let $U_j$ be the middle half of $C_j$, kept unchanged. For $j\ge1$
let $V_j$ consist of the last quarter of $C_{j-1}$, $W_j$ and
the first quarter of $C_j$, with ends $A_j,B_j$ in that order.
Appending a cylinder of length $a_0$ at either end adds exactly
$a_0$ to the crossing width, since any crossing pays the axial
cost as well as a crossing inside the old block, and an axial
coordinate line realizes the added cost. The maximum distance
to the outgoing end increases by at most $a_0$. Smooth both seams
inside $V_j$ by \cite[Lemma 3.2]{WY}, changing intrinsic distances
by less than $1/2$ as before and increasing the metric tensor by
at most a factor of two. Treat the initial compact part likewise.
In the resulting metric, writing $w_j=d_{V_j}(A_j,B_j)$, we have
\begin{equation}\label{caps:w}
       \sup_{x\in V_j}d_{V_j}(x,B_j)\le w_j+\pi R_j+2.
\end{equation}

\paragraph{Completeness and fundamental group.}
Prefixes ending at cylinder midpoints are compact and exhaust the
union, with connected complements. Every path to a distant tail
crosses all intervening $U_j$ and pays at least their total length.
Thus bounded balls lie in compact prefixes, proving completeness.
The cap kills the first incoming circle. By van Kampen the prefix
through the midpoint of $C_j$ has group
\[
 \langle a_0,\ldots,a_j\mid a_0^2=1,\ a_i=a_{i+1}^2\
 (0\le i<j)\rangle\cong\Z/2^{j+1}\Z .
\]
Inclusion sends $[l]$ to $[2l]$. Loops and homotopies have compact
image, so the group of the union is the direct limit $\pru$.

\paragraph{Normalized distances and exhaustion.}
Let $F_j$ be the exit of $U_j$. Any point of $U_j$ can reach
any prescribed point of $F_j$ at cost at most
$\sqrt{L_j^2+D_j^2}\le L_j+\epsilon_j$, where
$\epsilon_j=D_j^2/(2L_j)\le1/(2(j+1))$ by \eqref{caps:length}.
Indeed, traverse an $H_j$-minimizer at constant speed while
moving at constant axial speed. If $u$ precedes $U_j$ and $y$
lies beyond it, then
\[
  0\le d(u,y)-d(u,B_j)-L_j-d(F_j,y)\le\epsilon_j.
\]
Every path contains a full crossing, and the diagonal path
joins the endpoints realizing the two boundary distances.
Subtracting for $u=p,x$ shows that $d(p,y)-d(x,y)$ differs
from $d(p,B_j)-d(x,B_j)$ by at most $\epsilon_j$. On each
compact set of $x$ this holds for all large $j$ and every $y$
beyond $U_j$. The Cauchy criterion gives local uniform convergence.
Taking $y$ on any ray from $p$, or taking the supremum over
$y\in S_t(p)$ as $t\to\infty$, identifies the three functions.

Now take $p$ before $U_{j-1}$ and $x\in V_j\cup U_j$. We have
$d(p,B_j)\ge L_{j-1}+w_j$, since the last visit to $A_j$ before
the first arrival at $B_j$ starts a crossing of $V_j$ after a
full crossing of $U_{j-1}$. From $x$ use \eqref{caps:w} if
needed and then the diagonal path to an exit nearest to $y$.
For every $y$ beyond $U_j$ this gives
\[
 d(p,y)-d(x,y)\ge L_{j-1}-\pi R_j-2-\epsilon_j\ge j+\tfrac12 .
\]
The regions $V_j\cup U_j$ cover a tail, proving \eqref{caps:exhaust}.

\paragraph{Volume along a subsequence.}
Following the choice of long cylinders in
\cite[Theorem 8.1(iii)]{WY}, we impose one more lower bound
on $S_j$. Take a
center in the cap and a lift of it. The volume of the prefix
ending at the midpoint of $C_j$ is bounded by $A'_j+B'_j S_j$
for constants fixed before decreasing $p_0$. This follows from
the fixed preceding pieces, the uniform factor of two in the
smoothing, and the slice profiles on $C_j$. The component over
this prefix containing the lifted center has degree $2^{j+1}$
by the injective group maps above. The ball about the lifted center
of radius $r_j=S_j/4$ lies in that component, because reaching
the midpoint requires traversing the unchanged second quarter
of $C_j$. Choose $S_j$ so large that $r_j\ge j+2$ and
\[
  V_M(r_j)\le V_{\widetilde M}(r_j)
     \le 2^{j+1}(A'_j+B'_j S_j)\le r_j^{1+1/(j+1)} .
\]
The linear lower volume bound on both spaces proves the asserted
lower logarithmic orders.

\paragraph{All higher dimensions.}
For $n\ge6$ take the product of the four-dimensional example
with a unit round $S^{n-4}$. The sphere is compact, simply connected
and has positive Ricci curvature. This preserves the group, the
single end and positive Ricci curvature. For points at distance
$d_0>0$ in the first factor the product distance differs from
$d_0$ by at most $\pi^2/(2d_0)$. As the target escapes, this
error tends to zero locally uniformly in the starting point.
Thus the limiting exhaustion pulls back to the product, where
it is still an exhaustion by compactness of the sphere. The
volume upper bounds along the chosen sequence change by at most
the sphere volume factor on both spaces.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{b:independent}]
The underlying space of Theorem~\ref{thm:xue} is contractible,
and a level set of each of its Busemann functions contains the
noncompact axis. The manifold of Theorem~\ref{thm:caps} has
infinitely generated fundamental group and satisfies even
\eqref{caps:exhaust}. Both metrics have positive Ricci curvature.
\end{proof}

Thus the lower bound $n\ge4$ for the implication from properness
to finite generation is sharp for counterexamples. In dimensions
at most three the group is finitely generated without any
properness assumption. The examples of Parts II and III have
different volume conclusions. In particular the choice of large
$S_j$ in Part III gives small volumes on a sequence of radii.
More precisely, for $Z=M$ and $Z=\widetilde M$ we have
\[
 \liminf_{R\to\infty}\frac{V_Z(R)}{R^2}=0,\qquad
 \limsup_{R\to\infty}\frac{V_Z(R)}{R^2}=\infty .
\]
The first assertion follows from the common sequence $r_j$ above,
also after taking the compact product. A finite upper limit would
give finite generation by Theorem~\ref{fg} on the base or by
Theorem~\ref{quadraticcover} for the cover.

\topic{IV}{Virtual abelianness and parallel periods}
\section{The quadratic upper bound and escape of loops}\label{sec:escape}
We first prove Theorem~\ref{groups} using Part~I and the
structure of actions at infinity. Write $V(R)=V_M(R)$ and let
$X$ be the universal Riemannian cover. Let $o\in X$ project
to $p$. For a deck transformation $g$, write $l_g=d_X(o,go)$.
A minimizing segment $[o,go]$ projects to a shortest based loop
representing $g$. For an infinite group its escape rate is
\[
 E(M,p)=\limsup_{l_g\to\infty}\frac{1}{l_g}
       \max_{z\in[o,go]}d_M(p,\pi z).
\]
We allow all choices of minimizing segments. Zero escape in this
sense suffices for Pan's theorem \cite[Theorem A]{PanE}.

\begin{prop}\label{escapezero}
Suppose $\Ric_M\ge0$, $V(R)=O(R^2)$ and some asymptotic cone
contains a regular point of dimension at least two. Then
$E(M,p)=0$ if the group is infinite. In particular $\pi_1(M)$
is virtually abelian.
\end{prop}

The hypothesis on a single cone gives an integrable estimate
over \emph{all} large heat times. This is important because the
radii determined by the escaping loops need not be the radii
defining the chosen cone.

\begin{proof}
With pole $p$ use $\mathcal N$ and $\mathcal L$ from
Section~\ref{heat}. Along the sequence $R_i$ defining the
given cone, \eqref{patchglobal} and $V(R_i)\le CR_i^2$ give
$\mathcal L(R_i)\le C$. Monotonicity therefore yields
\begin{equation}\label{totalneg}
             \int_1^\infty t\mathcal N(t)\,dt<\infty .
\end{equation}
This estimate controls the negative part over the entire time
tail. When all blow-downs have dimension two, Chen and Ma
\cite[Lemma 6.5]{CM} also control the full Hessian relative
to a rank-two projection on fixed rescaled time intervals.

\paragraph{A uniform estimate on the cover.}
For $t>0$ put
\[
 H_t(z)=-\log\!\big(V(\sqrt t)\,p_t(p,\pi z)\big),\qquad
 f_t=|(\Hess_X H_t)_-| .
\]
The map $\pi$ is a local isometry. By \eqref{countest}, the
multiplicity of $\pi$ on $B_{4R}^X(o)$ is at most
\[
 N_o(8R)\le \frac{V_X(9R)}{V(R)}
             \le 9^n\frac{V_X(R)}{V(R)} .
\]
For $0<\tau<1/4$ fixed and $\tau R^2\le t\le2\tau R^2$,
\eqref{gauss} gives $p_t(p,x)\ge c_\tau/V(R)$ on $B_{4R}^M(p)$.
Consequently
\begin{equation}\label{liftneg}
   \frac{1}{V_X(R)}\int_{B_{4R}^X(o)} f_t^2\,d\vol_X
        \le \frac{C}{V(R)}
           \int_{B_{4R}^M(p)} |(\Hess h_t)_-|^2\,d\vol_M
        \le C_\tau\mathcal N(t).
\end{equation}
Here $h_t=-\log p_t(p,\cdot)$, so the constant in $H_t$
has no effect on the Hessian.

\paragraph{Stability of an interior portion of the segment.}
Suppose there are minimizing segments $c_j$ from $o$ to $g_j o$ of
length $R_j\to\infty$ with maximal projected distance at least
$\delta R_j$, for some $\delta>0$. In this paragraph divide
distances by $R_j$ and parametrize on $[0,1]$. Pass to a pointed
limit upstairs and a limiting unit segment $c$. The functions
$u_j=d_M(p,\pi(\cdot))/R_j$ are $1$-Lipschitz and converge locally
uniformly along a subsequence to $u$. Along $c$ the endpoint
values are zero and the maximum is at least $\delta$.

For any $0<a<\delta/4$ the subsegment between $c(a)$ and
$c(1-a)$ is the unique minimizer between these points.
Indeed an alternative minimizer could be joined to the two
original tails to produce another unit minimizer with a common
initial segment. This contradicts nonbranching of Ricci limits
\cite[Theorem 1.3]{Deng}. It follows that for every sufficiently
small fixed $\epsilon>0$, for all large $j$, every minimizer
joining the $\epsilon$-balls about $c_j(a)$ and $c_j(1-a)$
reaches $u_j\ge\delta/2$. Otherwise take radii tending to zero
and a diagonal limit of offending segments. The endpoints
themselves have $u_j\le a+\epsilon$.

\paragraph{The cost of escape.}
In the original metric write $R=R_j$ and let $E,F$ be the
two balls of radius $\epsilon R$ just obtained. The Gaussian
bounds give
\[
       c\,\frac{d_M(p,\pi z)^2}{t}-C
     \le H_t(z)\le C+C\,\frac{d_M(p,\pi z)^2}{t}.
\]
First choose $a$ small in terms of $\delta,n$, then
$\epsilon\le a$ small enough for the preceding paragraph.
Finally choose $\tau>0$ so small that
\[
          \frac{c\delta^2}{8\tau}-C
                   \ge 1+C+\frac{C(a+\epsilon)^2}{\tau}.
\]
For all $t\in[\tau R^2,2\tau R^2]$, on every minimizing segment
$\sigma$ from $E$ to $F$ the value of $H_t$ somewhere exceeds
both endpoint values by at least one. Its length is at most
$2R$. Since $(H_t\circ\sigma)''\ge-f_t\circ\sigma$ in arclength,
comparison with the linear interpolant gives
\begin{equation}\label{segmentcost}
                      \int_\sigma f_t\ge 1/(2R).
\end{equation}
Indeed the nonnegative Dirichlet Green kernel of $-d^2/ds^2$
on the segment is at most its length.

Integrate \eqref{segmentcost} over $E\times F$. For nonnegative
$f$, the segment inequality here reads
\[
 \int_{E\times F}\int_{[x,y]}f
       \,d\vol_X(x)\,d\vol_X(y)
 \le C(n)R(\vol_X E+\vol_X F)
             \int_{B_{4R}^X(o)} f\,d\vol_X .
\]
For the second half of each segment, integrate in polar
coordinates at $x$ and compare the Jacobian at length $l$
to the Jacobian at $s\in[l/2,l]$ by the factor $2^{n-1}$.
Interchanging $l$ and $s$ costs at most $2R$. Reverse the
endpoints for the first half. The cut-locus pairs have measure
zero. By comparison both balls have volume at least
$c_\epsilon V_X(R)$. Thus the integral of $f_t$ on $B_{4R}^X(o)$
is at least $c_\epsilon V_X(R)/R^2$. Cauchy--Schwarz, volume
doubling and \eqref{liftneg} give
\[
 \mathcal N(t)\ge c_{\epsilon,\tau} R^{-4},\qquad
 \int_{\tau R^2}^{2\tau R^2}t\mathcal N(t)\,dt
                   \ge c'_{\epsilon,\tau}>0 .
\]
This contradicts the vanishing of the tail in \eqref{totalneg}.
We have proved zero escape, and Pan's theorem gives the last
claim.
\end{proof}

\section{Sublinear diameter and virtual abelianness}\label{sec:thin}
It remains to study the case where the preceding heat estimate
does not detect two independent directions. We first treat a
torsion-free nilpotent fundamental group. The key point is a strict
gain in the radial curvature inequality underlying
\cite[Lemma 4.6]{NPZ12}. We derive the inequality at the
particular scales selected below. Even a gain depending on
dimension suffices.

\begin{prop}\label{nilthin}
Suppose $\Ric_M\ge0$, $\diam_M S_R(p)=o(R)$ and
\[
 \liminf_{R\to\infty}\frac{\log V_M(R)}{\log R}<2+\frac1{n+1}.
\]
If $\Gamma=\pi_1(M,p)$ is finitely generated, torsion-free and
nilpotent, then it is abelian.
\end{prop}
\begin{proof}
Write $X=\widetilde M$, let $o$ lie above $p$, and put
$l_g=d_X(o,go)$. Suppose that $\Gamma$ is nonabelian.

\paragraph{A coordinate on a two-step quotient.}
Embed $\Gamma$ as a lattice in its simply connected nilpotent
Malcev completion \cite{Seg}. Quotient its Lie algebra by
the third lower central term. The quotient is nonabelian,
since equality of the second and third terms forces the
second term to vanish by nilpotence. The lattice logarithms
span the Lie algebra over $\R$. Choose a linear functional
on the quotient nonzero on a bracket of two such logarithms.
Composing with the projected logarithm gives $w:\Gamma\to\R$.
For $[g,h]=ghg^{-1}h^{-1}$, the two-step
Baker--Campbell--Hausdorff formula gives
\begin{align}
 w(g^m)&=m w(g),&
 w([g^m,h^a])&=ma\,w([g,h]),\nonumber\\
 w(gh)&=w(g)+w(h)+\tfrac12 w([g,h]).\label{two-step}
\end{align}
Define $W(R)=\max_{l_g\le R}|w(g)|$. For a pair with
$w([g,h])\ne0$, the displacement of $[g^m,h^m]$ is at most
$2m(l_g+l_h)$. Thus $W(R)\ge cR^2$ for all large $R$.

Put $N=n+2$, $\eta=1/(2(N-1))$ and $V(R)=V_M(R)$.
Choose $0<\delta<\eta$ so that the lower logarithmic order is
strictly less than $2+2\delta$. Since $W(R)\ge cR^2$, the ratio
\[
                 \frac{W(R)}{R^{1-\delta}\sqrt{V(R)}}
\]
is unbounded along a sequence. Choose $R_i\to\infty$ at which
it attains its maximum on $[1,R_i]$. Such radii exist because
$W$ uses finite closed displacement balls and the denominator
is increasing. Hence
\begin{equation}\label{record}
 \frac{W(sR_i)}{W(R_i)}
   \le s^{1-\delta}\sqrt{\frac{V(sR_i)}{V(R_i)}}
                        \qquad(1/R_i\le s\le1).
\end{equation}
Choose $g_i$ with $l_{g_i}\le R_i$ and $w(g_i)=W(R_i)$,
inverting if necessary. Squaring gives $l_{g_i}>R_i/2$.

\paragraph{The equivariant limit.}
Normalize volume by $V_X(R_i)$. After passing to a subsequence,
the pointed spaces $(X,R_i^{-1}d_X,o,\Gamma)$ converge in the
equivariant measured sense to $(Y,y,G)$, with $g_i\to g\in G$
and $gy\ne y$. Volume comparison and a further subsequence give
\[
          V(sR_i)/V(R_i)\longrightarrow v(s)>0
\]
locally uniformly on $(0,\infty)$. Indeed for $a\le b$ the
ratio of the values at $b$ and $a$ is between $1$ and $(b/a)^n$.
The quotient $Y/G$ is an endpoint-based ray by sublinear diameter
and convergence of quotients.

Here are the structure results being used. By
\cite[Proposition 2.27 and Theorem 2.28]{NPZ12}, which use
Pan's orbit theorem \cite{PanDim}, the escape rate is less than
$1/2$, the orbit $Gy$ is connected and simply connected, and
every compact subgroup of $G$ fixes $y$. The closed limit
group is a Lie group as in \cite[Section 2]{NPZ12}, and remains
nilpotent by passage of the iterated commutator identity.
The stabilizer $K$ at $y$ is compact and normal, since every
conjugate of $K$ fixes $y$. In particular it fixes every point
of $Gy$. As in \cite[Section 5]{NPZ12}, divide by $K$, writing
\[
          \bar Y=Y/K,\qquad \bar y=Ky,\qquad H=G/K.
\]
The quotient with pushforward measure is an $\mathrm{RCD}(0,N)$
space \cite{GKMS}. The group $H$ identifies with the orbit,
acts faithfully by measure-preserving isometries and has closed
image by properness of the orbit map at $\bar y$.
Orbit distances have not changed. Its dimension $k$ is positive
and at most $n$, since the topological dimension of the orbit
is bounded by the Hausdorff dimension of $Y$. In particular
$N>k+1$.

Apply \cite[Theorem 3.1]{NPZ12} to the connected simply connected
nilpotent group $H$. The space $\bar Y$ identifies equivariantly
and homeomorphically with $[0,\infty)\times H$, with
$\bar y=(0,e)$ and $H$ acting by left translations.
The radial coordinate is distance to the orbit. The metric on
the interior and the measure are given by
\[
              dr^2+h_r,\qquad \rho(r)\,dr\,dh ,
\]
where $dh$ is Haar measure, $h_r$ is a continuous locally
$W^{1,2}$ family of left-invariant metrics, and
$\rho^{1/(N-1)}$ is positive and concave on $(0,\infty)$.
It is nondecreasing by positivity on the entire half-line.

\paragraph{Volume near the orbit.}
For $0<s\le1/2$ we claim
\begin{equation}\label{orbitdensity}
                           v(s)\le Cs\rho(s).
\end{equation}
Let $N_i=N_o(2R_i)$ in \eqref{countest}. Over $B_{sR_i}(p)$
take a measurable section of closest lifts to $o$, for instance
by lifting the unique minimizing segment off the null cut locus.
Its $N_i$ translates by elements of displacement at most $2R_i$
are disjoint, lie in $B_{3R_i}(o)$ and have distance at most
$sR_i$ from $\Gamma o$. Their normalized total volume is
\[
       \frac{N_i V(sR_i)}{V_X(R_i)}
                       \ge\frac{V(sR_i)}{V(R_i)} .
\]
All limit points of these sets lie in
$\overline B_3(y)\cap\{d(\cdot,Gy)\le s\}$ by convergence of
the orbits on bounded sets. Applying the upper bound for closed
sets to shrinking closed neighborhoods shows that this limit
set has mass at least $v(s)$. Its image in $\bar Y$ lies in
$[0,s]\times U$ for a fixed compact $U\subset H$, by compactness
of the image of $\overline B_3(y)$ and the product topology.
The pushforward mass of this box is at most $Cs\rho(s)$.

\paragraph{The finite-dimensional gain.}
Put $b=(\log\rho)'$ and fix a nonzero vector $Z$ in the Lie
algebra of $H$. We estimate its length directly.
The choice of scales in \eqref{record} is important here.
Theorem~2.29 of \cite{NPZ12} gives a one-parameter orbit of
large Hausdorff dimension on \emph{some} equivariant limit.
We have no such hypothesis on our limit. We use only
\cite[Theorem 3.1(3)--(4)]{NPZ12} and the radial computation
in the proof of Proposition~4.2 of that paper. We give the
calculation to specify its range of validity.

In a fixed left-invariant frame write $G_h(r)$ for the matrix
of $h_r$ on the interior. Put
\[
 S=\tfrac12G_h^{-1}G_h',\qquad
 P=\log\sqrt{\det G_h}-\log\rho .
\]
Thus $S$ is the shape operator of the slices. Normalize Haar measure by the fixed frame. Then
$d\bar m=e^{-P}d\vol$ for the quotient measure.
On every compact subinterval of $(0,\infty)$ the matrix $G_h$ is
uniformly positive definite and belongs to $W^{1,2}$. The
operator $S$ is self-adjoint with respect to $h_r$,
$S$ and $P'$ are locally square integrable, and
$P'=\tr S-b$. Also $b$ is locally of bounded variation by
concavity of $\rho^{1/(N-1)}$. The radial Ricci formula in
\cite[Proposition 4.2, proof]{NPZ12} gives
$-d(\tr S)-\tr(S^2)\,dr$ for the radial component of the
unweighted Ricci tensor in distributions. Adding the Hessian
of $P$ and the finite-dimensional term as in \cite[(4.8)]{NPZ12}
and canceling distributional derivatives gives
\begin{equation}\label{radialBV}
 -db\ge\left(\tr(S^2)+\frac{(b-\tr S)^2}{N-1-k}\right)dr .
\end{equation}
Set $u(r)=\log |Z|_{h_r}$ and $e=Z/|Z|_{h_r}$. Then $u$ is
locally absolutely continuous and $u'=h_r(Se,e)$ almost
everywhere. In an $h_r$-orthonormal basis beginning with $e$,
Cauchy--Schwarz on the remaining diagonal entries and the
density term gives
\[
 \tr(S^2)+\frac{(b-\tr S)^2}{N-1-k}
 \ge (u')^2+\frac{(b-u')^2}{N-2}.
\]
Concavity gives $0\le rb\le N-1$. Thus the right side is at
least $x^2/\sigma$, where $x=(-u')_+$ and
$\sigma=(N-2)/(N-1)$. By Young's inequality and \eqref{radialBV},
$2x\,dr\le-r\,db+\sigma\,dr/r$. Integrating by parts gives
\[
 2(u(a)-u(1))\le 2\int_a^1x\,dr
 \le N-1+\log\frac{\rho(1)}{\rho(a)}+\sigma\log(1/a).
\]
First integrate between continuity points of $b$, then use
continuity of $u$ and $\rho$ at the endpoints. Since
$1-\sigma=2\eta$, we obtain for every fixed $Z$, including zero,
\begin{equation}\label{gainZ}
             |Z|_{h_a}\le C_Z\frac{a^\eta}{\sqrt{a\rho(a)}} .
\end{equation}
The strict gain $\eta>\delta$ will contradict \eqref{record}.

\paragraph{Taking roots.}
Write the image of $g$ as $\exp Z$. Fix $0<s<1/4$ and set
$a=s/4$. By \eqref{orbitdensity}, doubling of $v$ and
\eqref{gainZ}, $|Z|_{h_a}\le C s^\eta/\sqrt{v(s)}$.
Go radially to height $a$, follow the one-parameter group
to $\exp(Z/m)$ and return radially. For
$m=1+\lceil 4|Z|_{h_a}/s\rceil$ this gives
\begin{equation}\label{root}
 d_{\bar Y}(\bar y,\exp(Z/m)\bar y)<s,\qquad
                   m\le Cs^{\eta-1}/\sqrt{v(s)} .
\end{equation}
The bound absorbs the integer rounding since $v(s)\le1$.

Lift this root to $G$ and approximate it by $a_i\in\Gamma$.
For the fixed $s,m$, eventually $l_{a_i}<sR_i$, and
$b_i=a_i^{-m}g_i$ has $l_{b_i}=o(R_i)$ since its limit lies
in $K$. For each fixed positive integer $l$, the displacements
of $b_i^l$ and $[a_i,b_i^l]$ are eventually at most $R_i$,
the latter by the bound $2sR_i+2l\,l_{b_i}$. Thus
\[
          |w(b_i)|+|w([a_i,b_i])|\le 2W(R_i)/l .
\]
Take $i\to\infty$ first and then $l\to\infty$.
Since $g_i=a_i^m b_i$, \eqref{two-step} gives
$m w(a_i)/W(R_i)\to1$. Equations \eqref{record} and \eqref{root}
now imply
\[
 c s^{1-\eta}\sqrt{v(s)}
   \le\frac1m\le\liminf_i\frac{W(sR_i)}{W(R_i)}
   \le s^{1-\delta}\sqrt{v(s)} .
\]
The constant $c>0$ is independent of $s$. Cancellation gives
$c\le s^{\eta-\delta}$ for every small $s$, a contradiction.
\end{proof}

\begin{cor}\label{thinextra}
Suppose $\Ric_M\ge0$, $\diam_M S_R(p)=o(R)$ and
\[
           \liminf_{R\to\infty}\frac{\log V_M(R)}{\log R}
                                 <2+\frac1{n+1}.
\]
Then $\pi_1(M)$ is finitely generated and virtually abelian.
\end{cor}
\begin{proof}
Finite generation follows from Sormani's theorem \cite{Sor}
and the low-dimensional cases in Section~\ref{sec:fg}.
Milnor's polynomial growth bound and Gromov's theorem
\cite{Mil,Gro} give a nilpotent subgroup of finite index.
Its torsion subgroup is finite, so residual finiteness \cite{Seg}
gives a torsion-free subgroup of finite index. Taking its normal
core gives a normal finite cover $M'$ with torsion-free nilpotent
fundamental group. If its degree is $d$, then
$V_{M'}(R)\le dV_M(R)$, preserving the lower order bound.

Take any blow-down of $M'$ and pass simultaneously to a limit of
the finite deck action. The limiting group has order at most $d$
and fixes the basepoint, since the original displacements there
are bounded. The quotient is an endpoint-based ray by sublinear
sphere diameter on $M$ and convergence of distances computed as
minima over the finite group. Thus each sphere upstairs has at
most $d$ points. Moving along minimizing segments toward the
basepoint to the preceding multiple of $\varepsilon$ covers a
ball of radius $A$ by at most $d(2+A/\varepsilon)$ balls of radius
$2\varepsilon$. The limit has Hausdorff dimension at most one,
hence is a line or closed half-line by \cite{CC,Chen}.

Apply Lemma~\ref{onedalt} on $M'$. The compact product case follows
from \cite{CG}, and Proposition~\ref{nilthin} applies in the
sublinear diameter case. Virtual abelianness passes from this
finite cover to $M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{groups}]
Finite generation follows from Theorem~\ref{fg}. If some
asymptotic cone has a regular point of dimension at least two,
Proposition~\ref{escapezero} gives virtual abelianness.
Otherwise every cone is a line or a closed half-line by
\cite{CC,Chen}. Lemma~\ref{onedalt} gives either a product
$\R\times K$ with $K$ compact or sublinear sphere diameter.
In the product case use the compact structure theorem \cite{CG}.
In the second case apply Corollary~\ref{thinextra}, since the
upper quadratic bound gives lower logarithmic order at most two.

A finitely generated virtually abelian group contains a
finite-index $\Z^k$. Taking the intersection of its finitely
many conjugates gives a normal finite-index subgroup, still
isomorphic to $\Z^k$. Products of powers of its $k$ generators
give $N_o(R)\ge cR^k$ for all large $R$. By \eqref{countest}
and Bishop--Gromov,
\[
                   cR^k V_M(R)\le V_X(2R)\le C R^n .
\]
The linear lower bound for $V_M$ gives $k\le n-1$.
If $V_M(R)\as R^2$ it gives $k\le n-2$, as claimed.
\end{proof}

\section{Logarithmic order and the escape rate}\label{sec:logva}

For a fixed lift $o$ of $p$ write $S(R)=\{g\in\Gamma:l_g\le R\}$.
Here $S(R)$ is a displacement ball in the deck group.

\begin{theorem}\label{logva}
Suppose $\Ric_M\ge0$ and
$\limsup_{R\to\infty}\log V_M(R)/\log R\le2$.
If, for some fixed integer $K$ and all large $R$,
\begin{equation}\label{factor}
                         S(2R)\subseteq S(R)^K ,
\end{equation}
then $\Gamma$ is finitely generated and virtually abelian.
In particular this holds for an infinite group with $E(M,p)<1/2$.
\end{theorem}

\begin{proof}
Iterating \eqref{factor} reduces generation to a bounded
displacement ball, which is finite. To verify the last assertion,
suppose $E(M,p)<\theta<1/2$. The midpoint of any
sufficiently long minimizing segment from $o$ to $go$ is within
$\theta l_g$ of an orbit point. Thus $g$ is a product of two
elements of displacement at most $(1/2+\theta)l_g$. A fixed
number of iterations gives \eqref{factor}, stopping any branch
as soon as its displacement is at most $R$.

The factorization persists on a finite cover. For $g$ in the
subgroup, first factor into at most $K^2$ elements of displacement
at most $R/2$. For successive partial products take representatives
of their right cosets of the subgroup, using the identity at the
two ends. Insert a representative and its inverse between factors
in the order that gives new factors $r_{j-1}g_j r_j^{-1}$ in
the subgroup. Their displacements are at most $R/2+O(1)$.
As in the proof of Corollary~\ref{thinextra}, pass to a torsion-free
nilpotent finite cover, keeping the notation. The logarithmic
upper bound persists.

If all limits are one-dimensional, Lemma~\ref{onedalt} gives
the compact product case, settled by \cite{CG}, or sublinear
sphere diameter, covered by Corollary~\ref{thinextra}.

Assume now that some limit has a regular point of dimension at
least two and the group is nonabelian. Take $w,W$ from the proof
of Proposition~\ref{nilthin}. We have $W(R)\ge cR^2$ and
\begin{equation}\label{wdoub}
                         W(2R)\le C W(R)
\end{equation}
at all large radii. Indeed factor each element of $S(2R)$ into
at most $K^3$ elements of $S(R/4)$. Each pairwise commutator
has displacement at most $R$. Expanding by \eqref{two-step}
proves \eqref{wdoub}.

\paragraph{Finding scales with small heat cost.}
Along scales $T_i$ giving the chosen limit, \eqref{patchglobal}
and the upper logarithmic order bound give
\[
       0\le c\mathcal L(T_i)
         \le \tfrac12\log(V_M(T_i)/T_i^2)+C=o(\log T_i).
\]
For sufficiently large $j_0$ put
$A_j=\log W(2^j)-\frac32 j\log 2$ for $j\ge j_0$.
Its increments are bounded above by \eqref{wdoub}, and
$A_j\ge\tfrac12j\log 2-C$. Thus among the indices up to $J$
at least $c_1J$ attain a running maximum, for large $J$.
Indeed the running maximum grows at least linearly and each
increase is bounded.

Write $J_i=\lfloor\log_2 T_i\rfloor$. Choose integers $m_i\to\infty$
so slowly that $m_i(1+\mathcal L(T_i))=o(J_i)$. Restrict to
records $j_0+m_i\le j\le J_i-m_i$. The sum over these records of
the integrals of $t\mathcal N(t)$ over
$[2^{2(j-m_i)},2^{2(j+m_i)}]$ is at most
$(2m_i+1)\mathcal L(T_i)$. Hence there are record radii
$R_i=2^{j_i}\to\infty$ with
\begin{equation}\label{windows}
       \int_{aR_i^2}^{bR_i^2} t\mathcal N(t)\,dt\longrightarrow0
                           \qquad(0<a<b<\infty).
\end{equation}

\paragraph{The limiting orbit.}
Take an equivariant limit $(Y,y,G)$ upstairs at these scales,
with $g_i\to g$, where $g_i\in S(R_i)$ and $w(g_i)=W(R_i)$.
The orbit $Gy$ is geodesic. Indeed approximate two distinct
orbit points by deck translates and translate the first back
to $o$. Their distances divided by $R_i$ tend to a positive
constant. Any minimizing segments joining them must remain
within $o(R_i)$ of the orbit. Otherwise the argument from
\eqref{liftneg} through \eqref{segmentcost} and the segment
inequality give a fixed positive cost on a subinterval of
$[aR_i^2,bR_i^2]$ for some fixed $a,b$, against \eqref{windows}.
Thus the limiting segment lies in the orbit.

By \cite[Lemma 3.2]{PanE} the orbit is isometric to
$\R^k\times Z$ for a compact length space $Z$. Its isometries
preserve the factors. Indeed lines have constant $Z$ component,
so the Euclidean slices are preserved as a family. Comparing
distances between points on two slices shows that the induced
Euclidean isometries agree, by letting the Euclidean coordinates
vary independently. The transitive nilpotent image on $\R^k$
acts by translations. To see this, each central element has
constant displacement by transitivity and is therefore a
translation. If $k>0$, the center of the image is nontrivial.
The span of its translation vectors is fixed pointwise by all
linear parts. Projecting to its orthogonal complement and
inducting on the dimension proves the assertion.

\paragraph{Contradiction at a record.}
Write $y=(0,z_0)$ and let $v$ be the translation vector of $g$.
Fix a power of two $m>8$. Choose $h\in G$ taking $y$ to
$(v/m,z_0)$, and approximate $h$ by $a_i\in\Gamma$. Then
$l_{a_i}<2R_i/m$ eventually. Put $b_i=a_i^{-m}g_i$. The limit
of $b_i$ has zero translation. For each fixed positive integer
$l$, both $b_i^l$ and $[a_i,b_i^l]$ therefore have displacement
at most $(1+\diam Z)R_i$ for large $i$. By \eqref{wdoub} and
\eqref{two-step},
\[
           |w(b_i)|+|w([a_i,b_i])|\le C_Z W(R_i)/l
\]
with $C_Z$ independent of $l$. Let $i\to\infty$ and then
$l\to\infty$ in the expansion of $w(a_i^m b_i)$ to obtain
$m w(a_i)/W(R_i)\to1$. Since $2R_i/m$ is an earlier dyadic
radius, the record property implies
\[
              \frac1m\le\liminf_i\frac{W(2R_i/m)}{W(R_i)}
                         \le (2/m)^{3/2}.
\]
This contradicts $m>8$ and completes the proof.
\end{proof}

Theorem~\ref{logva} leaves open virtual abelianness under the
logarithmic volume bound alone. In particular the example of Theorem~\ref{logfg}
fails \eqref{factor}, although its group is abelian.

\section{Parallel periods below quadratic growth}\label{sec:periods}

We return to the subquadratic hypothesis of Theorem~\ref{small}.
A closed one-form represents a character if its integral on each
closed curve is the value of the character on that curve.

\begin{theorem}\label{thm:periods}
Let $M^n$ be complete, open and connected with $\Ric\ge0$ and
$V(R)=\vol B_R(p)=o(R^2)$. Every homomorphism $\pi_1(M)\to\R$
is represented by a parallel one-form. This conclusion holds on
every connected finite cover of $M$. Moreover $\pi_1(M)$ contains
a subgroup isomorphic to $\Z^k$ of finite index, where $0\le k\le n-1$,
and the universal cover splits isometrically as $\R^k\times Y$.
If the Ricci tensor is positive definite at one point, then
$\pi_1(M)$ is finite.
\end{theorem}

Together with Theorem~\ref{small}, this answers all three parts of
\cite[Question 1.5]{NPZ} affirmatively and rules out the example
sought in \cite[Question 1.1]{NPZR}. The linear growth case of the
splitting conclusion follows from Huang and Huang \cite[Theorem A]{HH}.

\paragraph{Outline of the argument.}
A harmonic potential $a$ with unit outward flux provides a coordinate
along the end. Its increase on a dyadic annulus of radius $R$ is
comparable to $A=R^2/V(R)$. For example, if $V(R)\as R^2/\log R$,
the potential grows like $(\log R)^2$. A polynomial growth bound
in distance for a harmonic representative $\omega$ would then allow
growth faster than every power of $a$.

We study the average $Q$ of $|\omega|^2$ on the levels of $a$,
using the flux measure. This function is convex, and the increase
of $Q/Q'$ is controlled by the component of $\omega$ normal to
the levels. To sum these bounds when $A$ tends to infinity arbitrarily
slowly, we retain the contribution of the negative eigenvalues in
the heat comparison. This gives a quantitative diameter estimate
that improves when $Q$ grows. We first establish this estimate,
then construct the harmonic functions, and finally relate the two
estimates by a weighted energy inequality.

\subsection{Heat estimates at the scale of a sphere}\label{per:diam}
Use the notation $h_t$, $\mathcal N(t)$ and $\mathcal L(R)$ of
Section~\ref{heat}, with pole $p$.
We shall use \eqref{gauss} in the more precise form
\begin{equation}\label{per:gauss}
 c_\delta e^{-(1/4+\delta)r^2/t}
 \le V(\sqrt t)p_t\le C_\delta e^{-(1/4-\delta)r^2/t},
 \qquad r=d(p,\cdot),\quad 0<\delta<1/4,
\end{equation}
from Li--Yau \cite{LY} and volume comparison, absorbing polynomial
factors by decreasing the initial Gaussian loss.

Write $D(r)=\diam\partial B_r(p)$ with the ambient distance.

\begin{prop}\label{per:prop:diam}
If $D(r)=o(r)$, then for every fixed $L>1$ and all large $R$,
\begin{equation}\label{per:eq:diam}
 \frac{(1+\sup_{R/L<r<LR}D(r))^2}{V(R)}
       \le C_L\exp(-c_L\mathcal L(R)).
\end{equation}
\end{prop}

\begin{proof}
We record a consequence of Proposition~\ref{local}. Let complete
$n$-manifolds with nonnegative Ricci curvature, with distances
rescaled by $d_i^{-1}$ about $x_i$, converge to a space with a
regular point of dimension at least two. For each fixed $A_0<\infty$,
uniformly at all $y$ with $d(x_i,y)\le A_0 d_i$ and all large $i$,
\begin{equation}\label{per:patch}
 \vol B_b(y)\le C (b/d_i)^2\vol B_{d_i}(x_i)
                      \qquad(0<b\le d_i).
\end{equation}
Indeed one has the same splitting maps as in the proof of
Lemma~\ref{lines}. The radius of the coordinate region is fixed
after rescaling. Moving the pole within a bounded distance changes
the normalization of volume by a bounded factor by Bishop--Gromov.
Apply Proposition~\ref{local} at the new pole. The constant in this
argument may depend on the convergent sequence.

\paragraph{Two directions at the scale of a sphere.}
Put $d=\sup_{R/L<r<LR}D(r)$, and fix a ray $\gamma$ from $p$.
First consider radii for which $d>\sqrt R$,
and choose $r_*\in(R/L,LR)$ with $D(r_*)\ge d/2$.
Then there is an $x$ on that sphere at distance at least $d/4$
from $\gamma(r_*)$. At scale $d=o(R)$ about $\gamma(r_*)$,
any subsequential limit contains the line given by $\gamma$.
The point $x$ has a limit in the closed unit ball off this line, since
the rescaled function $(d(p,\cdot)-r_*)/d$ vanishes there, and
on the line it is signed arclength.

This conclusion persists in the following form. There are
$\delta>0$ and $R_0$ such that for every $R\ge R_0$ as above and
$|s-r_*|\le\delta R$, the closed ball of radius $3d$ about
$\gamma(s)$, scaled by $d$, has Gromov--Hausdorff distance at
least $\delta$ from the interval $[-3,3]$. Otherwise there would
be a sequence with $|s-r_*|/R\to0$ and distances tending to zero.
Apply Colding--Naber \cite[Theorem 1.1]{CNH} along $\gamma$
on a segment of length comparable with $R$, rescaled to unit
length with both parameters a fixed fraction away from its ends.
The balls of radius $3d$ at the two parameters have distance $o(d)$.
But the limiting ball at $r_*$ contains an isometric interval of
length six and an additional point. Such a ball cannot itself be
that interval.

Consequently \eqref{per:patch} holds uniformly for center $\gamma(s)$
and radius $d$ throughout this range. If uniformity failed, take
a sequence failing the estimates with $C\to\infty$ and $A_0=1$.
A subsequential limit at scale $d$ contains a line and cannot be
the line, by the ball estimate. It must have a regular point of
dimension at least two by \cite{CC,Chen}, contradicting
\eqref{per:patch}. This compactness argument permits the regular
point to be at any finite distance in the limit.

\paragraph{A cutoff along the ray.}
There is an interval $J_R\subset(R/L,LR)$ of length at least
$c_L R$ on which $|s-r_*|\le\delta R$. For $d\le\sqrt R$
choose any fixed proportional subinterval instead.
Writing $b=\sqrt R$, we claim that
\begin{equation}\label{per:ballentropy}
 \mu_{R^2}(B_b(y))\le\frac{C}{\max(d,\sqrt R)}
                   \qquad\text{if }d(p,y)\in J_R .
\end{equation}
Indeed a ball of radius $h=o(R)$ about any point in the indicated
annulus has volume at most $C(h/R)V(R)$ by enclosing it in the
concentric shell about $p$ and using Bishop--Gromov. This and the
upper heat kernel bound suffice for $d\le b$. When $d>b$ take
$s=d(p,y)$. Then $d(y,\gamma(s))\le d$, so \eqref{per:patch} and
the shell bound give
\[
 \vol B_b(y)\le C (b/d)^2\vol B_d(\gamma(s))
               \le C\frac{b^2}{Rd} V(R).
\]
This proves \eqref{per:ballentropy} in both cases.

Use distances divided by $R$ and heat time one, so the heat
probability corresponds to $\mu_{R^2}$. For this paragraph
$\mu_1$ and $\nu_1$ refer to the rescaled metric. Write $s_0=1/R$ and
$\sigma=\sqrt{s_0}=b/R$. If $s_*$ is the midpoint of $J_R$, choose a smooth cutoff $\xi$
on the ball of radius $|J_R|/(4R)$ about $\gamma(s_*)$ in the
rescaled metric, with $\xi=1$ on the half ball and
$|\nabla\xi|\le C_L$. Its support has radial coordinates in $J_R$
in original units. By volume comparison and the
Gaussian lower bound, $\int\xi^2\dd\mu_1\ge c_L$. Hence
$g_1=\xi^2/\int\xi^2\dd\mu_1$ satisfies \eqref{wt} for a uniform
constant and is supported at bounded distance from $p$.

Take a maximal $\sigma/8$-separated net on the support of $\xi$.
Choose smooth cutoffs equal to one on the $\sigma/8$-balls,
supported on the $\sigma/4$-balls, with gradients at most
$C/\sigma$. There are finitely many, with bounded overlap by
doubling. Denote them by $\eta_i$, adjoining an extra function
$\eta_0=\chi(\sum_{i\ge1}\eta_i^2)$ with $\chi=1$ on $[0,1/4]$
and $\chi=0$ on $[1/2,\infty)$. Normalize their squares to sum
to one, giving a smooth finite label $f$, constant off a compact
set. The sum of the squares before normalization is bounded
away from zero, so $s_0\Jcal_{\nu_1}(f)\le C$. The conditional
entropy at each point is bounded by the logarithm of the overlap.
Moreover $q_0=0$, and every other marginal is bounded by
$C/\max(d,\sqrt R)$ by \eqref{per:ballentropy} and the bound
on $g_1$. Consequently
\[
 \log\max(d,\sqrt R)-C
 \le \Ical_{\nu_1}(f)-s_0\Jcal_{\nu_1}(f)
 \le \tfrac12\log\frac{V(R)}{V(1)}+C-c\mathcal L(R).
\]
Here we used \eqref{key} in the scaled metric. The scaling
identity from Section~\ref{patch} gives the term $\mathcal L(R)$.
This proves \eqref{per:eq:diam}.
\end{proof}

\section{Harmonic representatives and a potential of unit flux}

Assume $n\ge3$, $D(R)=o(R)$ and $V(R)=o(R^2)$. We construct first a harmonic representative with controlled growth,
then a proper potential whose level sets measure the flux of the
representative.
Fix a unit ray $\gamma$ from $p$. Write $\pi:X\to M$ for the universal
Riemannian cover, $o\in\pi^{-1}(p)$, $\Gamma$ for the deck group and
$s(x)=d(x,\Gamma o)=d(p,\pi x)$.

\begin{lemma}\label{per:lem:rep}
For a nonzero homomorphism $\chi:\Gamma\to\R$ put
$W(R)=\max_{d(o,go)\le R}|\chi(g)|$. There is a harmonic $u:X\to\R$
with $u(o)=0$ and $u(gx)=u(x)+\chi(g)$. Its differential descends to
a closed and coclosed form $\omega$ on $M$. For all large $R$,
\[
 W(R)/R\le\sqrt{M(R)}\le C W(R)/R,\qquad
 M(R)=\sup_{B_R(p)}|\omega|^2 .
\]
Both $W$ and $M$ are doubling at large radii and grow at most polynomially.
\end{lemma}

\begin{proof}
For some $\eta>0$, the midpoint $x$ of any minimizing segment from $o$
to $go$ of sufficiently large length $l$ satisfies $s(x)\le(1/2-\eta)l$.
Otherwise take $l\to\infty$ with $s(x)/l\to1/2$. From $x$ lift a path
of length $o(l)$ to $\gamma(s(x))$ downstairs, then lift the ray up to
parameter $l$. Its endpoint is at least $l$ from both $o$ and $go$ by
projection. In a pointed limit of the covers with distances divided
by $l$, the reversed ray segment followed by either half of the first
segment is minimizing. These two unit segments coincide on their first
half and end a unit apart, contradicting the nonbranching theorem
for Ricci limits \cite[Theorem 1.3]{Deng}.
For a nearest orbit point $ho$ to $x$, both $h$ and $h^{-1}g$ therefore
move $o$ by at most $(1-\eta)l$. This gives
$W(R)\le2W((1-\eta)R)$ for large $R$, including shorter elements by
monotonicity. Iteration gives doubling and a polynomial bound.

For a harmonic function $v$ on $\pi^{-1}(B_{4R}(p))$ we
prescribe the periods by requiring $v(gx)=v(x)+\chi(g)$
for all $g\in\Gamma$ and all $x$ in this preimage. Set
$L_v(t)=\sup_{s<t}|dv|$. For every $\eps>0$, at all sufficiently large
$R$ we have
\begin{equation}\label{per:eq:rep-interior}
 L_v(R)\le C_\eps W(R)/R+\eps L_v(4R).
\end{equation}
Otherwise along $R_i\to\infty$ take $v_i$ with $L_i=L_{v_i}(R_i)>0$,
$L_{v_i}(4R_i)\le L_i/\eps$ and $W(R_i)/(R_i L_i)\to0$.
Set $H_i=(v_i-v_i(o))/(R_iL_i)$. On a lift of $\gamma$ from $o$,
$H_i(\widetilde\gamma(R_i t))$ subconverges uniformly on $[0,3]$ to
a Lipschitz function $F(t)$. Uniformly on $B_{3R_i}(o)$,
$H_i(x)=F(s(x)/R_i)+o(1)$. Indeed lift a shortest chord from $\pi x$
to $\gamma(s(x))$. Its length is $o(R_i)$ uniformly, and its endpoint
differs from $\widetilde\gamma(s(x))$ by a deck element moving $o$
by at most $7R_i$. Use the gradient bound and doubling of $W$.

After changing sign if necessary, $F$ has a maximum $m$ at a point
of $[0,3)$. Harnack's inequality \cite{CY} for $m+o(1)-H_i$, chosen
nonnegative on $B_{3R_i}(o)$, makes the maximum set open in $[0,3)$.
Indeed apply it about each such lifted point on a ball of radius a
fixed positive fraction of $R_i$ inside the larger ball. Thus $F=0$
since $F(0)=0$. The interior gradient estimate \cite{CY} now gives
$R_i\sup_{B_{R_i}(o)}|dH_i|\to0$, impossible since every point of
$B_{R_i}(p)$ lifts there.

Take a smooth connected $B_L(p)\subset\Omega_L\Subset B_{2L}(p)$.
On its preimage average the values $\chi(g)$ with weights proportional
to $\xi(d(x,go)/L)$, where $\xi\ge0$ is Lipschitz, one on $[0,3]$
and zero on $[4,\infty)$. This gives an equivariant $U_L$ with
$|dU_L|\le CW(L)/L$ almost everywhere. In fact the orbit count
$N(t)=\#\{g:d(o,go)\le t\}$ doubles by covering the orbit in
$B_{2t}(o)$ by a bounded number of closed $t$-balls centered on the
orbit, using Bishop--Gromov packing. For $ho$ nearest to $x$, at
least $N(L)$ weights before normalization are one and at most $N(6L)$
can contribute. The normalized gradients thus have summed norms at most
$C/L$, and one can subtract $\chi(h)$ from all values on differentiation.

Minimize $\int_{\Omega_L}|dU_L+d\phi|^2$ downstairs over
$\phi\in H^1_0(\Omega_L)$. Poincar\'e and elliptic regularity give a
harmonic lift $u_L=U_L+\phi\circ\pi$, up to normalization at $o$,
with energy downstairs at most $CV(2L)(W(L)/L)^2$ by the zero
competitor. The mean value inequality \cite{LS} for the subharmonic
$|du_L|^2$ downstairs on balls of radius $L/4$ and volume comparison give
$L_{u_L}(L/2)\le CW(L)/L$. Choose $d\ge1$ with $W(4R)\le dW(R)$
at large radii and take $\eps d<1/2$. Iterate \eqref{per:eq:rep-interior}
up to the largest $4^kR\le L/2$. The sum is bounded by
$C(W(R)/R)\sum_{i=0}^{k-1}(\eps d/4)^i$, and the last term
$C\eps^k W(L)/L$ has the same uniform bound since $L<8\cdot4^kR$.
The normalization at $o$ and integration along paths from $o$
bound the values on each compact set. Interior elliptic estimates
give a smooth diagonal limit $u$. Integration from
$o$ to a translate attaining $W(R)$ proves the lower bound.
\end{proof}

\begin{lemma}\label{per:lem:volt}
Let $0\le f_0\in C_c^\infty(B_1(p))$ have integral one. There is a
smooth $a$ with $\Delta a=f_0$, $a(p)=0$ and $a\to+\infty$ at infinity.
Set $r=d(p,\cdot)$, $S_s=\partial B_s(p)$, $v=|\nabla a|$, $q_R=R/V(R)$ and
$\alpha(s)=a(\gamma(s))$. On each fixed annulus $cR<r<CR$,
$v\le C' q_R$ for large $R$. The flux $\int_{a=t}v\dd A$ equals one
on every high regular level. For $R/2\le s<t\le3R$,
\begin{equation}\label{per:eq:volt-separation}
 \min_{S_t}a-\max_{S_s}a\ge
       [c_1(t-s)-C_1(D(s)+D(t))]q_R .
\end{equation}
In particular $\alpha(2R)-\alpha(R)\asymp Rq_R$. On a uniform radial
grid $s_i=R+i\ell$ ending at $2R$, suppose
\[
 K\bigl(1+\sup_{R/2\le u\le3R}D(u)\bigr)\le\ell\le R/16
\]
for sufficiently large fixed $K$. Then each slab
$U_i=\{\alpha(s_i)\le a<\alpha(s_{i+1})\}$ lies in
$\{s_i-\ell<r<s_{i+1}+\ell\}\cap B_{3\ell}(\gamma(s_i))$, and
\[
 \int_{U_i}v^2=\alpha(s_{i+1})-\alpha(s_i)\asymp\ell q_R,
 \qquad \vol U_i\asymp\vol B_{3\ell}(\gamma(s_i))\asymp\ell/q_R .
\]
The balls have bounded overlap under any fixed enlargement.
\end{lemma}

\begin{proof}
Solve $\Delta a_i=f_0$ with zero boundary values on a smooth bounded
exhaustion. Then $a_i\le0$. Testing with
$\int_0^{a_i}\chi_{(b,c)}(t)\dd t$ gives
$\int_{b<a_i<c}|\nabla a_i|^2\le c-b$. For $s=r(x)\ge4$ and $i$
large, maximize $h^{n-1}|\nabla a_i|$ on $\overline B_{s/2}(x)$,
where $h=s/2-d(x,\cdot)$. At a positive maximum $z$ put
$b=h(z)$, $H=|\nabla a_i|(z)$. On $B_{b/2}(z)$ the gradient is at most
$2^{n-1}H$, so the oscillation is at most $CbH$. By \cite{LS}, the
band estimate and volume comparison,
\[
 H^2\le\frac{CbH}{\vol B_{b/2}(z)}
       \le\frac{CbH}{(b/s)^n V(s)},\qquad
 |\nabla a_i|(x)\le(2b/s)^{n-1}H\le Cs/V(s).
\]
Thus the oscillation on any large fixed sphere is uniformly bounded
by integrating over minimizing chords, which stay in a comparable
annulus. Subtract a fixed solution with the same source on a neighborhood
of the enclosed ball and use the maximum principle. The resulting local
oscillation bounds and interior estimates give a smooth local limit of
$a_i-a_i(p)$ along a subsequence. This $a$ inherits the gradient bound
and, by Fatou, the band estimate.

The spherical maxima are nondecreasing by subharmonicity. The spherical
minima beyond radius one are also nondecreasing by the exterior minimum
principle applied before passage to the limit, since $a_i\le0$ and
the outer boundary values vanish. For almost every radius $u>1$ the
flux of $\nabla a$ across $S_u$ equals one by testing against radial
cutoffs. Using $\operatorname{area} S_u\le nV(u)/u$ almost everywhere,
Cauchy--Schwarz, coarea and the band estimate give
\[
 c_1(t-s)q_R\le\int_{s<r<t}v^2\le\max_{S_t}a-\min_{S_s}a .
\]
Subtract the two spherical oscillations, each at most $C_1D(u)q_R$
for $u=s,t$, to obtain \eqref{per:eq:volt-separation}. The reverse bound
for increments along the ray follows by integrating the gradient.
The dyadic increments tend to infinity since $Rq_R\to\infty$.
The separation estimate from $R$ to $2R$ and monotonicity now give
$\min_{S_r}a\to\infty$. The divergence theorem on high sublevels gives
unit flux.

Apply \eqref{per:eq:volt-separation} at consecutive grid points, including
one extra step at each end. Taking $K$ large absorbs the diameter error
and gives the slab widths and radial containment by monotonicity.
Joining each point to the ray at its own radius gives the ball inclusion.
Coarea and unit flux give the energy identity, hence the volume lower
bound since $v\le Cq_R$. Integrating the sphere area bound on
$|r-s_i|\le3\ell$ gives the matching upper bound. Overlap is bounded
by the spacing on the ray.
\end{proof}

\subsection{A convex function of the potential}

Fix the representative of Lemma~\ref{per:lem:rep} for a nonzero period.
Suppose for a contradiction that it is not parallel. Write
\[
 g=|\omega|^2,\quad T=\nabla\omega,\quad
 \Delta g=2\bigl(|T|^2+\Ric(\omega^\sharp,\omega^\sharp)\bigr)
              \ge 2|T|^2 .
\]
Here $T$ is symmetric. For high regular values of $s$ put
\[
 Q(s)=\int_{a=s}g v\dd A,\qquad
 B_{\rm nor}(s)=\int_{a=s}\omega(\nu)^2 v\dd A,\qquad
 \nu=\nabla a/v .
\]
Then $0\le B_{\rm nor}\le Q$. We shall retain the dependence on $B_{\rm nor}$ throughout
the convexity calculation.

For any smooth test function $\psi$ supported in a high interval,
coarea and integration by parts give
\[
 -\int Q(s)\psi'(s)\dd s
 =\int\psi(a)\ip{\nabla g}{\nabla a}\dd\vol
 =\int\psi(s)\left(\int_{\{a\le s\}}\Delta g\dd\vol\right)\dd s .
\]
The last equality uses the divergence theorem at regular values.
Thus $Q$ has a continuous nondecreasing convex
representative with
\[
 Q'_+(s)=\int_{\{a\le s\}}\Delta g\dd\vol .
\]
It agrees with the level integral on regular intervals. On a tail
$Q'_+\ge c>0$ since $T$ is nonzero somewhere. At almost every level,
\[
 Q'=2\int_{a=s} T(\nu,\omega^\sharp)\dd A,\qquad
 Q''_{\rm ac}\ge 2\int_{a=s}|T|^2/v\dd A .
\]
The second statement follows by coarea off the critical set, retaining
any remaining nonnegative measure in $Q''$. The squared norm of the
symmetric part of $\nu^\flat\otimes\omega$ is
$(g+\omega(\nu)^2)/2$, so $(Q')^2\le Q''_{\rm ac}(Q+B_{\rm nor})$.
It follows that the positive right-continuous function
$U=Q/Q'_+$ has locally bounded variation on the tail, with
\begin{equation}\label{per:eq:U}
 dU\le \frac{B_{\rm nor}}{Q+B_{\rm nor}}\dd s
        \le\frac{B_{\rm nor}}{Q}\dd s .
\end{equation}
Indeed the singular part is nonpositive since $1/Q'_+$ is decreasing,
and ordinary differentiation gives the absolutely continuous bound.

\subsubsection*{Comparison with ball quantities}
Put
\[
 \begin{gathered}
 R_j=2^j,\quad V_j=V(R_j),\quad A_j=R_j^2/V_j,\quad
 q_j=R_j/V_j,\\
 M_j=M(R_j),\quad \alpha_j=\alpha(R_j),\quad
 I_j=[\alpha_j,\alpha_{j+1}].
 \end{gathered}
\]
Each of $V_j,A_j,q_j,M_j$ is comparable at bounded index differences.
Lemma~\ref{per:lem:volt} gives $|I_j|\asymp A_j$ and, for large $j$,
\[
 B_{R_j/2}(p)\subset\{a<\alpha_j\}\subset\{a\le\alpha_j\}
                                      \subset B_{2R_j}(p).
\]
We claim that
\begin{equation}\label{per:eq:Q}
                Q(\alpha_j)\asymp M_j .
\end{equation}
For the upper bound use unit flux and the upper bound for $g$ on
nearby regular levels. For the lower bound set $R=R_j$. By the
maximum principle, $g$ attains its maximum on $\overline B_{R/4}(p)$
at some $x\in S_{R/4}(p)$. The mean value inequality \cite{LS} on
$B_{R/8}(x)$ and doubling of $M(R)$ and $V(R)$ give
\[
      \int_{B_{R/8}(x)}g\dd\vol\ge cM_jV_j .
\]
On this ball $R/8<r<3R/8$. The sublevel inclusions thus place it
in the four bands $\{\alpha_{j-4}\le a<\alpha_j\}$.

We explain why the factor $v^2$ in coarea preserves this lower
bound up to a factor comparable with $q_j^2$. On a fixed enlargement
of these bands,
\[
 \int |T|^2\dd\vol\le CM_j V_j/R^2,\qquad
 \int |\nabla g|^2\dd\vol\le CM_j^2 V_j/R^2 .
\]
Indeed test $\Delta g\ge2|T|^2$ against a squared cutoff with
gradient $O(1/R)$, use $|\nabla g|\le2\sqrt g\,|T|$ and absorb.
In each of the finitely many bands use the grid of
Lemma~\ref{per:lem:volt} with spacing $o(R)$ meeting its lower bound,
possible since $D(r)=o(r)$. Let $\bar g$ be constant on each slab
and equal to the average on its containing ball. We use the
ball Poincar\'e inequality \cite{PI} in the form
\[
 \int_{B_h}|g-g_{B_h}|^2
          \le C(n)h^2\int_{B_{2h}}|\nabla g|^2 .
\]
By bounded overlap and the choice of grid,
$\int|g-\bar g|^2=o(M_j^2V_j)$ on the union of the half-open slabs.
Since
$v\le Cq_j$ and $\int_{\rm slab}v^2\asymp q_j^2\vol(\text{slab})$,
Cauchy--Schwarz gives
\[
 \int_{\alpha_{j-4}}^{\alpha_j} Q(s)\dd s
 =\int_{\rm bands}g v^2\dd\vol
 \ge c q_j^2\int_{\rm bands}g\dd\vol-o(M_j A_j)
 \ge c' M_j A_j .
\]
The interval has length $O(A_j)$, proving \eqref{per:eq:Q} by monotonicity.

\subsubsection*{Dimensionless quantities}
For all $j\ge j_0$, taking $j_0$ sufficiently large, define
\begin{align*}
 U_j&=U(\alpha_j),\qquad y_j=A_j/U_j,\qquad
 z_j^2=\frac{1}{M_j A_j}\int_{I_j}B_{\rm nor}(s)\dd s,\\
 \theta_j&=\frac{1+\sup_{R_j/L<r<LR_j}D(r)}{R_j},
 \qquad F_j=A_j\theta_j^2,\qquad L=2^{12}.
\end{align*}
Then $\theta_j\to0$, $A_j\to\infty$, and
\begin{equation}\label{per:eq:uy}
 0< y_j\le C,\qquad 0\le z_j^2\le C,\qquad
 U_{j+1}-U_j\le C A_j z_j^2 .
\end{equation}
For $y_j$ bound $Q'_+(\alpha_j)$ by the forward secant slope over
$I_j$ and use \eqref{per:eq:Q}. The other bounds follow from
$B_{\rm nor}\le Q$, \eqref{per:eq:Q} and \eqref{per:eq:U}.
The sublevel inclusions and $Q'_+(\alpha_j)\asymp M_j y_j/A_j$
also give
\begin{equation}\label{per:eq:mass}
 \int_{B_{R_j}(p)}\Delta g\dd\vol\le C M_j y_{j+2}/A_j,\qquad
 \int_{B_{4R_j}(p)}\Delta g\dd\vol\ge c M_j y_j/A_j .
\end{equation}

\section{The normal component on thin slabs}

We bound the normal component in terms of the energy
of the harmonic form. In the next lemma $m=6$, and the fixed
enlargement in $\theta_j$ is $L=2^{12}$.

\begin{lemma}\label{per:lem:normal-slab}
For all sufficiently large $j$,
\begin{equation}\label{per:eq:z}
 z_j^2\le C\theta_j^2
 \left(y_{j+m}+\sum_{|i-j|\le m}z_i^2\right).
\end{equation}
In particular, for each $\eps>0$ there is a constant $C_\eps$ independent
of the final index $J$ such that
\[
 \sum_{j=j_0}^J z_j^4\le C_\eps+\eps\sum_{j=j_0}^J y_j^2 .
\]
\end{lemma}

\begin{proof}
Fix $j$ and abbreviate $R=R_j$.  On $R/4<r<5R$ use the harmonic functions
$f=a/q_j$ and $w=u/\sqrt{M_j}$, taking local lifts for $w$.  Their
gradients have uniformly bounded norms by the potential estimate and
doubling of $M_j$.  All expressions below are independent of the lift.
Put
\[
 H=\ip{\nabla f}{\nabla w},\qquad
 \mathcal B(f,w)=\ip{\Hess f}{\Hess w}+\Ric(\nabla f,\nabla w),
 \qquad \mathcal B(f)=\mathcal B(f,f).
\]
The polarized Bochner formula gives $\Delta H=2\mathcal B(f,w)$.
Choose a Lipschitz cutoff $\eta$ supported in this annulus, equal to one
on $R/3\le r\le 4R$, with $|\nabla\eta|\le C/R$.  Write
\[
 X=\int\eta^2|\nabla H|^2,\qquad
 E=\int H^2|\nabla\eta|^2,\qquad
 Y=\int\eta^2\mathcal B(w).
\]
Here and throughout this calculation the integrals use Riemannian volume.
Testing $\Delta|\nabla f|^2=2\mathcal B(f)$ against $(\eta H)^2$ gives
\[
 \int(\eta H)^2\mathcal B(f)
 \le C\left(\int(\eta H)^2\mathcal B(f)\right)^{1/2}
       \left(\int|\nabla(\eta H)|^2\right)^{1/2}
 .
\]
Here we used $|\nabla|\nabla f|^2|\le C|\Hess f|$.  It follows that
$\int(\eta H)^2\mathcal B(f)\le C(X+E)$. The form $\mathcal B$
is positive semidefinite.  Testing the equation for $H$ against $\eta^2 H$
and using Cauchy--Schwarz therefore gives
\[
 X\le 2\sqrt{XE}+C\sqrt{(X+E)Y},\qquad X\le C(E+Y).
\]
This use of the equation for $H$ avoids a term involving the full
annular energy of $f$ alone.

Since $2\mathcal B(w)=\Delta g/M_j$, the bound for the mass of
$\Delta g$ on $B_{R_{j+4}}(p)$ and fixed-scale comparability give
$A_jY\le C y_{j+m}$.  The annulus supporting $\eta$ lies between
the levels $\alpha_{j-m}$ and $\alpha_{j+m}$ by \eqref{per:eq:volt-separation}
and monotonicity of spherical extrema.  Coarea gives the exact identity
\[
 \int_{\{a\in I_i\}} H^2
 =\frac{1}{q_j^2 M_j}\int_{I_i}B_{\rm nor}(t)\dd t
 =\frac{M_i A_i}{q_j^2M_j}z_i^2 .
\]
Here the formula $H=\omega(\nabla a)/(q_j\sqrt{M_j})$ also defines $H$
outside the cutoff annulus.  Since $q_j^2 V_j=A_j$, we obtain
\[
 A_j X\le C\left(y_{j+m}+\sum_{|i-j|\le m}z_i^2\right).
\]

For the last step take a uniform grid on $[R,2R]$ with spacing $\ell$
between $K\theta_j R$ and $2K\theta_j R$, where $K$ is a sufficiently
large fixed constant.  Such a grid exists for all large $j$ since
$\theta_j\to0$.  By Lemma~\ref{per:lem:volt}, each slab between the potential
values at two consecutive ray points lies in a ball of radius $3\ell$
about the first ray point.  The balls have bounded overlap after any
fixed enlargement, and the enlarged balls lie where $\eta=1$ for all
large $j$.

The integral of $H$ on each slab vanishes.  Indeed, coarea reduces it to
the integral of $\int_{\{a=t\}}\omega(\nu)\dd A$ over the slab's level
interval, up to the constant normalization.  This flux is zero on every
regular level in the interval by coclosedness and compactness of the
sublevel.  The squared error on the slab is minimized by its own mean,
which is zero.  Using instead the mean on its containing ball, applying
the ball Poincar\'e inequality and summing gives
\[
 V_j z_j^2=\int_{\{a\in I_j\}}H^2\le C\ell^2 X .
\]
The bound on $A_j X$ now proves \eqref{per:eq:z}.

Finally $z_i^2$ is bounded by coarea, unit flux, level localization and
doubling of $M_i$.  Squaring \eqref{per:eq:z} and summing from a late index
$k$ through $J$ bounds the sum of $z_j^4$ on this interval by
\[
 C\sup_{j\ge k}\theta_j^4
 \left(\sum_{i=k-m}^{J+m}y_i^2+\sum_{i=k-m}^{J+m}z_i^4\right).
\]
The two strips of at most $m$ indices outside $[k,J]$ cost a uniform
constant by boundedness of $y_i$ and $z_i$.  Choose $k$ large enough
to absorb the last sum on $[k,J]$ and leave coefficient at most $\eps$
on the sum of $y_i^2$.  The fixed initial portion is included in
$C_\eps$, which also covers $J<k$.
\end{proof}

\subsection{The derivative of the heat kernel along the form}

\begin{lemma}\label{per:lem:heat-normal}
Let $p_t$ be the heat kernel from $p$, $h_t=-\log p_t$ and
$\dd\mu_t=p_t\dd\vol$. Set
\[
 \kappa_j=\frac{1}{M_j}\int_{R_j^2}^{4R_j^2}
                 \int |\omega(\nabla h_t)|^2\dd\mu_t\dd t.
\]
For every $\eps>0$ and every $J\ge j_0$ we have
\[
 \sum_{j=j_0}^{J}\kappa_j^2\le C_\eps+
                         \eps\sum_{j=j_0}^{J}y_j^2 .
\]
\end{lemma}

\begin{proof}
All unmarked spatial integrals are with respect to volume.
We estimate $f=\omega(\nabla p_t)$ with a growing Gaussian weight.
The time derivative of this weight controls the contribution from
points far beyond the heat scale. Near that scale we use small
diameters and coclosedness to control the averages of $f$.

\smallskip\noindent
\textit{Weighted energy.}
Write $r=d(p,\cdot)$, fix $1/4<\beta<1/2$ and put
\[
 W=V(\sqrt t)\exp(\beta r^2/t),\qquad K(t)=\int W f^2,\qquad
 \mathcal D(t)=\int W\bigl(|\nabla f|^2+r^2 f^2/t^2\bigr).
\]
The heat kernel bounds of \eqref{per:gauss} and \eqref{grad} with sufficiently small
Gaussian losses give
\begin{equation}\label{per:eq:heat-weights}
 p_t^{-1}\le CW,\qquad
 W|\nabla p_t|^2\le \frac{C}{t V(\sqrt t)}\exp(-cr^2/t).
\end{equation}
In particular $\int|\omega(\nabla h_t)|^2\dd\mu_t\le CK(t)$.
Since $\omega$ is locally a harmonic differential, the polarized
Bochner identity and $\diver T=\Ric(\omega^\sharp,\cdot)$ give
\[
 (\partial_t-\Delta)f=-2\diver(T\nabla p_t).
\]
Here and below we use the metric to identify vectors and covectors.
Testing against $2Wf$ yields
\begin{equation}\label{per:eq:heat-dissip}
 K'(t)+c\mathcal D(t)
 \le \frac C t K(t)+C\int W|T|^2|\nabla p_t|^2 .
\end{equation}
Indeed the logarithmic derivative of $V(\sqrt t)$ is at most $n/(2t)$
almost everywhere. The remaining terms from the weight and Laplacian,
after division by $W$, are
\[
 -2|\nabla f+\beta(r/t) f\nabla r|^2
       -(\beta-2\beta^2)r^2 f^2/t^2 .
\]
This negative definite expression absorbs the mixed terms from the
divergence source by Young's inequality. For justification, first insert
the square of a radial cutoff equal to one on $B_N(p)$ and zero outside
$B_{2N}(p)$, with gradient bounded by $C/N$. After absorption the
additional cost is at most $CN^{-2}\int W f^2$. The right side is
locally integrable in time by \eqref{per:eq:heat-weights}, polynomial
growth of $M_j$ in $R_j$, and the ball bound for $\int |T|^2$ below.
Integration on compact positive time intervals and Fatou's lemma give
local time integrability of $\mathcal D$. The original mixed terms
then converge by Cauchy--Schwarz and the cutoff errors vanish. Thus
$K$ is locally absolutely continuous and \eqref{per:eq:heat-dissip} holds
almost everywhere.

In the time block $R_j^2\le t\le4R_j^2$ use
\[
 Y_j=\sum_{k\ge j_0}2^{-|j-k|} y_k,\qquad
 Z_j=\sum_{k\ge j_0}2^{-|j-k|} z_k^2 .
\]
The bound $\int_{B_{R_k}(p)}|T|^2\le
\frac12\int_{B_{R_k}(p)}\Delta g\le C M_k y_{k+2}/A_k$
and \eqref{per:eq:heat-weights} imply
\begin{equation}\label{per:eq:heat-source}
 \int W|T|^2|\nabla p_t|^2\le C M_j t^{-2}Y_j.
\end{equation}
In fact use the ball of radius $R_j$ and successive outer dyadic
annuli. The factor $\exp(-c4^{k-j})$ there absorbs all powers of
$2^{k-j}$ from doubling of $V$ and $M$.

\smallskip\noindent
\textit{Control of the means.}
For every $\delta>0$, throughout all sufficiently late blocks,
\begin{equation}\label{per:eq:heat-gapp}
 K(t)\le \delta t\mathcal D(t)+C_\delta(M_j/t) Z_j.
\end{equation}
Write $R=R_j$. Outside $B_{HR}(p)$ the moment term gives the bound
$4H^{-2}t\mathcal D(t)$. Fix $H$ large, and divide $[0,HR]$
into $N$ equal intervals of length $\ell=HR/N$. Here $N$ is large
but fixed before taking $j$ large. For the shell
$E_i=\{i\ell\le r\le(i+1)\ell\}$, $0\le i<N$, take a cutoff
$0\le\psi_i(a)\le1$ equal to one on $E_i$, supported in
$\{(i-\tfrac12)\ell<r<(i+\tfrac32)\ell\}$, with
\[
 |\psi_i'|\le C_{H,N}/A_j,\qquad
 \operatorname{supp}\bigl(\psi_i'(a)\bigr)
                 \subset \{\ell/2<r<2HR\}.
\]
These follow from the separation of spherical extrema in
Lemma~\ref{per:lem:volt}. For example interpolate on the interval of potential values
from the maximum at radius $(i+1)\ell$ to the minimum at
$(i+\tfrac32)\ell$, keeping the transition inside the middle half
of that interval. Its width is at least $c_{H,N} A_j$.
Use the analogous inner transition for $i>0$ and none for $i=0$.

For large $j$ the support lies in
$B_i=B_{3\ell}(\gamma((i+\tfrac12)\ell))$, by $D(r)=o(r)$.
Moreover $E_i$ contains the concentric ball of radius $\ell/4$.
Thus $\int\psi_i(a)\ge c\vol B_i$ by doubling, with $c$
independent of $H,N$. Subtracting the mean on $B_i$ and using ball
Poincar\'e gives
\[
 \int_{E_i} f^2\le C\ell^2\int_{2B_i}|\nabla f|^2
              +\frac C{\vol B_i}\left|\int \psi_i(a) f\right|^2 .
\]
Since $\diver\omega^\sharp=0$,
\[
 \int\psi_i(a) f=-\int p_t\psi_i'(a)\,\omega(\nabla a).
\]
By coarea, $\int_{\{a\in I_k\}}|\omega(\nabla a)|^2=M_kA_k z_k^2$.
The transition regions are contained in a union of these bands with
$|k-j|\le C_{H,N}$ by the same separation estimate. Hence
Cauchy--Schwarz and $p_t\le C/V_j$ bound the mean term by
$C_{H,N} M_j Z_j/(V_j^2 A_j)$. On $B_{HR}(p)$ one has
$W\le C_H V_j$, and everywhere $W\ge V_j$. The doubled balls
have uniformly bounded overlap by the spacing on the ray,
independently of $H,N$. Summing gives
\[
 K(t)\le (4H^{-2}+C_H H^2/N^2)t\mathcal D(t)
                      +C_{H,N}(M_j/t) Z_j.
\]
Taking $H$ and then $N$ large proves \eqref{per:eq:heat-gapp}.

\smallskip\noindent
\textit{Summation.}
For any $b\ge 3$, choose $\delta$ so small that
\eqref{per:eq:heat-dissip}--\eqref{per:eq:heat-gapp} give on all blocks
$j\ge j_b$
\[
 K'(t)+b K(t)/t\le M_j t^{-2}(C Y_j+C_b Z_j),
\]
where $C$ is independent of $b$. Multiply by $t^b$ and integrate
from $R_{j_b}^2$ to $t$ in block $j$. A previous block $k<j$
contributes to $tK(t)/M_j$ at most
\[
 \frac{4^{-(j-k-1)(b-1)}}{b-1}(C Y_k+C_b Z_k)
\]
by $M_k\le M_j$. The same expression with factor one in place
of the power of four applies to the current block. Since
$Y_k\le2^{j-k}Y_j$ and likewise for $Z$, integrating against
$\dd t/t$ over block $j$ gives
\[
 \kappa_j\le C_b 2^{-j}+(C/b)Y_j+C_b Z_j .
\]
The first term includes the initial value and, by increasing $C_b$,
the finitely many earlier blocks.

Both $y_j$ and $z_j^2$ are bounded, the latter also by $B_{\rm nor}\le Q$
and doubling of $M$. For any bounded sequence $u$ on this tail,
the squared sum through $J$ of its convolution with $2^{-|k|}$
is bounded by $C\sum_{j_0}^J u_j^2+C\|u\|_\infty^2$,
by Young's inequality on the truncated sequence and geometric decay
of the contribution from $k>J$. Apply Lemma~\ref{per:lem:normal-slab}
to the sum of $z_i^4$ with constant $\eta>0$. Choosing $b$ large and then $\eta$ small proves
the lemma.
\end{proof}

\subsubsection*{The negative eigenvalues control the growth of the period}
Here is the connection between Lemma~\ref{per:lem:heat-normal} and the
geometric estimate in Proposition~\ref{per:prop:diam}. Write $X=\omega^\sharp$.
For almost every $t$,
\begin{equation}\label{per:eq:sign}
 \int\Hess h_t(X,X)\dd\mu_t
 =\int|\omega(\nabla h_t)|^2\dd\mu_t
                       -\tfrac12\int\Delta g\dd\mu_t .
\end{equation}
Indeed $\diver X=0$ and $\nabla_X X=\tfrac12\nabla g$ by symmetry of
$T$. Integrate $X(Xh_t)$ against $p_t$ and use
$p_t\nabla h_t=-\nabla p_t$ in the remaining term.
One may first insert compact radial cutoffs. The errors vanish by
\eqref{per:gauss} and \eqref{grad}, polynomial growth of $M$,
\eqref{per:eq:mass} and $|\nabla g|\le2\sqrt g\,|T|$.
The Hessian term is integrable by \eqref{per:fisher} and
Cauchy--Schwarz for almost every time.

On the $j$th time block, the Gaussian lower bound on $B_{4R_j}(p)$
and \eqref{per:eq:mass} give
\[
 \int\Delta g\dd\mu_t\ge c M_j y_j/R_j^2,\qquad
 \left(\int g^2\dd\mu_t\right)^{1/2}\le C M_j .
\]
For the latter inequality sum over outer annuli using doubling of
$M$ and Gaussian decay. Thus the left side of \eqref{per:eq:sign}
is bounded below by $-CM_j\sqrt{\mathcal N(t)}$. Integrating in time
and using Cauchy--Schwarz with $\dd t/t$ yields
\[
 y_j\le C\left(\kappa_j+
       \left(\int_{R_j^2}^{4R_j^2}t\mathcal N(t)\dd t\right)^{1/2}\right).
\]
Square and sum from $j_0$ through $j-1$. Lemma~\ref{per:lem:heat-normal}
with sufficiently small $\eps$ absorbs the contribution of
$\kappa_i^2$ up to a constant. Hence
\[
 \sum_{i=j_0}^{j-1}y_i^2\le C+C\mathcal L(R_j).
\]
Proposition~\ref{per:prop:diam} now gives the needed quantitative bound
\begin{equation}\label{per:eq:finaldef}
 F_j\le C\exp\left(-c\sum_{i=j_0}^{j-1}y_i^2\right).
\end{equation}

\section{Summing the logarithmic increments}

Increase $j_0$ so that $A_j\ge1$ for $j\ge j_0$ and all neighboring
indices below lie in the range of the estimates. With $m=6$, put
\[
 S_j=\sum_{i=j_0}^{j-1}y_i^2,\qquad
 P_j=y_j+y_{j+m}+\sum_{|i-j|\le m}z_i^2 .
\]
By \eqref{per:eq:uy} and \eqref{per:eq:z},
$U_{j+1}-U_j\le C F_jP_j$. Since $1/U_j=y_j/A_j$,
\[
 \log\frac{U_{j+1}}{U_j}
 \le\frac{U_{j+1}-U_j}{U_j}
 \le C F_jP_j\frac{y_j}{A_j}\le C F_jP_j^2 .
\]
The second assertion of Lemma~\ref{per:lem:normal-slab} with
$\eps=1$ gives
\[
 \sum_{j=j_0}^{J}P_j^2\le C(1+S_J).
\]
Indeed each term occurs a bounded number of times after applying
Cauchy--Schwarz, and the finitely many indices at either end cost
a uniform constant by \eqref{per:eq:uy}. For each integer $k\ge0$,
taking the supremum over $J$ with $S_J<k+1$ bounds the sum of
$P_j^2$ over $k\le S_j<k+1$ by $C(k+2)$. Thus \eqref{per:eq:finaldef}
gives
\[
 \sum_{j\ge j_0}F_jP_j^2\le C\sum_{k\ge0}(k+2)e^{-ck}<\infty .
\]
Summing the logarithmic increments bounds $U_j$ from above.
This contradicts $A_j=U_j y_j\to\infty$ since $y_j$ is bounded.
The harmonic representative is therefore parallel.

\subsection{The group and the splitting}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:periods}]
For $n\ge3$, Theorem~\ref{small} and the preceding contradiction
prove the assertion except in the product case. On a product
$\R\times K$ with $K$ compact, use the harmonic representatives on
$K$, which are parallel by the integrated Bochner formula, and pull
them back. In dimension one the group is trivial. In dimension two
Section~\ref{sec:fg} gives either simple connectivity or a flat
cylinder cover of degree at most two. In the latter case average
the parallel representative of the lifted character over the deck
group and descend. The periods agree since a real character
vanishing on a finite-index subgroup vanishes identically.
This argument applies to every finite cover of degree $d$,
since its ball volumes are at most $dV(R)$.

By Theorem~\ref{groups} there is a finite cover with fundamental
group $\Z^k$, $0\le k\le n-1$. A basis of its real characters gives
$k$ linearly independent parallel forms. Their lifts to $X$ yield
an isometric $\R^k$ factor by the de Rham splitting theorem.
If $k>0$, every point has a nonzero Ricci-null direction.
Thus positive definite Ricci curvature at one point forces
$k=0$ and $\pi_1(M)$ finite.
\end{proof}

\section{Virtual abelianness above the quadratic exponent}\label{sec:heis}
The Pr\"ufer examples do not determine whether virtual
abelianness itself can fail above exponent two. For this purpose
we use the nilmanifold metrics of Wei \cite{Wei88,Wei89} and
the choice of powers in Navarro, Pan and Zhu
\cite[Example 1.4]{NPZ12}. Varying the exponents gives an
explicit range of volume laws. In this section the dimension
may depend on the prescribed exponent.

\begin{theorem}\label{heis}
Fix $\alpha>2$ and an integer $m$ such that
\begin{equation}\label{heis:range}
                    m>\frac{\alpha^2}{\alpha-2}.
\end{equation}
There is a complete open manifold of dimension $n=m+4$ with
positive Ricci curvature, $V_M(R)\sim cR^\alpha$ for some $c>0$,
sublinear sphere diameter and fundamental group the integral
Heisenberg group. In particular all based rays give uniform
exhaustion, and the group is finitely generated but not virtually
abelian.
\end{theorem}

\begin{proof}
Let $N=H_3(\Z)\backslash H_3(\R)$, where $H_3$ is the
upper unitriangular group of order three. Use the left-invariant
coframe $dx,dy,\zeta=dz-x\,dy$, with $d\zeta=-dx\wedge dy$.
On $\R^{m+1}\times N$ take the metric
\begin{equation}\label{heis:metric}
 dr^2+f^2 g_{S^m}+h^2(dx^2+dy^2)+l^2\zeta^2 ,
 \quad
 \begin{cases}
 f=r(1+r^2)^{(\lambda-1)/2},\\
 h=(1+r^2)^{-u/2},\\
 l=\epsilon(1+r^2)^{-v/2}.
 \end{cases}
\end{equation}
Set $d=\alpha-1$, $v=1+2u$ and
$\lambda=(d+2u+v)/m$. At $u=0$ we have
$\lambda=\alpha/m<1$ and
\[
 m\lambda(1-\lambda)-2u(u+1)-v(v+1)
                  =\alpha-\alpha^2/m-2>0 .
\]
Take $u>0$ sufficiently small to preserve both strict inequalities.
The radial spherical warp is smooth and odd with derivative one
at zero, and the nilmanifold coefficients are positive and even.
The smooth metric is complete since $r$ is proper and
$1$-Lipschitz.

For clarity we check the Ricci inequalities. Put $D=1+r^2$ and
$\mathcal H=mf'/f+2h'/h+l'/l=m/r-(m-d)r/D$.
The intrinsic Ricci eigenvalues on the nilmanifold slice are
$(-b^2/2,-b^2/2,b^2/2)$, where $b=l/h^2=\epsilon/\sqrt D$.
Indeed the only nonzero bracket up to sign in its orthonormal
frame is $[e_1,e_2]=b e_3$. The Koszul formula gives sectional
curvatures $-3b^2/4,b^2/4,b^2/4$.
The slice shape operator is diagonal with rates $w'/w$ for
$w=f,h,l$. Its divergence along each slice vanishes. The spherical
summand is parallel there, and each nilmanifold frame vector
satisfies $\nabla^{\rm slice}_{e_i}e_i=0$. Hence the radial
mixed terms vanish by Codazzi. As in Section~\ref{sec:reset},
one subtracts $(w'/w)'+\mathcal H(w'/w)$ from each intrinsic
tangential Ricci eigenvalue.

For the radial entry, direct differentiation gives
\begin{align*}
 D^2\Ric_{rr}
 &=m(1-\lambda)(3+\lambda r^2)
      +2u\big(1-(1+u)r^2\big)+v\big(1-(1+v)r^2\big)>0.
\end{align*}
Both coefficients are strictly positive by construction.
On a unit spherical vector the Ricci curvature is
\[
 (m-1)\frac{1-(f')^2}{f^2}-\frac{f''}{f}
                      -\frac{f'}{f}\left(2\frac{h'}h+\frac{l'}l\right)>0
\]
since $0<f'\le1$, $f''<0$ and $h',l'<0$ away from zero.
The other three entries are
\[
 \Ric_{11}=\Ric_{22}=u\,\frac{m+1+(d-1)r^2}{D^2}
                       -\frac{\epsilon^2}{2D},\qquad
 \Ric_{33}=v\,\frac{m+1+(d-1)r^2}{D^2}
                       +\frac{\epsilon^2}{2D}.
\]
Choose $\epsilon^2<2u\min\{m+1,d-1\}$. All these lower bounds
are strict also at zero by the displayed formulas and rotational
symmetry of the Euclidean factor.

With center on the zero section, distance to a point of radial
coordinate $r$ lies in $[r,r+C]$, where $C$ is the diameter of
the zero section. The slice volume density is a constant times
$f^m h^2 l\sim\epsilon r^{m\lambda-2u-v}=\epsilon r^d$.
Integrating to $R-C$ and to $R$ proves the asserted asymptotic.
A distance sphere of radius $R$ lies in the corresponding shell
of bounded width. Its extrinsic diameter is $O(1+R^\lambda)$,
by radial paths and the slice diameter bound. Moving the center
only enlarges the width by a fixed amount. Thus \eqref{b:radial}
gives the uniform exhaustion.

Finally the manifold retracts to $N$. Any finite-index subgroup
of $H_3(\Z)$ contains positive powers of both elementary generators.
Their commutator is a nontrivial power of the central generator,
so no such subgroup is abelian.
\end{proof}

Condition \eqref{heis:range} is sufficient for this family.
Its right hand side has minimum eight at $\alpha=4$, so the
first dimension obtained is thirteen. The choice of dimension is
essential in interpreting the statement for exponents arbitrarily
close to two. In particular this computation leaves the
twelve-dimensional question in \cite[Question 1.2]{NPZ12}
untouched.

\section{What changes at the quadratic threshold}\label{conclusion}
On the base the little-oh condition is sharp for the finiteness
conclusion under positive Ricci curvature. Nabonnand's construction
\cite{Nab} gives positive Ricci curvature on $\R^3\times S^1$.
As explained in \cite[Remark 1.6]{NPZ}, the sphere and circle
radii can have orders $r^{2/3}$ and $r^{-1/3}$. Their contribution
to slice volume has order $r^{4/3-1/3}=r$, giving quadratic
volume growth and fundamental group $\Z$. The group in this
example is finitely generated and abelian.

For $V_M(R)\as R^2$, Theorems~\ref{fg} and~\ref{groups}
give finite generation and a normal finite-index $\Z^k$ with
$k\le n-2$. Theorem~\ref{pointed} gives approximation of large
spheres by rays and properness of both point-based functions.
By Theorem~\ref{unique} the unique metric cone at infinity is
either a ray based at its endpoint or a flat two-dimensional
cone. In the latter case Proposition~\ref{escapezero} gives
zero escape rate for an infinite fundamental group.
If $V_X(R)=O(R^2)$, Theorem~\ref{quadraticcover} gives finite
generation and shows that every infinite $\pi_1(M)$ is virtually
infinite cyclic. If also $V_M(R)\as R^2$, Corollary~\ref{coverfinite}
gives finiteness.

An upper quadratic bound alone suffices for the group, the
approximation by rays and uniqueness of the metric cone.
For example, if the lower limit of $V_M(R)/R^2$ is zero and
its upper limit is positive and finite, the only possible cone
is the endpoint-based ray by Theorem~\ref{unique}.
Theorems~\ref{logfg} and~\ref{logx} show why one cannot replace
the upper bound by the equality of the logarithmic order to two
in the finite generation and properness statements. The former
uses a locally finite abelian group and the latter a simply
connected manifold.

Above exponent two, the examples separate the conclusions.
Part I prescribes powers strictly between two and $n$ in every
fixed dimension $n\ge6$. The extension to the Euclidean endpoint
on the cover assumes the six-dimensional input of \cite{Hex}.
Related proposed examples appear in \cite{Anon}. Part II prescribes an asymptotic
equivalent and disproves properness in every dimension $n\ge3$.
Part III gives properness with infinite generation beginning in
dimension four, without prescribing a two-sided power at every
large radius. Finally Theorem~\ref{heis} gives non-virtually-abelian
groups for every exponent above two if dimension is allowed to
increase. These quantifiers leave open the fixed-dimensional
power problem for infinite generation in dimensions four and five.

\clearpage
\phantomsection

\end{document}